\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=24mm,right=24mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{graphicx}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{linkblue}{HTML}{1C5CAB}
\definecolor{citegreen}{HTML}{0F7A53}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=citegreen,urlcolor=linkblue]{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\usepackage{tikz}
\definecolor{nav}{HTML}{183952}
\definecolor{teal}{HTML}{0B706E}
\definecolor{warm}{HTML}{B65526}
\allowdisplaybreaks[2]
\graphicspath{{figures/}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cHe}{\mathcal{H}_{\mathrm e}}
\newcommand{\ce}{c_{\mathrm e}}
\newcommand{\Om}{\Omega}
\newcommand{\one}{\mathbf 1}
\newcommand{\dx}{\,\mathrm{d}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\vp}{\varphi}
\newcommand{\BOUND}{0.380740200030115}
\newcommand{\SPLITS}{12\,163}
\newcommand{\LEAVES}{12\,164}
\newcommand{\IMPROVE}{501}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Var}{Var}

\newcommand{\dd}{\,d}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\X}{\mathcal X}

\newcommand{\UPPER}{0.3808548362376560720}
\newcommand{\best}{\frac{52898429140934957548884691560349495}{138893940965806639063190776806637568}}
\newcommand{\hnum}{520}
\newcommand{\paperref}[2]{\href{#1.pdf}{#2}}

\hypersetup{pdftitle={Extremal functions and an O(N\textasciicircum(1/3) log N) error in Erdős's minimum overlap problem},pdfauthor={Eren Ercan},bookmarksnumbered=true}
\title[The minimum overlap problem]{Extremal functions and an $O(N^{1/3}\log N)$ error in Erd\H{o}s's minimum overlap problem}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For a partition $A\sqcup B=\{1,\ldots,2N\}$ with $|A|=|B|=N$, let $r(k)=|A\cap(B+k)|$. We prove that the minimum $M(N)$ of $\max_k r(k)$ satisfies
\[
 0\le M(N)-cN\ll N^{1/3}\log(2N),\qquad
 \BOUND<c<\UPPER .
\]
Here $c$ is the minimum peak overlap of a measurable function $0\le h\le1$ of integral one on $[-1,1]$ with its complement. Rounding in coprime bases realises every minimiser as a weak-$*$ limit with this error. If $0<h<1$ on a set of positive measure for a minimiser $h$, there are at least $\exp(\delta_h N^{2/3}\log^2(2N))$ such partitions for some $\delta_h>0$ and all large $N$. If one minimiser has bounded variation, the error is $O(N^{1/5}\log^{8/5}(2N))$.

White asks whether an even function attains $c$. This holds if and only if we can attain $M(N)+O(N^{1/3}\log(2N))$ while requiring $r(k)=r(-k)$ at any set of at most $\lfloor N^{2/3}/\log(2N)\rfloor$ prescribed shifts in $[1,N-1]$. We may also require $|r(k)-r(-k)|=O(\log(2N))$ at all other shifts. If the even minimum $c_{\mathrm e}$ exceeds $c$, requiring equality on a sufficiently fine fixed mesh costs order $N$. Bounding all $|r(k)-r(-k)|$ by any $b_N\to\infty$ with $b_N=N^{o(1)}$ increases the minimum by $(c_{\mathrm e}-c)N+O(N^{1/3+o(1)})$.

Deleting the $j$ largest counts leaves a peak at least $cN-(2\sqrt2/3)\sqrt{jN}$ for $j<4N-2$. In every partition of peak $cN+D$, the $j$th largest count at $0.12N<k<1.08N$ is at least $cN-O(D+j)$, and likewise for the negative shifts.

For every $h$ of peak at most $0.380857$ we prove $|\int_{-1}^{1} t h(t)\dd t|<0.00281933$, enclose $24$ cosine coefficients and approximate $h-1/2$ in a weighted norm by a common space of even functions of dimension at most $22$. The signed overlap determines $h$ up to $h(t)\mapsto1-h(-t)$. Continuous minimisers in the even class saturate both ends. On twelve equal cells the unrestricted minimum is smaller than the even minimum by more than $0.00004469$. If an even function attains $c$ and equals zero or one on length at most $9/10$, its maximal shifts have Hausdorff dimension at least $1/2$ and lower box dimension one. For such an extremiser the maximal shifts have positive measure if the saturated length is at most $0.342$.
\end{abstract}
\maketitle
\begin{figure}[!hb]
\centering
\includegraphics[width=.63\textwidth]{extremal.pdf}
\caption{An even source on $3424$ cells and its overlap. The two shaded end intervals have height zero. The orange part of the profile contains $1039$ positive grid shifts within $2\cdot10^{-6}$ of the peak, which is below $0.380875$. \Cref{thm:cont} forces these end intervals at continuous even minima, up to complementation.}
\label{fig:extremal}
\end{figure}

\clearpage
\tableofcontents
\medskip
\begin{center}
\small\noindent\textsc{Main results}\par\smallskip
\setlength{\tabcolsep}{4pt}\fontsize{9.5}{11.15}\selectfont\renewcommand{\arraystretch}{1.035}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.263\linewidth}>{\raggedright\arraybackslash}p{.507\linewidth}>{\raggedright\arraybackslash}p{.176\linewidth}@{}}
\toprule
Hypothesis & Conclusion & Proof\\\midrule
Balanced partitions & $\BOUND<c$ and $c<\UPPER$ & \hyperref[proof:bound]{Theorem 1.1}\\
Every $N$ & $0\le M(N)-cN\ll N^{1/3}\log(2N)$ & \hyperref[proof:partition]{Theorems 1.10}, \hyperref[th:blocks]{9.2}\\
Minimiser of finite $p$-variation, $1\le p<2$ & Error $O(N^{p/(4+p)}\log^{8/(4+p)}(2N))$, with $8$ reduced to $6$ for $p>4/3$ & \cref{th:varblocks}, \hyperref[sec:pinned]{\S13.4}\\
Peak $\le0.380857$ & First moment, $24$ cosine coefficients, odd primitive and a common approximation space & \hyperref[proof:location]{Theorem 1.2}, \hyperref[sec:stability]{remainder}\\
Continuous even minimiser & Constant end intervals and a drop exceeding $0.1191292$ & \hyperref[proof:cont]{Theorem 1.3}\\
Even minimiser with one-sided limits & Endpoint integral or saturation on length at least $2/3$ & \hyperref[proof:bv]{Theorem 1.4}\\
Even, strictly fractional steps & No local minimum, for arbitrary steps & \hyperref[proof:step]{Corollary 1.5}\\
Piecewise analytic & A contact interval or a contact without fractional pairs & \hyperref[proof:contact]{Theorem 1.6}\\
Real analytic & No local minimum & \hyperref[proof:analytic]{Corollary 1.7}\\
Twelve equal cells & Unique even solution up to complementation, $S_{12}-U_{12}>0.00004469$ & \hyperref[proof:twelve]{Theorem 1.8}\\
$n$ equal cells & Error below $0.822862761658/n$ & \hyperref[proof:rate]{Theorem 1.9}\\
Extremal function & Zero lies below the peak by over $0.006$ & \hyperref[proof:zero]{Theorem 1.11}\\
Full signed overlap & Recovery up to reflected complementation & \cref{thm:determine}\\
Even extremum, vanishing oscillation in mean at the cuts & One cap has density one at each end & \cref{th:density}\\
Continuous minimiser for $c$ & A saturated end or a difference of at least $1-2c$ from its reflection & \cref{prop:nearly}\\
Mean square overlap & Every minimiser is even & \cref{prop:square}\\
Fixed weights & Some source has average below $0.310369$ & \cref{prop:average}\\
Common sign on odd directions & Analytic densities on sums and differences & \cref{thm:analytic}\\
Opposite lag counts & White's question, all tolerances, discarded shifts and prescribed differences & \hyperref[th:finitewhite]{Theorems 13.1}--\hyperref[th:pinned]{13.5}\\
Either minimum & Global variations, linear programmes and weak neighbourhoods & \hyperref[th:field]{14.1}--\hyperref[th:balls]{14.5}\\
Every minimiser for $c$ & Signed contact bounds and consecutive equalities of opposite counts & \hyperref[th:bands]{14.6}--\hyperref[cor:tails]{14.8}\\
Sources and partitions & Five measurements, length near the peak and counts in decreasing order & \hyperref[th:poly]{14.9}--\hyperref[cor:many]{14.16}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage
\section{The partition problem}\label{sec:intro}
For a partition $A\sqcup B=\{1,\ldots,2N\}$ with $\abs A=\abs B=N$, put
\[
 r_{A,B}(k)=\abs{A\cap(B+k)},\qquad
 M(N)=\min_{A,B}\ \max_{k\in\Z}r_{A,B}(k).
\]
Erd\H{o}s \cite{Erd55} asked for the asymptotic size of $M(N)$, Problem~36 in \cite{Blo} and C17 in \cite{Guy04}. Every ordered pair contributes to one shift, so averaging gives $M(N)\ge N^2/(4N-2)$. To go further we use the fact that $A$ determines $B$.
\par For $I=[-1,1]$ and $J=\one_I$ put
\[
 \cH=\{h:0\le h\le J,\ h\text{ measurable},\ \textstyle\int h=1\},\qquad
 C_h(x)=\int_{\R}h(t)(J-h)(t+x)\dx t .
\]
Functions on $I$ are extended by zero. We call $h$ the source. Its overlap $C_h$ is continuous and supported in $[-2,2]$. The step function with height $\one_A(j)$ on cell $j$ of length $1/N$ has $C_h(k/N)=r_{A,B}(-k)/N$, with linear interpolation between these values. The sign reversal leaves the maximum unchanged. The continuum formulation of Swinnerton-Dyer, recorded by Haugland \cite{Hau96}, is
\begin{equation}\label{eq:c}
 \Om(h)=\max_x C_h(x),\qquad c=\min_{h\in\cH}\Om(h).
\end{equation}
Write $\cHe$ for the even members of $\cH$ and $\ce=\min_{\cHe}\Om$. Both minima are attained (\cref{prop:exist}). White \cite[Section~6]{Whi23} expects $\ce=c$. We write $K(h)$ for the set of shifts where $C_h$ attains its maximum, and call these shifts contacts.

\begin{theorem}[Minimum overlap]\label{thm:bound}
Every $h\in\cH$ satisfies $\Om(h)>\BOUND$. We have
\begin{equation}\label{eq:num}
  \boxed{\BOUND<c\le\best<\UPPER.}
\end{equation}
For some absolute constant $C$ and every $N\ge1$,
\begin{equation}\label{eq:introinteger}
  \boxed{\quad \lfloor\BOUND\,N\rfloor+1\le\lceil cN\rceil\le M(N)
                   \le cN+C N^{1/3}\log(2N).\quad}
\end{equation}
\end{theorem}

To prove \eqref{eq:introinteger} we replace each cell of a sampled minimiser by a block of integers. Separated blocks use different prime bases. The Chinese remainder theorem bounds the error when two such blocks overlap, while a gap at zero controls short shifts. This gives the same approximation for every minimiser, including those with a set of maximal shifts of positive measure (\cref{th:blocks}). \par For the upper bound on $c$ we change $251\,611$ of the $438\,272$ cell heights of Majchrzak \cite{Maj26}, who refined the construction of BalAlperen \cite{Bal26}. We verify all signed shifts by integer polynomial multiplication. The computer-assisted lower bound uses two positive quadratic forms, one on each parity component of the function. Their construction begins with the following identity. For $f=h-J/2$, $A_f(x)=\int f(t)f(t+x)\dd t$ and $0\le x\le2$,
\[
 \max\{C_h(x),C_h(-x)\}=
 \frac{2-x}{4}-A_f(x)+
 \frac12\left|\int_{|1-x|}^1\!\big(h(t)-h(-t)\big)\dx t\right|.
\]
The odd part can reduce the peak through its autocorrelation. The absolute value measures what this costs. Bounds on local averages of the integral in this term improve the odd quadratic form, which then gives smaller bounds on the same averages.

\begin{theorem}[Localisation]\label{thm:location}
If $h\in\cH$ and $\Om(h)\le0.380857$, then
\[
 \left|\int_s^1(h(t)-h(-t))\dd t\right|<
 \begin{cases}0.0696 &(0\le s\le1),\\0.0408 &(0.3\le s\le1).\end{cases}
\]
After exchanging $h$ with $J-h$ if necessary, the coefficients
\[
 p_l=\tfrac12\int_Ih(t)\cos(\pi lt/2)\dx t-\frac{\sin(\pi l/2)}{\pi l}
\]
satisfy the following inclusive bounds. Each entry gives the range of $10^4p_l$.
\begin{center}\small
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
$l$ & $10^4p_l$ & $l$ & $10^4p_l$ & $l$ & $10^4p_l$ & $l$ & $10^4p_l$\\
\midrule
1&$[839,896]$&7&$[753,1007]$&13&$[-800,421]$&19&$[-740,992]$\\
2&$[1889,1995]$&8&$[-243,5]$&14&$[-723,701]$&20&$[-962,1501]$\\
3&$[1207,1296]$&9&$[-776,-489]$&15&$[-824,928]$&21&$[-982,777]$\\
4&$[-396,-142]$&10&$[-157,263]$&16&$[-905,780]$&22&$[-1620,791]$\\
5&$[-529,-240]$&11&$[588,878]$&17&$[-1625,937]$&23&$[-1553,875]$\\
6&$[579,764]$&12&$[45,879]$&18&$[-669,803]$&24&$[-1420,861]$\\
\bottomrule
\end{tabular}
\end{center}
The same hypothesis gives
\begin{equation}\label{eq:shape}
  \left|\int_I t h(t)\dd t\right|<0.00281933,\qquad
  \int_{7/8\le |t|\le1} h(t)(1-h(t))\dd t<0.008562596 .
\end{equation}
There is a space $V$ of dimension at most $22$, consisting of even mean-zero functions, such that every $h$ in this range admits $v\in V$ with
\[
 \int_{7/8\le |t|\le1}|h-J/2-v|^2\dd t<0.008579352 .
\]
On all of $I$ a common positive weight $\lambda$, specified in \cref{sec:stability}, gives
\[
 \int_I\lambda(2h-1)^2>0.95079896\int_I\lambda,\qquad
 \int_I\lambda |h-J/2-v|^2<0.00048864 .
\]
In particular these estimates allow asymmetric functions with no regularity assumption.

\end{theorem}

The theorem applies to every minimiser for $c$. For the even minimum we have
$\ce<0.3808708$ by \cref{sec:upper}, so $1/2-\ce>0.1191292$.

\begin{theorem}[Continuous extremal functions]\label{thm:cont}
Let $h\in\cHe$ be continuous with $\Om(h)=\ce$. Then there is $b<1$ such that $h=0$ on $[b,1]$ or $h=1$ on $[b,1]$.
If $h=0$ on $[b,1]$ and $b$ is the smallest number with this property, then some $x\in K(h)$, $x>0$, satisfies
\begin{equation}\label{eq:drop}
h(b-x)-h(1-x)\ \ge\ \tfrac12-\ce .
\end{equation}
If $h=1$ on $[b,1]$, the same holds for $1-h$. Consequently the modulus of continuity $\omega$ of $h$ satisfies $\omega(1-b)>0.1191292$.
\end{theorem}

For a Lipschitz function with constant $\Lambda$ the interval therefore has length at least $0.1191292/\Lambda$. The first statement remains true for functions with jumps smaller than $\frac12-\ce$ (\cref{rem:jumps}). A computed example appears in \cref{fig:extremal}.

\begin{theorem}[One-sided limits]\label{thm:bv}
Let $h\in\cHe$ have one-sided limits at every point, $\Om(h)=\ce$ and $h(1^-)\le\frac12$. Then
\begin{equation}\label{eq:hardy}
\int_0^1\frac{h(t)}{1-t}\dx t<\infty ,
\end{equation}
or $h$ takes only the values $0$ and $1$ on a subset of $I$ of measure at least $\frac23$. If $h$ has bounded variation, then \eqref{eq:hardy} can be replaced by $\int_{1-d}^1h=O(d^2)$ as $d\to0$. If $h(1^-)\ge\frac12$, the same holds for $1-h$.
\end{theorem}

The functions with one-sided limits at every point are the uniform limits of step functions. They include the continuous functions, the piecewise continuous functions and the functions of bounded variation. Since \eqref{eq:hardy} implies $h(1^-)=0$, the theorem has the following consequence.

\begin{corollary}\label[corollary]{cor:steps}
An even step function whose values lie strictly between $0$ and $1$ is not extremal among even functions, whatever the number and the position of its steps. The same is true of every even function that has one-sided limits at every point and values in $[\delta,1-\delta]$ for some $\delta>0$. If it has bounded variation, it is not a local minimiser of $\Om$ on $\cHe$ in the norm of $L^\infty(I)$ either.
\end{corollary}

\Cref{thm:cont}, and \cref{thm:bv} for functions of bounded variation, also hold for functions with $\Om(h)<\frac12$ that are only local minimisers of $\Om$ on $\cHe$ in the norm of $L^\infty(I)$ by \cref{rem:local,prop:local}.

We call $h$ piecewise analytic if $I$ is a finite union of intervals such that $h$ coincides in the interior of each of them with a function that is analytic in a neighbourhood of its closure. Step functions are piecewise analytic.

\begin{theorem}[Contact intervals]\label{thm:contact}
Let $h\in\cH$ be piecewise analytic. Suppose that $\Om(h)=c$, or only that $h$ is a local minimiser of $\Om$ on $\cH$ in the norm of $L^\infty(I)$. Then
\begin{enumerate}
\item $C_h$ is constant and equal to $\Om(h)$ on an interval, or
\item there is $x\in K(h)$ such that, for almost every $t\in I\cap(I-x)$, one of the numbers $h(t)$ and $h(t+x)$ is $0$ or $1$.
\end{enumerate}
\end{theorem}

If $0<h<1$ almost everywhere, then (ii) is impossible. An extremal step function with values strictly between $0$ and $1$ would therefore attain its maximal overlap on a whole interval of shifts. The functions found numerically have this property up to rounding, see \cref{fig:extremal}.

\begin{corollary}\label[corollary]{cor:analytic}
Let $h\in\cH$ be the restriction to $I$ of a function that is real analytic in a neighbourhood of $I$. Then $h$ is not a local minimiser of $\Om$ on $\cH$ in the norm of $L^\infty(I)$. In particular $\Om(h)>c$.
\end{corollary}

If a continuous minimiser has no saturated end interval, it differs from its reflection by at least $1-2c>0.23829032$ at some contact cut (\cref{prop:nearly}).
For step functions with a given number of steps the situation is different. Let $U_n$ be the minimum of $\Om$ over the functions in $\cH$ that are constant on each of the $n$ intervals $[-1+\frac{2i}n,-1+\frac{2i+2}n)$, and let $S_n$ be the minimum over the even ones.

\begin{theorem}[Twelve steps]\label{thm:twelve}
On twelve equal cells the even minimiser is unique up to complementation. Its positive maximising lags in cell units are precisely $1,2,3,4$. We have
\[
 \begin{gathered}
 0.38225883417085339044<S_{12}<0.38225883417085339045,\\
 U_{12}\le 0.382214139910345985688353431481,\qquad S_{12}-U_{12}>0.00004469 .
 \end{gathered}
\]
\end{theorem}

Reflection averaging strictly decreases the mean square of the overlap unless the function is already even (\cref{prop:square}). In \cref{sec:even} we analyse the second variation of the maximum. When one stationary probability works for all critical odd directions, it has an analytic density on the sets of sums and differences specified in \cref{thm:analytic,cor:force}.

\begin{theorem}[Approximation on equal cells]\label{thm:rate}
For $a_n=U_n-c$ or $a_n=S_n-\ce$, we have
\[
 0\le a_n<0.822862761658/n\quad(n\ge1),\qquad
 \limsup_{n\to\infty}n a_n<0.698637072301 .
\]
\end{theorem}
Consequently
\[
 c<\ce\quad\Longleftrightarrow\quad S_n>U_n+0.822862761658/n
                     \quad\text{for some }n .
\]
The twelve-cell gap is smaller than the error allowance. The integer problem gives another test, in \cref{th:finitewhite}.

\begin{theorem}[Partitions]\label{thm:partition}
For every $N\ge1$,
\[
 0\le M(N)-cN\le\min\big\{C N^{1/3}\log(2N),\
                    2\sqrt{N\log(4N)}+0.411432\big\}
\]
with an absolute $C$. Thus $c=\inf_N M(N)/N=\lim_N M(N)/N$. Each minimiser occurs as a weak-$*$ limit of indicators of partitions with the first error bound, allowing the constant to depend on the minimiser. If $0<h<1$ on a set of positive measure for such a minimiser $h$, then at least $\exp(\delta_h N^{2/3}\log^2(2N))$ distinct partitions satisfy the peak and prefix estimates of \cref{th:blocks} for some $\delta_h>0$ and every sufficiently large $N$ (\cref{cor:blockchoices}).
\end{theorem}

The second bound comes from independent rounding at each position. To see the scale of the first, use blocks of length $L$. Sampling the minimiser costs $O(L)$ in the counts. For the shifts close to the peak, each pair of blocks has variance $O(\log^2 L)$, so the simultaneous error is of order $\sqrt{(N/L)\log N}\log L$. The two costs balance at $L$ of order $N^{1/3}\log N$. An extremal function of bounded variation gives error $O(N^{1/5}\log^{8/5}(2N))$ by adapting the blocks to its variation (\cref{th:varblocks}). If the length within $s$ of the maximum is $O(s)$ at one minimiser, \cref{th:priority} gives $M(N)=cN+O(1)$.

For the even problem, put $d_k=r_{A,B}(k)-r_{A,B}(-k)$. For \emph{every} sequence of integers $b_N\to\infty$ growing more slowly than every positive power of $N$, imposing $|d_k|\le b_N$ at all shifts increases the minimum by
\[
             (\ce-c)N+O(N^{1/3+o(1)}).
\]
This is \cref{th:trade}. In particular White's equality is equivalent to attaining the bound of \cref{thm:partition} with all $|d_k|=O(\log(2N))$. For error $O_\epsilon(N^{1/3+\epsilon})$ the difference bound may be a constant depending only on $\epsilon>0$. If $\ce>c$, every asymptotically optimal partition has differences of order $N$ at a positive proportion of the shifts.

A second test requires $d_k=0$ on a prescribed set of $m$ shifts in $[1,N-1]$. We cut the blocks at the chosen shifts and match the counts of the two reflected pieces. By \cref{th:pinned} the resulting peak is at most
\[
           \ce N+O\big(N^{1/3}\log(2N)+\sqrt m\,\log^{3/2}(2N)\big).
\]
Thus $\ce=c$ would permit \emph{any} $\lfloor N^{2/3}/\log(2N)\rfloor$ equalities at the error of \cref{thm:partition}. We can even prescribe feasible differences of total variation up to $N^{1/3}\log(2N)$. If $\ce>c$, zeros on a sufficiently fine fixed mesh of relative positions force a linear loss.

We can discard the $j$ largest counts after seeing the partition. By \cref{th:discard} the remaining peak is at least $cN-(2\sqrt{2}/3)\sqrt{jN}$. The same lower bound holds with $c$ replaced by the constrained constant if opposite differences are bounded as in \cref{th:trade}. The restriction also has a converse in mean square. By \cref{th:finitewhite}, a peak below $\ce N$ by $t$ forces $\sum_{k>0}d_k^2\ge16t^3/(27(0.100002)^2)$.

\begin{theorem}[The shift zero]\label{thm:zero}
Every $h\in\cH$ satisfies
\[
\Om(h)\ \ge\ \frac5{12}-\frac1{14}\int_I(2h-1)^2 .
\]
If $\Om(h)=c$ or $\Om(h)=\ce$, then $C_h(0)=\int_Ih(1-h)<\frac38$ and $C_h(0)<\Om(h)-0.006$. For $\Om(h)=c$ the gap exceeds $0.00619$. In particular $0\notin K(h)$.
\end{theorem}
\subsection{Why a short end interval matters}
Suppose that $h\in\cHe$ equals $\frac12$ for $1-w<\abs t<1$. Remove these two intervals and rescale the rest to $[-1,1]$. The result is a function $k\in\cHe$, and a short computation (\cref{lem:scaling}) gives
\begin{equation}\label{eq:idea}
\Om(h)=(1-w)\,\Om(k)+\frac w2 .
\end{equation}
When $h$ stays away from the relevant cap near an endpoint, one can replace a short end interval by the value $1/2$ and restore the mass next to it. For continuous $h$ the increase of the peak is $o(w)$, whereas the scaling identity costs at least $w(1/2-\ce)$ at an even minimum. For a function with jumps the change can cost order $w$ at finitely many shifts. We offset it with an oscillation of size $\sqrt w$.

\subsection{Earlier bounds}
The classical lower bounds include $1-1/\sqrt2$ due to Scherk, $(4-\sqrt6)/5$ due to \'Swierczkowski \cite{Swi58}, and $\sqrt{4-\sqrt{15}}$ due to Moser \cite{Mos59}. White \cite{Whi23} obtained $c>0.379005$ by Fourier analysis and convex programming. Motzkin, Ralston and Selfridge \cite{MRS56} obtained $c\le2/5$ and Haugland \cite{Hau96,Hau16} obtained $c<0.380927$. The strongest lower bound listed in \cite{Tao} on 24 December 2026 was $0.380700126785831$, due to Samar \cite{Sam26}. With the upper construction in \cref{thm:bound}, our bound reduces the length of the resulting interval by more than $25\%$.

The difficulty with one fixed average of the overlaps is quantitative. For every probability $\nu$ on the shifts there is a source with $\int C_h\dx\nu<0.310369$ (\cref{prop:average}). We choose the weights using the low frequencies of the source and keep the difference between opposite shifts. The same proof then restricts the moments of all sources in a small interval above the minimum.

\section{The overlap function}

\subsection{Signed form}
For $h\in\cH$ let $s=2h-1$ on $I$ and $s=0$ outside, and let $A_f(x)=\int_\R f(t)f(t+x)\dx t$. Expanding $4h(t)(1-h(t+x))=(1+s(t))(1-s(t+x))$ and using $\int s=0$ gives, for $0\le x\le2$,
\begin{equation}\label{eq:signed}
4\,C_h(\pm x)=2-x-A_s(x)\mp\int_{1-x}^1\bigl(s(t)-s(-t)\bigr)\dx t .
\end{equation}
If $h$ is even, then $C_h$ is even and $4C_h(x)=2-\abs x-A_s(x)$. The substitution $t\mapsto-t-x$ shows in this case that
\begin{equation}\label{eq:support}
2\,C_h(x)=\int_{-1}^{1-x}\Bigl(h(t)\bigl(1-h(t+x)\bigr)+\bigl(1-h(t)\bigr)h(t+x)\Bigr)\dx t\ \le\ 2-x\qquad(0\le x\le2),
\end{equation}
since $\alpha(1-\beta)+(1-\alpha)\beta\le1$ for $\alpha,\beta\in[0,1]$. Hence $\abs x\le2-2\Om(h)$ for $x\in K(h)$.
The complement $1-h$ of $h\in\cH$ belongs to $\cH$, and $C_{1-h}(x)=C_h(-x)$, so $\Om(1-h)=\Om(h)$.

\begin{proposition}\label[proposition]{prop:exist}
The minima in the definitions of $c$ and $\ce$ are attained.
\end{proposition}
\begin{proof}
Let $h_j\in\cH$ with $\Om(h_j)\to c$. After passing to a subsequence, $h_j\to h$ weakly-$*$ in $L^\infty(I)$ with $h\in\cH$. The product measures $h_j(t)(1-h_j(u))\dx t\dx u$ on $I^2$ converge weakly to $h(t)(1-h(u))\dx t\dx u$, and $C_{h_j}(x)\dx x$ is the image of the former under $(t,u)\mapsto u-t$. Hence $\int C_h\zeta=\lim\int C_{h_j}\zeta\le c\int\zeta$ for every continuous $\zeta\ge0$, so $C_h\le c$ almost everywhere, and everywhere because $C_h$ is continuous. Even functions are preserved in the limit.
\end{proof}

\subsection{Recovery from the signed overlap}

\begin{theorem}[Recovery]\label{thm:determine}
Let $h_1,h_2:I\to[0,1]$ be measurable with $C_{h_1}=C_{h_2}$. Then $h_2(t)=h_1(t)$ for almost all $t$ or $h_2(t)=1-h_1(-t)$ for almost all $t$.
\end{theorem}
\begin{proof}
Write $\hat f(\xi)=\int f(t)e^{-i\xi t}\dx t$, $J=\one_I$, and $2h=J+e+o$ with $e$ even and $o$ odd. Then $2(1-h)=J-e-o$ on $I$. Since $\hat e$ is even and $\hat o$ is odd,
\[
4\,\widehat{C_h}(\xi)=2\hat h(-\xi)\cdot2\,\widehat{(J-h)}(\xi)
=\bigl(\hat J+\hat e-\hat o\bigr)\bigl(\hat J-\hat e-\hat o\bigr)=\bigl(\hat J-\hat o\bigr)^2-\hat e^{\,2}.
\]
Here $\hat J=2\sin\xi/\xi$ and $\hat e$ are real and $\hat o$ is purely imaginary on $\R$. The purely imaginary term is $-2\hat J\hat o$. It determines $\hat o$ outside the zeros of $\hat J$ and hence everywhere. The real part then determines $\hat e^{\,2}$. If two entire functions have the same square, they agree up to a sign, because the product of their sum and difference vanishes identically. So $C_h$ determines $o$ and $\pm e$. Replacing $e$ by $-e$ replaces $h(t)$ by $1-h(-t)$.
\end{proof}

\begin{corollary}\label[corollary]{cor:recoverword}
Let $\{1,\dots,n\}$ be the disjoint union of $A$ and $B$. The numbers of solutions of $a-b=k$, $a\in A$, $b\in B$, for all $k\in\Z$ determine the pair $(A,B)$ up to replacing it by $(n+1-B,\,n+1-A)$.
\end{corollary}
\begin{proof}
Divide $I$ into $n$ equal intervals and let $h$ be the indicator function of those with index in $A$. The function $C_h$ is affine between consecutive multiples of $\frac2n$, and at $x=-\frac{2k}n$ it equals $\frac2n$ times the number of solutions of $a-b=k$. Apply \cref{thm:determine}.
\end{proof}

\paragraph{Finitely many observations.}
For every $h\in\cH$ one can prescribe any finite list of its signed overlaps at nonzero shifts and any finite number of integrals against $L^1$ tests, and realise them simultaneously by indicators $e_n$ of sets of length one, even when symmetry of an even $h$ is required. More precisely, for some $\delta_n\downarrow0$,
\[
       C_{e_n}(y)=C_h(y)-C_h(0)(1-|y|/\delta_n)_++o(1)
                 \quad\text{uniformly in } y .
\]
Since every indicator has zero overlap at zero, the least possible uniform error as an infimum is $C_h(0)$. In particular the infimum of the peak is unchanged by requiring indicators in any such family. See \paperref{Finite-overlaps}{Finite observations and binary partitions, Theorem 2.1 and Corollary 2.2} for the proof for products of any finite order.

\subsection{Variations}
Local minima are taken in $L^\infty(I)$ with unrestricted competitors unless specified otherwise. Let $h\in\cH$ and let $\vp\in L^\infty(I)$ satisfy $\int\vp=0$ and $h+\vp\in\cH$. Then
\begin{equation}\label{eq:var}
C_{h+\vp}=C_h+L_\vp-A_\vp,\qquad L_\vp(x)=\int_I\vp(t)\bigl[\one_I(t+x)-h(t+x)-h(t-x)\bigr]\dx t ,
\end{equation}
where $h$ is extended by zero outside $I$. The bracket lies in $[-1,1]$, so $\abs{L_\vp}\le\norm\vp_1$. If $h$ and $\vp$ are even and $0\le x\le2$, then
\begin{equation}\label{eq:var-even}
L_\vp(x)=-\Phi(x)-2\int_I\vp(t)\,h(t-x)\dx t,\qquad \Phi(x)=\int_{1-x}^1\vp(t)\dx t .
\end{equation}

\section{Functions equal to \texorpdfstring{$\frac12$}{1/2} near the endpoints}

For $0<w<1$ let $E_w=\{t:1-w<\abs t<1\}$.

\begin{lemma}[Scaling identity]\label[lemma]{lem:scaling}
Let $h\in\cH$ with $h=\frac12$ on $E_w$, and let $k(t)=h((1-w)t)$ for $t\in I$. Then $k\in\cH$ and, for $0\le x\le2-2w$,
\begin{equation}\label{eq:scaling}
C_h(\pm x)=(1-w)\,C_k\Bigl(\frac{\pm x}{1-w}\Bigr)+\frac w2\ \pm\ \frac12\int_{1-x-w}^{1-x}\bigl(h(t)-h(-t)\bigr)\dx t .
\end{equation}
If $h$ is even, then $\Om(h)=(1-w)\,\Om(k)+\frac w2\ge\ce+w\bigl(\frac12-\ce\bigr)$.
\end{lemma}
\begin{proof}
The set $E_w$ carries mass $w$, so $\int k=(1-w)^{-1}\int_{\abs t<1-w}h=1$. Let $s=2h-1$ and $s_k=2k-1$, and put $\delta(t)=s(t)-s(-t)$, which vanishes on $(1-w,1)$. Substituting $t\mapsto(1-w)t$ in \eqref{eq:signed} for $k$ gives
\[
4(1-w)\,C_k\Bigl(\frac{\pm x}{1-w}\Bigr)=2-2w-x-A_s(x)\mp\int_{1-w-x}^{1-w}\delta(t)\dx t .
\]
Subtract this from \eqref{eq:signed} for $h$. Since $\delta=0$ on $(1-w,1)$,
\[
4C_h(\pm x)-4(1-w)\,C_k\Bigl(\frac{\pm x}{1-w}\Bigr)
=2w\pm\Bigl(\int_{1-w-x}^{1-w}\delta-\int_{1-x}^{1}\delta\Bigr)
=2w\pm\int_{1-w-x}^{1-x}\delta(t)\dx t ,
\]
and $\delta(t)=2(h(t)-h(-t))$. This is \eqref{eq:scaling}. If $h$ is even, then the integral vanishes, and for $2-2w<x\le2$ we have $A_s(x)=0$ and $C_h(x)=\frac{2-x}4<\frac w2$ by \eqref{eq:signed}. Hence $\Om(h)=(1-w)\Om(k)+\frac w2$, and $\Om(k)\ge\ce$.
\end{proof}

\section{Continuous extremal functions}

\phantomsection\label{proof:cont}
\begin{proof}[Proof of \cref{thm:cont}]
Let $h\in\cHe$ be continuous with $\Om(h)=\ce$. Replacing $h$ by $1-h$ we may assume $a:=h(1)\le\frac12$. Let $b=\sup\{t\in(0,1):h(t)>0\}$. Since $\int h=1$, we have $b\ge\frac12$.

\smallskip
\emph{The variation.} Let $0<w<w_0$ be small, let $Z=(b-w_0,b)\cap(0,1-w)$ and put
\begin{equation}\label{eq:phi}
\vp=\begin{cases}\frac12-h&\text{on }E_w,\\ -\eta\,h&\text{on }Z\cup(-Z),\\ 0&\text{elsewhere,}\end{cases}
\qquad P=\int_{1-w}^1\bigl(\tfrac12-h\bigr),\qquad \eta=\frac{P}{\int_Zh}.
\end{equation}
If $b<1$ we take $w<1-b$. For fixed $w_0$ the integral $\int_Zh$ converges to $\int_{b-w_0}^bh>0$ as $w\to0$, so $\eta\to0$. Hence $h+\vp\in\cHe$ for small $w$, and $h+\vp=\frac12$ on $E_w$. By \cref{lem:scaling} and \eqref{eq:support} there is $x_w\in[0,2-2\ce]$ with
\begin{equation}\label{eq:lower}
C_{h+\vp}(x_w)\ \ge\ \ce+w\bigl(\tfrac12-\ce\bigr).
\end{equation}
We bound the left side from above by \eqref{eq:var}.
If $a=\frac12$, then $\norm\vp_1=o(w)$, and $C_{h+\vp}\le\ce+2\norm\vp_1$ contradicts \eqref{eq:lower}. So $a<\frac12$, and for small $w$ we have $0<P\le\frac w2$, $\vp>0$ on $E_w$ and $\vp\le0$ on $\pm Z$. Negative contributions to $A_\vp(x)$ come only from pairs $t,t+x$ with one point in $E_w$ and the other in $\pm Z$. Therefore $A_\vp\ge-2\eta\norm\vp_{L^1(E_w)}\ge-2\eta w=-o(w)$. The function $\Phi$ in \eqref{eq:var-even} satisfies $0\le\Phi\le P$ on $[0,2-2\ce]$: going inwards from the endpoint, $\vp$ first adds the mass $P$ and then removes it, and $2-2\ce<1+b-w_0$.

\smallskip
\emph{The case $b=1$.} Let $\omega$ be the modulus of continuity of $h$ on $I$ and let $0\le x\le2-2\ce$. In \eqref{eq:var-even} consider first $t\in(1-w_0,1)$. There $t-x\in I$, the integral of $\vp$ is zero and $\norm{\vp}_{L^1(1-w_0,1)}=2P\le w$, so
\[
\Bigl|\,2\int_{1-w_0}^1\vp(t)\,h(t-x)\dx t\,\Bigr|\le2\,\omega(w_0)\,w .
\]
For $t\in(-1,-1+w_0)$ the factor $h(t-x)$ vanishes if $t<-1+x$ and differs from $a$ by at most $\omega(w_0)$ otherwise. Hence
\[
-2\int_{-1}^{-1+w_0}\vp(t)\,h(t-x)\dx t\ \le\ 2a\,\Phi(x)+2\,\omega(w_0)\,w .
\]
Together, $L_\vp(x)\le-(1-2a)\Phi(x)+4\omega(w_0)w\le4\omega(w_0)w$. Inserting this in \eqref{eq:lower} and letting first $w\to0$ and then $w_0\to0$ gives $\frac12-\ce\le0$, a contradiction. So $b<1$, that is, $h=0$ on $[b,1]$.

\smallskip
\emph{The case $b<1$.} Now $h(b)=0$, the extension of $h$ by zero is continuous on $\R$ with modulus of continuity $\omega$, and $P=\eta\int_Zh=\frac w2$. Since $\Phi\ge0$ and $h$ is even, \eqref{eq:var-even} gives for $0\le x\le2-2\ce$
\[
L_\vp(x)\ \le\ -\int_{1-w}^1h(t-x)\dx t+2\eta\int_Zh(t)\bigl[h(t-x)+h(t+x)\bigr]\dx t .
\]
In the first integral $h(t-x)\ge h(1-x)-\omega(w)$. In the second, $h(t-x)\le h(b-x)+\omega(w_0)$ and $h(t+x)\le\omega(w_0)$, because $t+x\ge b-w_0$. Hence
\begin{equation}\label{eq:cost}
L_\vp(x)\ \le\ w\,\bigl[h(b-x)-h(1-x)+3\,\omega(w_0)\bigr] .
\end{equation}
By \eqref{eq:lower}, \eqref{eq:var} and $C_h(x_w)\le\ce$,
\[
h(b-x_w)-h(1-x_w)+3\,\omega(w_0)+o(1)\ \ge\ \tfrac12-\ce,\qquad C_h(x_w)\ge\ce-O(w)\qquad(w\to0).
\]
A limit point $x$ of $x_w$ as $w\to0$ lies in $K(h)$ and satisfies $h(b-x)-h(1-x)+3\omega(w_0)\ge\frac12-\ce$. Letting $w_0\to0$ and using the compactness of $K(h)$ we obtain \eqref{eq:drop}. Here $x>0$, since $h(b)-h(1)=0$. The two points $b-x$ and $1-x$ have distance $1-b$, so $\omega(1-b)\ge\frac12-\ce>0.119$ by \cref{sec:upper}.
\end{proof}

\begin{remark}[Local minimisers]\label[remark]{rem:local}
For continuous $h$ the function $k$ in \cref{lem:scaling} obtained from $h+\vp$ converges to $h$ uniformly as $w\to0$. The conclusion of \cref{thm:cont} therefore holds, with $\Om(h)$ in place of $\ce$, for every continuous $h\in\cHe$ with $\Om(h)<\frac12$ that minimises $\Om$ among the even functions in a neighbourhood of $h$ in $L^\infty(I)$. Functions with jumps are treated in \cref{sec:local}.
\end{remark}

\section{One-sided limits}\label{sec:bv}

Let $h$ have one-sided limits $h(z^\pm)$ at every point. For every $\theta>0$ only finitely many jumps satisfy $\abs{h(z^+)-h(z^-)}>\theta$, and $h$ is continuous outside a countable set. \Cref{thm:bv} follows from the next two statements.

\begin{proposition}\label[proposition]{prop:bad}
Let $h\in\cHe$ have one-sided limits at every point, $\Om(h)=\ce$ and $h(1^-)\le\frac12$. Suppose that
\begin{equation}\label{eq:limsup}
\int_0^1\frac{h(t)}{1-t}\dx t=\infty,\quad\text{or $h$ has bounded variation and}\quad\limsup_{d\to0}\,\frac1{d^2}\int_{1-d}^1h(t)\dx t=\infty .
\end{equation}
Let $F=\{t\in I:0<h(t)<1\}$. Then there is $x\in K(h)$, $0<x<2$, such that $F\cap(F-x)$ has measure zero. Moreover $h$ has a jump at $z=1-x$ with
\begin{equation}\label{eq:jump}
\bigl(1-2h(1^-)\bigr)\bigl(h(z^-)-h(z^+)\bigr)\ \ge\ \tfrac12-\ce .
\end{equation}
\end{proposition}

\begin{lemma}\label[lemma]{lem:packing}
Let $h\in\cHe$, $\Om(h)>\frac13$ and $x\in K(h)$, $x>0$. If $F\cap(F-x)$ has measure zero, then $h\in\{0,1\}$ on a set of measure at least $\frac23$.
\end{lemma}
\begin{proof}
Let $S=I\setminus F$. For almost every $t\in(-1,1-x)$ one of the points $t$, $t+x$ belongs to $S$.
If $x\ge1$, the intervals $(-1,1-x)$ and $(-1+x,1)$ are disjoint, so $\abs S\ge2-x\ge2\Om(h)>\frac23$ by \eqref{eq:support}.
If $x<1$, divide $I$ into the sequences $t,t+x,t+2x,\dots$ with $t\in(-1,-1+x)$. A sequence with $r$ terms contains at least $\lfloor r/2\rfloor$ points of $S$. Write $2=qx+\rho$ with an integer $q\ge2$ and $0\le\rho<x$. There are $q+1$ terms for a set of $t$ of measure $\rho$ and $q$ terms for the rest, so
\[
\abs S\ \ge\ \rho\,\Bigl\lfloor\frac{q+1}2\Bigr\rfloor+(x-\rho)\Bigl\lfloor\frac q2\Bigr\rfloor .
\]
For $q=2$ this is $x$, and $x>\frac23$. For $q=3$ it is $x+\rho=2-2x$, and $x\le\frac23$. For $q\ge4$ we use $\lfloor r/2\rfloor\ge\frac25r$ for $r\ge4$ and obtain $\abs S\ge\frac45$.
\end{proof}

\phantomsection\label{proof:bv}
\begin{proof}[Proof of \cref{thm:bv,cor:steps}]
The condition \eqref{eq:limsup} is the negation of the first alternative in \cref{thm:bv}. If it holds, \cref{prop:bad} provides a shift $x$ to which \cref{lem:packing} applies, and this gives the second alternative. For the corollary we may assume $h(1^-)\le\frac12$. Then $h(1^-)>0$, so the integral in \eqref{eq:hardy} is infinite, and $h$ never takes the values $0$ and $1$. The statement about local minimisers is proved in \cref{sec:local}.
\end{proof}

\begin{proof}[Proof of \cref{prop:bad}]
Let $a=h(1^-)\le\frac12$ and $m(d)=\int_{1-d}^1h$. For $z\in(-1,1)$ put
\[
D(z)=(1-2a)\max\{h(z^-)-h(z^+),0\}\ \le\ 1,\qquad
Y=\bigl\{y\in K(h):\ y>0,\ D(1-y)\ge\tfrac12-\ce\bigr\}.
\]
The set $Y$ is finite. We assume that $F\cap(F-y)$ has positive measure for every $y\in Y$, which includes the case $Y=\varnothing$, and derive a contradiction.

\smallskip
\emph{The scales.} Since $h$ is continuous outside a countable set, almost every point of $F$ has a neighbourhood on which $\delta\le h\le1-\delta$ for some $\delta>0$. By assumption there are therefore $\delta>0$, $m_0>0$ and an even function $\chi\in C_c^\infty((-1,1))$ with $0\le\chi\le1$, $\delta\le h\le1-\delta$ in a neighbourhood of $\supp\chi$ and $A_\chi(y)\ge m_0$ for all $y\in Y$. Let $b_x$ be the bracket in \eqref{eq:var}, let $r,q\in\N$, and put
\[
H(\Theta)=\max_{1\le n\le r}\Bigl(\sup_{\abs x\le2}\Bigl|\int\chi(t)\,b_x(t)\,e^{in\Theta t}\dx t\Bigr|+\Bigl|\int\chi(t)\,e^{in\Theta t}\dx t\Bigr|\Bigr)\qquad(\Theta\ge1).
\]
The function $b_x$ is a combination of translates of $\one_I$ and $h$. The Fourier transform of $\chi$ times a translate of a function $g$ is bounded by a multiple of $\abs{\hat\chi}*\abs{\hat g}$, whatever the translation. Since $\hat\chi\in L^1(\R)$ and $\hat g\in L^2(\R)$, we have $H\in L^2(1,\infty)$. If $h$ has bounded variation, then $H(\Theta)=O(1/\Theta)$ by integration by parts.

We claim that there are sequences $w_0\to0$, $w$ and $\Theta$ with $\operatorname{dist}(\Theta y,2\pi\Z)\le\frac{2\pi}q$ for all $y\in Y$ and
\begin{equation}\label{eq:scales}
\frac w{w_0}\to0,\qquad \frac w{m(w_0)}\to0,\qquad \Theta\,w_0\to0,\qquad \frac{H(\Theta)^2}w\to0 .
\end{equation}
Let $B$ be the set of all $\Theta\ge1$ that satisfy the condition on $Y$. As $\Theta\mapsto(\Theta y)_{y\in Y}$ is a one-parameter subgroup of a torus, its return times to a neighbourhood of $0$ are relatively dense. So there are $\ell,\eta_0>0$ such that every interval of length $\ell$ in $[1,\infty)$ contains an interval of length $\eta_0$ that belongs to $B$.

Suppose that the integral in \eqref{eq:limsup} is infinite. Since $m(d)\le d$, an integration by parts gives $\int_0^1m(d)\,d^{-2}\dx d=\infty$, that is, $\int_1^\infty m(\tau/\Theta)\dx\Theta=\infty$ for every $\tau\in(0,1)$. By monotonicity of $m$ we also have $\int_Bm(\tau/\Theta)\dx\Theta=\infty$. Since $H$ is square integrable, there are arbitrarily large $\Theta\in B$ with $H(\Theta)^2\le\tau^2\,m(\tau/\Theta)$. Put $w_0=\tau/\Theta$ and $w=\tau\,m(w_0)$. Then all four quantities in \eqref{eq:scales} are at most $\tau$, and we let $\tau\to0$.

If $h$ has bounded variation and the upper limit in \eqref{eq:limsup} is infinite, choose $w_0\to0$ with $w_0^{-2}m(w_0)\to\infty$ and put $w=w_0\,m(w_0)^{1/2}$ and $\Theta_0=(w_0\sqrt w)^{-1/2}$. By Dirichlet's theorem on simultaneous approximation there is an integer $1\le j\le q^{\abs Y}$ such that $\Theta=j\Theta_0$ belongs to $B$. Since $w_0^2/w=w_0\,m(w_0)^{-1/2}\to0$, we obtain \eqref{eq:scales} from
\[
\frac w{w_0}=m(w_0)^{1/2},\qquad \frac w{m(w_0)}=\frac{w_0^2}w,\qquad \Theta\,w_0\le q^{\abs Y}\Bigl(\frac{w_0^2}w\Bigr)^{1/4},\qquad \frac{H(\Theta)^2}w=O\Bigl(\frac{w_0^2}w\Bigr)^{1/2}.
\]
All limits below are taken along these sequences.

\smallskip
\emph{The first variation.} Let $\vp_1$ be defined by \eqref{eq:phi} with $b=1$. By \eqref{eq:scales} we have $\eta\to0$, and $P=(\frac12-a)w+o(w)$. As before, $A_{\vp_1}\ge-o(w)$. We claim that for small $\theta>0$ and $0\le x\le2-2\ce$
\begin{equation}\label{eq:L1}
L_{\vp_1}(x)\ \le\ w\,\max\bigl\{0,\ D(z):\ 1-x-w_0<z<1-x\bigr\}+O(\theta w)+o(w) ,
\end{equation}
with constants that depend only on $h$. In \eqref{eq:var-even} the part of the integral with $t$ close to $-1$ contributes at most $2a\Phi(x)+o(w)$, as in the proof of \cref{thm:cont}, and $2a\Phi(x)\le\Phi(x)$. For $t\in(1-w_0,1)$ the argument $t-x$ runs through $Q=(1-x-w_0,1-x)$. For small $w_0$ the interval $Q$ contains at most one jump larger than $\theta$, and $h$ oscillates by at most $2\theta$ on each side of it. If there is no such jump, the contribution is $O(\theta w)$ because $\int_{1-w_0}^1\vp_1=0$. If the jump is at $z\in Q$, let $m_z=\int_{z+x}^1\vp_1\in[0,P]$. Then
\begin{align*}
-2\int_{1-w_0}^1\vp_1(t)\,h(t-x)\dx t&=2m_z\,\bigl(h(z^-)-h(z^+)\bigr)+O(\theta w)\\
&\le2P\max\{h(z^-)-h(z^+),0\}+O(\theta w),
\end{align*}
which proves \eqref{eq:L1}.

Let $G=\bigcup_{y\in Y}(y-w_0,y)$ and let $\beta=\max\{0,D(1-x):x\in K(h)\setminus Y,\ x>0\}$. Since only finitely many jumps exceed a given size, $\beta$ is attained and $\beta<\frac12-\ce$. If $Q$ contains a jump $z$ larger than $\theta$ with $1-z\notin K(h)$, then $C_h(1-z)<\ce$, and $C_h(x)$ stays below $\ce$ by a fixed amount as $w\to0$, because there are finitely many such $z$. With \eqref{eq:L1} we conclude, for $0\le x\le2-2\ce$,
\begin{equation}\label{eq:first}
C_{h+\vp_1}(x)\ \le\ \ce+O(\theta w)+o(w)+\begin{cases}w&\text{if }x\in G,\\ \beta w&\text{if }x\notin G.\end{cases}
\end{equation}

\smallskip
\emph{The second variation.} Let
\begin{equation}\label{eq:fejer}
\Pi_r(\alpha)=\frac2r\sum_{n=1}^r\Bigl(1-\frac n{r+1}\Bigr)\cos n\alpha=\frac{\mathcal F_r(\alpha)-1}r,
\end{equation}
where $\mathcal F_r\ge0$ is the Fej\'er kernel with $\mathcal F_r(0)=r+1$. Thus $\Pi_r(0)=1$ and $\Pi_r\ge-\frac1r$. Put
\[
\vp_2=\eps\,\chi\,(p-\bar p),\quad p(t)=\sum_{n=1}^r\gamma_n\cos(n\Theta t),\quad \gamma_n^2=\frac4r\Bigl(1-\frac n{r+1}\Bigr),\quad \bar p=\frac{\int\chi p}{\int\chi},\quad \eps^2=\frac{2w}{m_0}.
\]
For fixed $r$ and $q$, with constants independent of $w$ and $x$,
\begin{enumerate}
\item $\abs{L_{\vp_2}(x)}\le C\,\eps\,H(\Theta)=o(w)$ by \eqref{eq:scales}, since $\bar p=O(H(\Theta))$;
\item $A_{\vp_2}(x)=\eps^2\bigl(\Pi_r(\Theta x)A_\chi(x)+O(1/\Theta)\bigr)$, because $p(t)p(t+x)$ is the sum of $\frac12\sum\gamma_n^2\cos n\Theta x=\Pi_r(\Theta x)$ and of terms that oscillate in $t$ with frequency at least $\Theta$;
\item $\bigl|\int\vp_1(t)\vp_2(t\pm x)\dx t\bigr|\le\norm{\vp_1}_1\norm{\vp_2}_\infty=O(w\eps)=o(w)$.
\end{enumerate}

\smallskip
\emph{Conclusion.} Let $h_2=h+\vp_1+\vp_2$. For small $w$ the supports of $\vp_1$ and $\vp_2$ are disjoint, $\abs{\vp_2}\le\delta$, and $h_2\in\cHe$ equals $\frac12$ on $E_w$. By \cref{lem:scaling} and \eqref{eq:support}, $\Om(h_2)\ge\ce+w(\frac12-\ce)$ is attained at some $x\in[0,2-2\ce]$. For $x\in G$, say $y-w_0<x<y$, we have $\Theta(y-x)\le\Theta w_0\to0$. If $q$ is large enough in terms of $r$ and then $w$ is small, $\Pi_r(\Theta x)\ge\frac34$ and $A_\chi(x)\ge m_0-o(1)$, so
\[
C_{h_2}(x)\ \le\ \ce+w-\tfrac34\,\eps^2m_0+O(\theta w)+o(w)=\ce-\tfrac12w+O(\theta w)+o(w) .
\]
For $x\in[0,2-2\ce]\setminus G$ we have $A_\chi\le2$ and $\Pi_r\ge-\frac1r$, so
\[
C_{h_2}(x)\ \le\ \ce+\beta w+\tfrac{2\eps^2}r+O(\theta w)+o(w)=\ce+\Bigl(\beta+\frac4{m_0r}+O(\theta)\Bigr)w+o(w).
\]
Since $\beta<\frac12-\ce$, we can choose $\theta$ small, then $r$ and $q$ large, and then $w$ small, so that $\Om(h_2)<\ce+w(\frac12-\ce)$. This is a contradiction.
\end{proof}

\begin{remark}[Small jumps]\label[remark]{rem:jumps}
Let $h\in\cHe$ have one-sided limits everywhere and $\Om(h)=\ce$, and suppose that every jump of $h$ in $(-1,1)$ is smaller than $\frac12-\ce$. Then $h$ is almost everywhere $0$, or almost everywhere $1$, on an interval next to each endpoint. To see this, assume $h(1^-)\le\frac12$ and $\int_{1-\sigma}^1h>0$ for all $\sigma>0$, and let $\vp$ be as in \eqref{eq:phi} with $b=1$. The computation in the first variation in the proof of \cref{prop:bad} gives $L_\vp(x)\le Jw+o(w)$ as first $w\to0$ and then $w_0\to0$, where $J<\frac12-\ce$ is the largest jump. This contradicts \eqref{eq:lower}.
\end{remark}

\section{Local minimisers}\label{sec:local}
For functions with jumps, the variations in \cref{sec:bv} show only that $h$ is not a local minimiser in $L^1$, because the rescaling in \cref{lem:scaling} moves the jumps. With a further repair at every jump they can be made small in $L^\infty$.

\begin{proposition}\label[proposition]{prop:local}
Let $h\in\cHe$ have bounded variation, $M:=\Om(h)<\frac12$ and $h(1^-)\le\frac12$. Suppose that \eqref{eq:limsup} holds and that $h$ is a local minimiser of $\Om$ on $\cHe$ in the norm of $L^\infty(I)$. Then $F\cap(F-x)$ has measure zero for some $x\in K(h)$.
\end{proposition}
\begin{proof}
Suppose that this is false. Put $f=h-\frac12$ on $I$ and $f=0$ outside $I$, so that $C_h(x)=\frac{2-\abs x}4-A_f(x)$ for $\abs x\le2$. Let $C=3(1+\Var(h))$ and let $\theta>0$ be so small that $16\,C\theta\le\frac12-M$. Let $Z\subset(-1,1)$ be the finite set of points at which $h$ has a jump larger than $\theta$, and let $T$ be the set of all differences of two points of $Z\cup\{\pm1\}$.

\smallskip
\emph{Dilation.} Let $Y=T\cap K(h)\cap[0,2)$. By assumption $F\cap(F-y)$ has positive measure for $y\in Y$. The choice of scales in the proof of \cref{prop:bad}, applied to this set $Y$, provides $\chi$, $m_0$ and sequences $w_0$, $w$, $\Theta$ with \eqref{eq:scales}. Put $g(t)=f\bigl(\frac t{1+w}\bigr)$. Then $A_g(x)=(1+w)A_f\bigl(\frac x{1+w}\bigr)$, and $A_f(y)\ge\frac{2-\abs y}4-M$ gives
\begin{equation}\label{eq:dilation}
\frac{2-\abs x}4-A_g(x)\ \le\ M-w\bigl(\tfrac12-M\bigr)\qquad(\abs x\le2).
\end{equation}
This is the scaling identity in the opposite direction. It remains to correct $g$ outside $I$ and near the jumps.

\smallskip
\emph{Repair.} Let $\psi$ be the even function that vanishes on $(0,\infty)$ except on the following intervals. For $z\in Z$, $z>0$, let $\psi=f-g$ on $(z,(1+w)z)$, and let $\psi$ be constant on the adjacent interval of length $w_0$ to the right, where the constant is chosen such that $\psi$ has integral zero over the two intervals together. Let $\psi=-g$ on $(1,1+w)$ and $\psi=-\eta\,(\frac12+g)$ on $(1-w_0,1)$, where $\eta$ is chosen such that $\psi$ has integral zero over $(1-w_0,1+w)$. Put $h'=\frac12+g+\psi$ on $I$.

The constants are at most $w/w_0$ in absolute value, and $\eta\to0$ by \eqref{eq:scales}. The constant at $z$ is negative only if $h(z^+)>h(z^-)+\theta$ and positive only if $h(z^+)<h(z^-)-\theta$. Hence $h'\in\cHe$ for small $w$. A point of $Z$ separates $\frac t{1+w}$ from $t>0$ only if $t\in(z,(1+w)z)$ for some $z\in Z$, and there $h'=h$. Therefore $\norm{h'-h}_\infty\le3\theta$ for small $w$. Moreover $\norm\psi_1\le Cw$, since $\abs{f-g}$ is close to the size of the jump on $(z,(1+w)z)$.

Each of the zero integrals extends over an interval of length at most $3w_0$ whose closure contains a point of $Z\cup\{\pm1\}$. If $x$ has distance at least $4w_0$ from $T$, then $t\mapsto g(t-x)$ oscillates by at most $2\theta$ on each of these intervals. For such $x$ we also have $A_\psi(x)=o(w)$, because $\psi$ tends to zero uniformly outside the intervals of length at most $w$ that start at the points of $Z\cup\{\pm1\}$. Since $A_{g+\psi}(x)=A_g(x)+2\int\psi(t)\,g(t-x)\dx t+A_\psi(x)$, we obtain from \eqref{eq:dilation}
\begin{equation}\label{eq:repaired}
C_{h'}(x)\ \le\ \begin{cases}M-w\bigl(\frac12-M-4C\theta\bigr)+o(w)&\text{if }\operatorname{dist}(x,T)\ge4w_0,\\ M+2Cw&\text{for all }\abs x\le2.\end{cases}
\end{equation}

\smallskip
\emph{The second variation.} Let $\vp_2$ be as in the second variation in the proof of \cref{prop:bad}, but with $\eps^2=4Cw/m_0$. The variation of $h'$ is bounded as $w\to0$, so (i) and (ii) remain true if $L_{\vp_2}$ is formed with $h'$ in place of $h$, and $C_{h'+\vp_2}=C_{h'}+L_{\vp_2}-A_{\vp_2}$. For small $w$ we have $h'+\vp_2\in\cHe$. Near the points of $T\setminus K(h)$ the overlap stays below $M$ by a fixed amount. If $\abs{x-y}<4w_0$ for some $y\in Y$, then the final estimate in the proof of \cref{prop:bad} gives
\[
C_{h'+\vp_2}(x)\ \le\ M+2Cw-\tfrac34\,\eps^2m_0+o(w)=M-Cw+o(w),
\]
and for all other $x\in[0,2]$
\[
C_{h'+\vp_2}(x)\ \le\ M-w\Bigl(\tfrac12-M-4C\theta-\frac{8C}{m_0r}\Bigr)+o(w).
\]
For large $r$ and small $w$ this gives $\Om(h'+\vp_2)<M$. Since $\norm{h'+\vp_2-h}_\infty\le3\theta+o(1)$ and $\theta$ can be chosen arbitrarily small, $h$ is not a local minimiser.
\end{proof}

If $x\ne0$ in \cref{prop:local}, then \cref{lem:packing} applies, and if $x=0$, then $F$ has measure zero. So \cref{thm:bv} holds for local minimisers in $L^\infty(I)$ with $\Om(h)<\frac12$.

\phantomsection\label{proof:step}
\begin{proof}[Proof of \cref{cor:steps} for local minimisers]
Let $h\in\cHe$ be of bounded variation with values in $[\delta,1-\delta]$, and let $f$ be as above. If $\Om(h)<\frac12$, then $h$ satisfies neither alternative in \cref{thm:bv} and is not a local minimiser. Let $\Om(h)\ge\frac12$ and $f\ne0$. For $x\in K(h)$ we have $A_f(x)=\frac{2-\abs x}4-\Om(h)\le-\frac{\abs x}4$, and $x\ne0$ because $A_f(0)>0$. So $A_f<0$ on $K(h)$, and $\Om$ decreases when $f$ is replaced by $(1-\sigma)f$ with small $\sigma>0$. If $f=0$, take a bounded even function $u\ne0$ on $I$ with integral zero. Then $C_{h+\sigma u}(x)=\frac{2-\abs x}4-\sigma^2A_u(x)$, and $A_u(0)>0$ implies $\Om(h+\sigma u)<\frac12$ for small $\sigma>0$.
\end{proof}

\subsection{Saturation in density without endpoint limits}

The threshold condition also gives information when the function has no traces. For $y>0$ the point $1-y$ is the other argument of a pair whose right endpoint is $1$. Only the behaviour at such points, for contact shifts $y$, enters the next result.

\begin{theorem}[Endpoint density]\label{th:density}
Suppose $h$ is an even local minimiser among even functions, $M=\Om(h)<1/2$ and $0\notin K(h)$. Let $\nu$ be any symmetric stationary probability, so $\int L_v\dd\nu\ge0$ for every feasible even first variation. Put $\mu=2\nu|_{(0,2)}$. If, for $\mu$-almost every $y$,
\begin{equation}\label{eq:vmo}
 \inf_{a\in\R}\frac1{2d}\int_{1-y-d}^{1-y+d}|h(t)-a|\dd t\longrightarrow0,
\end{equation}
then there is a single $\sigma\in\{0,1\}$ such that
\[
             \lim_{d\downarrow0}\frac{|\{t\in(1-d,1):h(t)=\sigma\}|}{d}=1 .
\]
The same $\sigma$ works at the other end. In particular the conclusion holds for every even extremal function for which \eqref{eq:vmo} holds at the indicated cuts of one stationary probability. If one such probability has a density, then $h$ equals the same cap almost everywhere on intervals adjoining both ends.
\end{theorem}

\begin{proof}
Separation of the feasible first variations on $K(h)$ from strictly negative functions gives a stationary probability. Reflection makes it symmetric. Write $U_1=h$, $U_2=J-h$ and
\[
 P_1=U_2*\nu-\lambda/2,\quad P_2=U_1*\nu+\lambda/2,\quad
 L=\min(P_1,P_2),\quad V=P_1-P_2 .
\]
Stationarity means that $h$ minimises the linear functional with coefficient $(U_2-U_1)*\nu$ among all capped functions of mass one, by symmetry. Taking a median $\lambda$ of this coefficient on $I$ gives $\sum U_iP_i=L$ there. In particular $h=0$ where $V>0$ and $h=1$ where $V<0$ in $I$.

The crucial point is that the average of $L$ on \emph{either} side of $1$ tends to $M/2$. To see this put $D=M-C_h$, $\Delta=\int[D(y+d)+D(y-d)]\dd\nu(y)$ and $b=\max K(h)<2$. Let $I_d,O_d$ be twice the averages of $L$ on $(1-d,1)$ and $(1,1+d)$ respectively. Then
\begin{equation}\label{eq:strips}
 O_d+\frac{2+d-b}{2d}\Delta\le M+O(d),\qquad
 I_d-\frac{2-d-b}{2d}\Delta\ge M-O(d).
\end{equation}
Here is the calculation. Each of the two shifts by $\pm d$ of both $U_i$ gives $\sum_i\int P_i(t)[U_i(t\mp d)-U_i(t)]\dd t=-\Delta$. The two correlations are evaluated at opposite displacements from $y$. On the common parts of the intervals the integrands, summed over colours, are nonnegative by the threshold rule. Divide by $d$ and sum over the shifts. The common parts contribute $X\ge0$, the entering strips contribute $Z\ge O_d$ and the lost strips give $-I_d$. Thus
$X+Z=I_d-2\Delta/d$.

Now weight $U_i(t-d)-U_i(t)$ by $1+t$ and $U_i(t+d)-U_i(t)$ by $1-t$. The common parts contribute some $Y\in[0,2X]$, the entering strips $2Z+O(d)$ and the lost strips $O(d)$. Changing variables in the two factors gives
\[
 Y+2Z=2M-(2+d)\Delta/d+
       d^{-1}\int y[D(y+d)-D(y-d)]\dd\nu(y)+O(d).
\]
Indeed the two weights of $C_h(y\pm d)$ add to $2+d\mp y$ and the constant threshold terms cancel since both masses are one. The last integral has modulus at most $b\Delta$. Using $2O_d\le Y+2Z\le2X+2Z$ proves \eqref{eq:strips}.

Near $1$ we have $P_1+P_2=1/2$, since $K(h)$ avoids $0,\pm2$. Moreover $V$ has vanishing mean oscillation on the intervals $(1-d,1+d)$ by \eqref{eq:vmo}, Fubini and bounded convergence. One may take the interval mean at each cut as the approximating constant, at a cost of at most twice the infimum. The same holds for $L=1/4-|V|/2$, so $I_d-O_d=o(1)$. Equation \eqref{eq:strips} now gives $I_d,O_d\to M$. In particular
\[
 \left|\frac1d\int_{1-d}^1 V\right|\longrightarrow \tfrac12-M>0 .
\]
The average is continuous in $d>0$ and hence has an eventual sign. Vanishing mean oscillation forces this strict sign on a fraction tending to one of the interval. Apply the threshold rule. For an absolutely continuous $\mu$, \eqref{eq:vmo} follows by Lebesgue differentiation. In that case $V$ is continuous by translation continuity of the density in $L^1$, so the strict sign persists throughout an end interval.
\end{proof}

\begin{corollary}\label[corollary]{cor:energy}
For an even extremal function in either problem it suffices that
\[
      \int_{I'\!}|h(t+s)-h(t)|^2\dd t=o(|s|)
\]
on every compact subinterval $I'$ of $(-1,1)$. In particular no such function can be strictly fractional almost everywhere near an endpoint.
\end{corollary}
\begin{proof}
On a length $2d$ interval about an interior point, the double integral of the squared difference is at most $\int_{-2d}^{2d}o(|s|)\dd s=o(d^2)$. This gives \eqref{eq:vmo} at every interior point. Apply \cref{thm:zero,th:density}.
\end{proof}

\begin{proposition}[A critical translation estimate]\label[proposition]{prop:critical}
Let $f$ be real, even, supported on $I$, of integral zero and in $L^2$. Suppose $g=f-aJ$ satisfies $\|g(\cdot+t)-g\|_2^2=o(|t|)$ for some $a\in\R$. If a symmetric probability $\nu$ on the maximisers of $(2-|y|)_+/4-A_f(y)$ has $f*\nu$ constant almost everywhere on $I$, then $f=0$.

Consequently an even $h\in\cH$ strictly fractional almost everywhere, with $h-aJ$ satisfying this translation estimate for some $a$, cannot be a local minimum even among even functions. This includes the case of a contact at zero.
\end{proposition}
\begin{proof}
Put $Qv=v*\nu$, $Qf=\kappa$ on $I$ and $D_\lambda f(t)=\lambda^{-1/2}f(t/\lambda)$. The profile has integral one, so its maximum $M$ is positive and the contacts stay away from $\pm2$. We have $\langle f,Qf\rangle=0$, hence $\ell=\int|y|\dd\nu=2-4M$. Comparing the profile at a contact $y$ and at $y/\lambda$ gives
\[
       \langle D_\lambda f,QD_\lambda f\rangle
           =\int A_f(y/\lambda)\dd\nu(y)\ge(1-\lambda^{-1})\ell/4
           \qquad(\lambda>1).
\]
Set $\lambda=1+\epsilon$ and split $\delta=D_\lambda f-f$ into its interior and exterior parts $r,b$. Then $\|r\|_2^2=o(\epsilon)$ and $\|b\|_2^2=2a^2\epsilon+o(\epsilon)$. Indeed smoothing $g$ with a smooth compactly supported probability kernel at scale $\epsilon$ costs $o(\sqrt\epsilon)$ in $L^2$ and gives derivative norm $o(1/\sqrt\epsilon)$ by subtracting $g$ inside the derivative integral. Integration in the dilation parameter gives the interior estimate since the supports are bounded. The translation bound across the endpoints gives $\int_{1-\epsilon}^1g^2=o(\epsilon)$, so $b$ has mean-square limit $a$ on the exterior strips.

Put $p=\nu(\{0\})$. The potential $Qg$ satisfies the same translation bound by contraction. Its mean-square traces on the two sides of $1$ agree whenever one exists. Indeed the mean of $|Qg(s)-Qg(t)|^2$ over the two adjacent strips is bounded by $\epsilon^{-2}\int_0^{2\epsilon}o(t)\dd t=o(1)$. Inside, $Qg=\kappa-aQJ$ has a trace, and $QJ$ has jump $-p$ at $1$. Thus $Qf$ has exterior trace $\kappa-ap$ at either end. Since $\int\delta=0$,
\[
 \langle\delta,Qf\rangle=-2a^2p\epsilon+o(\epsilon),\qquad
 \langle\delta,Q\delta\rangle=2a^2p\epsilon+o(\epsilon).
\]
For the second identity the cross terms with $r$ are negligible by contraction. The two exterior strips cannot interact and nonzero displacements within one strip cost at most $\|b\|_2^2\nu(0<|y|\le\epsilon)=o(\epsilon)$. Expansion gives $\ell/4\le-2a^2p$. Thus $\nu=\delta_0$, and $f$ is constant and has integral zero.

For an even local minimum with $0<h<1$ almost everywhere, the threshold rule in \cref{th:density} gives $Q(h-J/2)$ constant on $I$. The rule itself needs no restriction on the maximum or the contacts. The only remaining candidate $J/2$ admits an improving small multiple of any nonzero bounded even mean-zero variation, since its autocorrelation is positive near zero and zero is the sole contact of $J/2$.
\end{proof}

\section{Contact intervals without symmetry}\label{sec:nosym}
\subsection{Nearly even functions}
The scaling identity \eqref{eq:scaling} holds without symmetry, and the last term is small if $h$ is close to an even function.

\begin{proposition}[A signed test at the two ends]\label[proposition]{prop:nearly}
Let $h$ be a local minimum with unrestricted competitors, $M=\Om(h)$ and $0\notin K(h)$. For $y\in K(h)$ put $l_y=-1+|y|$ and $r_y=1-|y|$. Let $\nu$ be any stationary probability on $K(h)$. If $h$ is continuous at $l_y,r_y$ for $\nu$-almost every $y$, then either $h$ equals one cap almost everywhere on an interval adjoining at least one end, or
\[
        \int\operatorname{sgn}(y)\,[h(l_y)-h(r_y)]\dd\nu(y)=1-2M .
\]
In particular every continuous minimiser for $c$ with $\|h-h(-\,\cdot)\|_\infty<1-2c$ is identically zero or one near at least one endpoint. Here $1-2c>0.23829032$.
\end{proposition}
\begin{proof}
Use the separation and median argument of \cref{th:density} without symmetrising. Keep its definitions except that now
\[
 P_1(t)=\int (J-h)(t+y)\dd\nu(y)-\lambda/2,\qquad
 P_2(t)=\int h(t-y)\dd\nu(y)+\lambda/2 .
\]
Take $I_d,O_d$ to be the sums of the two interior and exterior averages of $L$ respectively, one at each end. With $b=\max_{K(h)}|y|$ the proof of \eqref{eq:strips} applies unchanged. Indeed the two translated integrals are still $-\Delta$ and the weights of $C_h(y\pm d)$ still add to $2+d\mp y$ before integration in $y$.

Both potentials are continuous at $\pm1$ by dominated convergence, taking the representative continuous at the indicated cuts. Thus $I_d-O_d\to0$ and \eqref{eq:strips} gives $\Delta=o(d)$ and $L(-1)+L(1)=M$. Since $2L=P_1+P_2-|V|$, evaluation at both ends gives
\[
 1-2M=|V(-1)|+|V(1)|
             +\int\operatorname{sgn}(y)[h(l_y)-h(r_y)]\dd\nu(y).
\]
If either potential difference is nonzero, the threshold rule forces a constant cap on that end interval. Otherwise the claimed identity follows. For a global minimiser apply \cref{thm:zero,thm:bound}.
\end{proof}

\subsection{Piecewise analytic functions}

\phantomsection\label{proof:contact}
\begin{proof}[Proof of \cref{thm:contact}]
Let $M=\Om(h)$ and suppose that neither (i) nor (ii) holds. Let $z_0<\dots<z_r$ be the endpoints of the intervals in the definition. On an interval of shifts that contains none of the numbers $z_i-z_j$, the function $C_h$ is a finite sum of integrals of analytic functions over intervals whose endpoints are affine functions of $x$. Hence $C_h$ is piecewise analytic on $[-2,2]$. Since (i) does not hold, $K(h)$ is finite, and there are $\kappa>0$ and $J\in\N$ with
\begin{equation}\label{eq:order}
C_h(x)\ \le\ M-\kappa\operatorname{dist}(x,K(h))^J\qquad(\abs x\le2).
\end{equation}
Up to finitely many points, the set where $0<h<1$ is a finite union of open intervals. Since (ii) does not hold, there are $\delta>0$ and $\chi\in C_c^\infty((-1,1))$ with $0\le\chi\le1$ such that $\delta\le h\le1-\delta$ in a neighbourhood of $\supp\chi$ and $m_0:=\min_{y\in K(h)}A_\chi(y)>0$.

\smallskip
\emph{A space of oscillating functions.} Let $N=J\abs{K(h)}+2$. For frequencies $\Theta_1<\dots<\Theta_N$ and $b\in\R^N$ with $\sum b_n^2=1$ put
\[
\psi_b(t)=\chi(t)\sum_{n=1}^Nb_n\cos\Theta_nt .
\]
By Dirichlet's theorem the frequencies can be chosen arbitrarily large, with arbitrarily large gaps, and such that $\operatorname{dist}(\Theta_ny,2\pi\Z)\le\frac{2\pi}7$ for all $n$ and all $y\in K(h)$. The product $\psi_b(t)\psi_b(t+y)$ is the sum of $\frac12\chi(t)\chi(t+y)\sum b_n^2\cos\Theta_ny$ and of terms that oscillate in $t$ with one of the frequencies $\Theta_n\pm\Theta_k$. Since $\cos\frac{2\pi}7>\frac12$, a suitable choice of the frequencies gives
\begin{equation}\label{eq:positive}
A_{\psi_b}(y)\ \ge\ \tfrac18\,m_0\qquad\text{for all }y\in K(h)\text{ and all }b .
\end{equation}

\emph{Vanishing first variation.} The function $L_\psi(x)=\int\psi(t)\bigl[\one_I(t+x)-h(t+x)-h(t-x)\bigr]\dx t$ in \eqref{eq:var} is a sum of convolutions with $\psi\in C_c^\infty$, so it is smooth in $x$. The conditions
\[
\int\psi_b=0,\qquad L_{\psi_b}^{(j)}(y)=0\quad(0\le j<J,\ y\in K(h))
\]
are $N-1$ linear equations for $b\in\R^N$. Let $b$ be a solution with $\sum b_n^2=1$ and $\psi=\psi_b$. By Taylor's formula there is a constant $B$ with $\abs{L_\psi(x)}\le B\operatorname{dist}(x,K(h))^J$ for $\abs x\le2$.

\smallskip
\emph{Conclusion.} For small $\eps>0$ we have $h+\eps\psi\in\cH$, and by \eqref{eq:var} and \eqref{eq:order}
\[
C_{h+\eps\psi}(x)\ \le\ M-(\kappa-\eps B)\operatorname{dist}(x,K(h))^J-\eps^2A_\psi(x)\qquad(\abs x\le2).
\]
By \eqref{eq:positive} there is a neighbourhood $U$ of $K(h)$ with $A_\psi\ge\frac1{16}m_0$ on $U$. If $\eps B\le\frac\kappa2$, the right side is at most $M-\frac1{16}\eps^2m_0$ on $U$. Outside $U$ it is at most $M-\frac\kappa2\operatorname{dist}(x,K(h))^J+\eps^2\norm\psi_2^2$, which is less than $M$ for small $\eps$. So $\Om(h+\eps\psi)<M$, while $\norm{\eps\psi}_\infty\to0$ as $\eps\to0$. This is a contradiction.
\end{proof}

If $h$ is even, then $\chi$ can be chosen even, and $h+\eps\psi$ is even. So \cref{thm:contact} also holds for even functions with $\ce$ and $\cHe$ in place of $c$ and $\cH$.

\phantomsection\label{proof:analytic}
\begin{proof}[Proof of \cref{cor:analytic}]
The function $C_h$ is real analytic on $[0,2]$ and on $[-2,0]$, and $C_h(\pm2)=0<\Om(h)$, so it is not constant on any interval on which it equals $\Om(h)$. Since $\int h=1$, the function $h$ is neither identically $0$ nor identically $1$, and it takes these values at finitely many points only. So neither alternative of \cref{thm:contact} holds.
\end{proof}

\begin{corollary}[Prescribed linear observations]\label[corollary]{cor:preserve}
In \cref{thm:contact} one can also restrict competitors to have the same integrals against any fixed finite list of $L^1(I)$ functions.
\end{corollary}
\begin{proof}
Increase $N$ in the oscillation argument by the length of the list and impose the corresponding homogeneous linear equations on $b$. The uniform positivity in \eqref{eq:positive} applies to the enlarged finite sphere.
\end{proof}
\subsection{Twelve equal steps}
Let $h$ have $n$ equal steps with heights $h_0,\dots,h_{n-1}$. Its overlap function is affine between the shifts $\frac{2k}n$, and
\[
C_h\bigl(\tfrac{2k}n\bigr)=\frac2n\sum_{i}h_i\,(1-h_{i+k}),\qquad 0\le i,\,i+k\le n-1 .
\]

\phantomsection\label{proof:twelve}
\begin{proof}[Proof of \cref{thm:twelve}]
The function with heights
\begin{equation}\label{eq:witness}
\tfrac1{272}\,(0,\,102,\,129,\,151,\,197,\,225,\,266,\,180,\,151,\,129,\,102,\,0)
\end{equation}
belongs to $\cH$, and evaluating the $23$ sums gives $\Om(h)=\frac{3535}{9248}$, attained at $k=\pm2$. This small example already separates the minima. For the sharper upper bound take the twelve integers in \texttt{verify\_twelve.py} with denominator $10^{15}$. The same sums give the stated terminating decimal, with maximum at $k=-2$.

Let $h$ be even with twelve steps and put $v_i=2h_i-1$ for $0\le i\le5$ and $(u_0,\dots,u_{11})=(v_0,\dots,v_5,v_5,\dots,v_0)$. Then $v\in[-1,1]^6$, $\sum v_i=0$, and by \eqref{eq:signed}
\[
24\,C_h\bigl(\tfrac{2k}{12}\bigr)=f_k(v):=12-k-\sum_{i=0}^{11-k}u_iu_{i+k}\qquad(0\le k\le11).
\]

\paragraph{Identifying the optimum.}
Seek $x$ with $x_0=-1$, $\sum x_i=0$ and $f_1(x)=\cdots=f_4(x)=F$. Write $g_k=\nabla f_k(x)$ and use weights $w_1,\ldots,w_4$ of sum one. For $a=\sum_{k=1}^4w_kg_k$ impose $a_i=a_5$ for $1\le i\le4$. The three differences $f_i-f_4$ and four differences $a_i-a_5$ form a quadratic system $\Phi(z)=0$ in $z=(x_1,\ldots,x_4,w_1,w_2,w_3)$. The solution is near
\[
 (-0.224649,-0.069655,0.097385,0.386066,0.091331,0.345953,0.376691).
\]
Throughout this section the finite rational comparisons are in \texttt{verify\_twelve.py}. For the centre $z_0$ given there to $27$ decimal places, put $B=\Phi'(z_0)^{-1}$ and $\rho=10^{-23}$. We have
\[
 \|B\Phi(z_0)\|_\infty<\rho/100,\qquad
 \rho\sum_j\|B(\Phi'(z_0+e_j)-\Phi'(z_0))\|_\infty<1/100 .
\]
Since $\Phi'$ is affine, $z\mapsto z-B\Phi(z)$ contracts the closed sup norm ball of radius $\rho$ into itself. At the root all weights are positive, all $|x_i|<1$ for $i>0$, $a_0>a_5$, and the other lags have strictly smaller values. The enclosures in the theorem hold for $F/24$.

\paragraph{Allowing the weights to move.}
The weighted Hessian alone is indefinite on the mass hyperplane. Use the weights $w_k(1+g_k\cdot d)$ at $v=x+d$ instead. With $H_k=-\nabla^2 f_k$, put
\[
 T=\sum_{k=1}^4 w_k(2g_kg_k^{\mathsf T}-H_k).
\]
On $\sum d_i=0$ we have $d^{\mathsf T}Td\ge0.17\|d\|_2^2$. Indeed at $z_0$ the matrix $T-0.18\,\mathrm{Id}$ has positive elimination pivots in the basis $e_i-e_5$, $0\le i<5$. Passing to the root changes each coordinate of $x,w$ by at most $4\rho$. The row sums of $H_k$ are at most $4$, so $|g_{k,i}|\le4$ and each entry of $T$ changes by less than $2000\rho$. These bounds also give a change of less than $10\rho$ in $f_1/24$.

For $\|d\|_\infty\le1/200$ all four adjusted weights are positive since $\|g_k\|_1<8$. We obtain
\begin{align*}
 \sum_{k=1}^4 w_k(1+g_k\cdot d)(f_k(x+d)-F)
 &= (a_0-a_5)d_0+\tfrac12 d^{\mathsf T}Td
   -\tfrac12\sum_{k=1}^4 w_k(g_k\cdot d)d^{\mathsf T}H_kd\\
 &\ge \tfrac12(0.17-4\cdot8/200)\|d\|_2^2 ,
\end{align*}
since $d_0\ge0$. Thus every distinct feasible point in this neighbourhood has a larger peak.

\paragraph{Excluding the rest of the cube.}
Let $Q\subset[-1,1]^6$ be a box with centre $m$ and half-widths $r_i$. The Hessian of $f_k$ has entries $-H^{(k)}_{ij}$ with integers $H^{(k)}_{ij}\ge0$. If $v\in Q$ and $\sum v_i=0$, then $\sum(v_i-m_i)=-\sum m_i$, and for every real $\lambda$
\begin{equation}\label{eq:box}
f_k(v)\ \ge\ f_k(m)-\lambda\sum_im_i-\sum_i\bigl|\partial_if_k(m)-\lambda\bigr|\,r_i-\tfrac12\sum_{i,j}H^{(k)}_{ij}r_ir_j .
\end{equation}
Start with $[-1,1]^6$ restricted to $v_0\le0$ by complementation. Tighten the coordinate bounds using $\sum v_i=0$. A box within sup distance $0.0049$ of the centre vector $x(z_0)$ belongs to the preceding neighbourhood. Otherwise discard the box if for some $1\le k\le5$ and $\lambda\in\{\partial_i f_k(m)\}$ the right side of \eqref{eq:box} exceeds $24\cdot0.382258834170854$. Bisect a longest side if neither test succeeds. All corners are dyadic. After $131\,096$ bisections the integer comparisons put $1099$ boxes in the neighbourhood and discard the other $129\,998$. This proves global optimality and uniqueness up to complementation.
\end{proof}

Numerical searches gave matching values for $U_n$ and $S_n$ for $n\le11$ and suggested $U_{14}<S_{14}$. For larger $n$ see \cref{sec:even}.

\subsection{The mean square}

\begin{proposition}\label[proposition]{prop:square}
Let $h\in\cH$ and $h_{\mathrm e}(t)=\frac12(h(t)+h(-t))$. Then $\abs{\widehat{C_h}(\xi)}\ge\abs{\widehat{C_{h_{\mathrm e}}}(\xi)}$ for all $\xi\in\R$, and $\norm{C_h}_2>\norm{C_{h_{\mathrm e}}}_2$ unless $h$ is even.
\end{proposition}
\begin{proof}
In the notation of the proof of \cref{thm:determine} write $\hat o=i\beta$ with a real function $\beta$. Then $4\widehat{C_h}=\hat J^2-\hat e^{\,2}-\beta^2-2i\hat J\beta$, and the same formula with $\beta=0$ holds for $h_{\mathrm e}$. Hence
\[
16\,\bigl(\abs{\widehat{C_h}}^2-\abs{\widehat{C_{h_{\mathrm e}}}}^2\bigr)=\beta^4+2\beta^2\bigl(\hat J^2+\hat e^{\,2}\bigr)\ \ge\ 0 .
\]
If the two norms are equal, then $\beta=0$ by Plancherel's theorem, and $h$ is even.
\end{proof}

\section{Approximation on equal cells}\label{sec:grid}

The sampling kernel must control two errors. On the whole line we want the sampled correlations to equal the integrals. On restricting to $I$ we must restore two lost masses without exceeding the cap. At a nonzero shift at least one outer cell is absent in each factor. This reduces the second error. The gap at shift zero makes this saving available at the maximum.

\begin{lemma}\label[lemma]{lem:kernel}
Use $\widehat u(x)=\int u(\xi)e^{-2\pi ix\xi}\dx\xi$ in this section. There exists an even probability density $K=O((1+|x|)^{-3})$ with $\widehat K$ supported on $[-1/2,1/2]$ such that, for $R(x)=\lfloor |x|+1/2\rfloor$ and $A=\int R K$,
\[
 2A<1.397274144602,\qquad 2A-1+\int_{-1/2}^{1/2}K<0.822862761658 .
\]
\end{lemma}
\begin{proof}
Write $U_j(t)$ here for the Chebyshev polynomials of the second kind. Put
\[
 p=\sum_{j=0}^4 a_j U_{2j},\qquad
 (a_0,\ldots,a_4)=\left(1,-\frac{126537}{1562500},-\frac{1571}{800000},
 -\frac{81817}{10^8},-\frac{152963}{5\cdot10^8}\right).
\]
Since $\abs{U_j}\le j+1$ on $[-1,1]$, we have $p>0$ there. Set
\[
 v(t)=(1-t^2)_+^{1/2}p(t),\quad
 H=\int v^2=\frac{50317316487140525126357}{36373837500000000000000},
\]
\[
 u(\xi)=2v(4\xi)/\sqrt H,\qquad K=|\widehat u|^2 .
\]
Plancherel gives $\int K=1$ and $\widehat K=u*u\ge0$ has the required support. The square roots at the endpoints give $\widehat v(x)=O(|x|^{-3/2})$. Indeed, integrate by parts once, cut off the two end intervals of length $1/|x|$ in the integral of $v'$, and integrate by parts again on the remainder.

We first compute
\begin{equation}\label{eq:moment}
 \int |x|K(x)\dx x=\frac1H\sum_{j=0}^4(2j+1)a_j^2 .
\end{equation}
For the Hilbert transform with kernel $\mathrm{pv}(1/\pi t)$,
$\mathcal H((1-t^2)_+^{1/2}U_j)=T_{j+1}$ on $(-1,1)$, where $T_j$ are the Chebyshev polynomials of the first kind. For $j=0$ this is the real part of $z-\sqrt{z^2-1}$ on the cut, by the substitution $t=\cos\theta$ in the Cauchy integral. The recurrence for $U_j$ gives $2t^2-1$ at $j=1$ and thereafter the recurrence for $T_j$ by orthogonality. Differentiate, using $T_{j+1}'=(j+1)U_j$. Pairing with $v$ gives
\[
 2\pi\int |x||\widehat v(x)|^2\dx x
   =\langle v,(\mathcal H v)'\rangle
   =\frac{\pi}{2}\sum_j(2j+1)a_j^2 .
\]
For this pairing one can first test on smooth functions supported in the open interval. Dilating $v$ slightly inward and mollifying gives convergence in $H^{1/2}(\R)$ by the decay just proved. Rescaling gives \eqref{eq:moment}.

Since $R*\one_{[-1/2,1/2]}=|x|$, on $|\xi|<1$ we have
\[
 \widehat{R-|x|}(\xi)=-\frac{1}{2\pi^2\xi^2}
                  \left(\frac{\pi\xi}{\sin\pi\xi}-1\right).
\]
In distributions this follows by using $(|x|)''=2\delta_0$ and the double zero of the expression in parentheses. Pairing with $\widehat K$ is justified first for a smooth approximation of $u$ with slightly larger support, then by $L^2$ convergence, since $R-|x|$ is bounded.

Write $z/\sin z=\sum_{j\ge0}\beta_j z^{2j}$. The sine product gives $\beta_j>0$. With $H_r=\int \xi^{2r}\widehat K(\xi)\dx\xi$, the two rational comparisons follow from
\begin{align*}
 2A&\le \frac2H\sum_j(2j+1)a_j^2-
               \sum_{j=1}^{16}\beta_j\pi^{2j-2}H_{j-1},\\
 \int_{-1/2}^{1/2}K&\le\sum_{r=0}^{8}\frac{(-1)^r\pi^{2r}H_r}{(2r+1)!}.
\end{align*}
The second inequality integrates the upper Taylor polynomial for $\sin(\pi\xi)/(\pi\xi)$. To reproduce the arithmetic write $p(t)=\sum b_l t^{2l}$. Then
\[
 m_r=\int \xi^{2r}u(\xi)\dx\xi
 =\frac{\pi}{4\sqrt H\,16^r}\sum_l\frac{b_l}{4^{r+l}}\frac{\binom{2r+2l}{r+l}}{r+l+1},
 \quad H_r=\sum_{j=0}^r\binom{2r}{2j}m_jm_{r-j}.
\]
The file \texttt{verify\_grid.py} uses the two consecutive multiples of $10^{-15}$ enclosing $\pi$ from Machin's formula and computes the $\beta_j$ by series division.
\end{proof}

\phantomsection\label{proof:rate}
\begin{proof}[Proof of \cref{thm:rate}]
Choose a minimiser $h$ for the relevant class. Put $\delta=2/n$, $x_j=-1+\delta(j+1/2)$, and take $K,A$ from \cref{lem:kernel}.

\emph{Sampling.} Let $g=J-h$, $K_\delta(x)=\delta^{-1}K(x/\delta)$ and
$p_j=(h*K_\delta)(x_j)$, $q_j=(g*K_\delta)(x_j)$ for $j\in\Z$.
By Poisson summation $\delta\sum_jK_\delta(x-x_j)=1$, so
$\delta\sum_jp_j=\delta\sum_jq_j=1$. The product of $h*K_\delta$ and a translate of $g*K_\delta$ has Fourier transform supported on $[-1/\delta,1/\delta]$ and vanishing at the endpoints. The decay in \cref{lem:kernel} gives uniform convergence of the periodisations. Thus
\[
 \delta\sum_{j\in\Z}p_j q_{j+k}=(C_h*K_\delta*K_\delta)(k\delta)\le\Om(h).
\]

\emph{Restoring the cap and mass.} For $0\le j<n$ put
\[
 r_j=1-p_j-q_j=\int_{j+1/2}^\infty K+\int_{n-j-1/2}^\infty K,
 \qquad D=\delta\sum_{j=0}^{n-1}r_j\le\delta A.
\]
The sum of the two masses outside the grid is $D$. Write them as $\tau D,(1-\tau)D$, respectively, and set $p'_j=p_j+\tau r_j$ and $q'_j=q_j+(1-\tau)r_j$. These sum to one cell by cell. The heights $p'_j$ define an admissible $h'$ of the required symmetry. For $|k|<n$ let $J_k=\{j:0\le j,j+k<n\}$. On this set
$p'_jq'_{j+k}-p_jq_{j+k}\le\tau r_j+(1-\tau)r_{j+k}$.
The two vacancy sums are equal by $r_j=r_{n-1-j}$. It follows that
\begin{equation}\label{eq:saved}
 C_{h'}(k\delta)\le(C_h*K_\delta*K_\delta)(k\delta)
       +D-\delta\sum_{j=0}^{|k|-1}r_j .
\end{equation}
When $k\ne0$ the last sum includes $r_0\ge(1-\int_{-1/2}^{1/2}K)/2$. This proves the claimed finite bound at every nonzero lag.

For $n\ge600$, $\Om(h')\le\ce+1.397275/n<23/60$. By \cref{thm:zero}, a function maximised at zero has peak at least $23/60$. Hence some nonzero grid lag maximises $C_{h'}$. For $1\le n<600$ take the cell averages of the even $1712$-cell function of \cref{sec:upper}. The integer check in \texttt{verify\_grid.py} gives peak less than $0.38074+1/(2n)$ in every case. Indeed if the original heights are $a_i/2^{30}$, the new heights have denominator $1712\cdot 2^{30}$ and numerators
$\sum_i a_i |[in,(i+1)n]\cap[1712j,1712(j+1)]|$.
Apply \cref{thm:bound}.

Finally the smoothed overlap in \eqref{eq:saved} tends uniformly to $C_h$, while $\Om(h')\ge\Om(h)$. Since zero is inactive for $h$, any maximising grid index has $|k|\to\infty$. The sum of the first tails in $r_j$, for $0\le j<|k|$, tends to $A/2$. Multiplying \eqref{eq:saved} by $n$ now gives $\limsup n a_n\le A$.
\end{proof}

For a real number $z$, the strict lower inequality $c>z$ is equivalent to $U_n>z+0.822862761658/n$ for some $n$, while $c<z$ is equivalent to $U_n<z$ for some $n$. Both assertions hold for $\ce$ using $S_n$. Applying the error estimate to $S_n$ and using $U_n\ge c$ proves the criterion in \cref{sec:intro}.
\section{Partitions of \texorpdfstring{$\{1,\dots,2N\}$}{1,...,2N}}\label{sec:partitions}
\subsection{The shift zero}

\phantomsection\label{proof:zero}
\begin{proof}[Proof of \cref{thm:zero}]
Let $s=2h-1$ on $I$ and $s=0$ outside, let $s=e+o$ with $e$ even and $o$ odd, and put $O(x)=\int_{1-x}^1o(t)\dx t$. Then $A_s=A_e+A_o$, and \eqref{eq:signed} reads $4C_h(\pm x)=2-x-A_e(x)-A_o(x)\mp2\,O(x)$ for $0\le x\le2$. The average of $\max\{C_h(x),C_h(-x)\}$ over $0\le x\le\frac23$ gives
\[
4\,\Om(h)\ \ge\ \frac53-\frac32\int_0^{2/3}\bigl(A_e+A_o-2\abs O\bigr)\dx x .
\]
Hence it suffices to prove, with $\kappa=\frac4{21}$,
\begin{equation}\label{eq:two}
\int_0^{2/3}A_e\ \le\ \kappa\norm e_2^2,\qquad \int_0^{2/3}A_o\ \le\ \kappa\norm o_2^2+2\int_0^{2/3}\abs O .
\end{equation}
Let $J=(-\frac13,\frac13)$, and for $f\in\{e,o\}$ put $m(u)=f(u)$ and $v(u)=f(\frac23+u)$ for $u\in J$, $V(u)=\int_{-1/3}^uv$ and $P=\int_Jv$. Norms of $m$ and $v$ and of functions derived from them are taken in $L^2(J)$, and $v_{\mathrm e}$, $v_{\mathrm o}$ are the even and odd parts of $v$. In
\[
\int_0^{2/3}A_f(x)\dx x=\frac12\iint_{\abs{s-t}<2/3}f(s)f(t)\dx s\dx t
\]
two points of the same third of $I$ always contribute, points of the two outer thirds never do, and $s\in J$ and $\frac23+u$ contribute if and only if $u<s$. By symmetry
\begin{equation}\label{eq:thirds}
\int_0^{2/3}A_f=P^2+\frac12\Bigl(\int_Jm\Bigr)^2+2\int_JmV,\qquad \norm f_2^2=\norm m^2+2\norm v^2 .
\end{equation}

\emph{The odd part.} Let $f=o$. Then $m$ is odd, and $V$ can be replaced by its odd part $G$ in \eqref{eq:thirds}. Since $G(0)=0$ and $G'=v_{\mathrm e}$, Wirtinger's inequality on $(0,\frac13)$ gives $\norm G^2\le\frac4{9\pi^2}\norm v^2\le2\kappa^2\norm v^2$. Therefore
\[
2\int_JmV\ \le\ \kappa\norm m^2+\kappa^{-1}\norm G^2\ \le\ \kappa\norm o_2^2 .
\]
Moreover $P=O(\frac23)$ and $\abs o\le1$, so $P^2=2\int_0^{2/3}O(x)\,o(1-x)\dx x\le2\int_0^{2/3}\abs O$. This proves the second inequality in \eqref{eq:two}.

\smallskip
\emph{The even part.} Let $f=e$. Then $m$ is even, $\int_Jm=-2P$ because $\int e=0$, and $V$ can be replaced by its even part $E$. Write $m=-3P+g$ with $\int_Jg=0$. We have $E(\pm\frac13)=\frac P2$ and $E'=v_{\mathrm o}$, so the mean of $E$ over $J$ is $\bar E=\frac P2-R$ with $R=\frac32\int_Ju\,v_{\mathrm o}(u)\dx u$. Inserting this in \eqref{eq:thirds} gives
\[
\int_0^{2/3}A_e=3P^2-4P\bar E+2\int_JgE=P^2+4PR+2\int_Jg\,(E-\bar E) .
\]
Here $R^2\le\frac94\cdot\frac2{81}\norm{v_{\mathrm o}}^2=\frac1{18}\norm{v_{\mathrm o}}^2$, and $\norm{E-\bar E}^2\le\frac1{9\pi^2}\norm{v_{\mathrm o}}^2$ by Wirtinger's inequality on $(0,\frac13)$ for functions with mean zero. It follows that
\begin{align*}
\int_0^{2/3}A_e\ &\le\ P^2+\Bigl(\tfrac57P^2+\tfrac{28}5R^2\Bigr)+\Bigl(\kappa\norm g^2+\kappa^{-1}\norm{E-\bar E}^2\Bigr)\\
&\le\ \tfrac{12}7P^2+\kappa\norm g^2+\Bigl(\tfrac{14}{45}+\tfrac7{12\pi^2}\Bigr)\norm{v_{\mathrm o}}^2 .
\end{align*}
The last coefficient is less than $0.371$, and $2\kappa>0.38$. On the other hand $\norm m^2=6P^2+\norm g^2$ and $\norm{v_{\mathrm e}}^2\ge\frac32P^2$, so $\norm e_2^2\ge9P^2+\norm g^2+2\norm{v_{\mathrm o}}^2$. Since $9\kappa=\frac{12}7$, the first inequality in \eqref{eq:two} follows.

\smallskip
\emph{Extremal functions.} Since $C_h(0)=\tfrac14(2-\norm s_2^2)$, the inequality becomes $\Om(h)\ge23/84+2C_h(0)/7$. Thus for $M=\Om(h)\le\ce$ we have $C_h(0)\le7M/2-23/24<3/8$ and $M-C_h(0)\ge23/24-5M/2>0.006$ by \cref{sec:upper}. For $M=c$ use \cref{sec:upper} to get $23/24-5c/2>0.00619$.
\end{proof}

\subsection{Rounding}\label{sec:round}

For any $n$ and $x\in[0,1]^n$, extended by $0$ to $\Z$, and $\abs k<n$ let
\[
T_k(x)=\sum_{j=1}^nx_j\bigl(\one_{\{1\le j+k\le n\}}-x_{j+k}\bigr).
\]
If $n=2N$, $x\in\{0,1\}^n$ and $\sum x_j=N$, then $T_k(x)$ is the number of solutions of $b-a=k$ with $a\in A=\{j:x_j=1\}$ and $b\in B=\{j:x_j=0\}$. So $M(N)$ is the minimum of $\max_kT_k(x)$ over all such $x$. For $x,x+d\in[0,1]^n$ we have
\begin{equation}\label{eq:change}
T_k(x+d)=T_k(x)+\sum_jd_j\,b_j^{(k)}-\sum_jd_j\,d_{j+k},\qquad b^{(k)}_j=\one_{\{1\le j+k\le n\}}-x_{j+k}-x_{j-k}\in[-1,1] .
\end{equation}

\subsection{Two blocks in coprime bases}\label{sec:digits}

A block of length $L$ will represent a constant probability $p=r/L$. It must contain $r$ ones. When two separated blocks meet after a translation, their contribution should be close to the product of their densities times the length of the intersection. We use the digits of the position within each block, starting with the units digit. The two bases will be coprime. In this way each pair of prescribed strings of initial digits costs at most one in the overlap count, independently of the length of the blocks.

\begin{lemma}\label[lemma]{lem:digits}
Fix $\eta>0$ and finitely many distinct primes $b>1+1/\eta$. For each such $b$, each sufficiently large integer $L$ and each integer $0\le r\le L$ there is a random binary word $X$ of length $L$ with $r$ ones. Write $p=r/L$ and $\ell=\log(2L)$. Then
\begin{enumerate}
\item $\mathbb E X_i=p$ and every interval of $t$ positions has $tp+O(\ell)$ ones.
\item For distinct positions $i,j$, $\mathbb E X_i(1-X_j)\le p(1-p)+\eta$.
\item For independent words $X,Y$ in different bases with densities $p,q$, let $Z$ count the pairs $10$ in any two aligned subintervals of length $t$, reading both forwards. Then
\[
 \mathbb E Z=tp(1-q),\qquad
 |Z-\mathbb E Z|\ll\ell^2,\qquad \Var Z\ll\ell^2.
\]
\end{enumerate}
For each integer $1\le s\le4\ell$ there is also a choice with interval errors $O(s)$ in \textup{(i)}, the same \textup{(ii)}, and
\[
  |Z-\mathbb E Z|\ll s^2 L^{2/s},\qquad
  \Var Z\ll s^2 L^{4/s}
\]
in \textup{(iii)}, uniformly in $s$. The constants may depend on the fixed primes and $\eta$.
\end{lemma}

\begin{proof}
First leave the number of ones random. Start with value $p$ on the integers. At step $i$ there is at most one unfinished residue class, modulo $b^{i-1}$, of value $u$ strictly between zero and one. On its $b$ children modulo $b^i$ put $\lfloor bu\rfloor$ ones, one value $\{bu\}$ and zeros elsewhere, in a uniformly random order. Use fresh randomness at each step and stop after $d=\lceil\log_b L\rceil$ steps. The possible last unfinished class meets $[1,L]$ at most once. Round that entry to a Bernoulli variable of its indicated mean.

Every increment $D_i$ before the final Bernoulli choice has conditional mean zero at every position. It is a sum of at most $b$ residue indicators with coefficients of modulus at most one and sum zero. Thus on any interval its sum has modulus at most $b$. In particular the number of entries to change to reach $r$ is $O(\ell)$. Make those changes by any fixed rule and translate the word cyclically by a uniform independent offset. This gives the means and interval bound in (i), since a cyclic interval splits into at most two ordinary intervals.

Before the changes, two distinct positions that separate at the first digit have expected product at least $p^2-1/(4(b-1))$. Indeed two draws without replacement from the child values have covariance equal to minus their population variance divided by $b-1$, and at most one of these children is unfinished. Positions that agree at the first digit both receive a one with probability at least $\lfloor bp\rfloor/b\ge p^2-1/b$. In either case the random translation exposes either position to a changed bit with probability $O(\ell/L)$. This proves (ii).

For (iii) first consider unmodified words, before the last Bernoulli choice. Expand the count around the constant vectors $p,q$. For any translations the sum of a product of two increments, one from each word, over an interval has modulus at most $bb'$, where $b'$ is the other base. Indeed the Chinese remainder theorem gives each pair of residues its expected frequency with count error at most one, and the constant terms cancel. The same argument in one coordinate bounds the linear sums. Moreover the products at different pairs of levels are orthogonal in $L^2$ of the random choices. Condition on one entire word and on the history up to just before the later of two different levels in the other word. This also gives orthogonality to the linear terms, by allowing a constant at level zero. There are $O(\ell^2)$ terms. Their sum is $O(\ell^2)$ pointwise and has second moment $O(\ell^2)$. Conditional on the two cyclic offsets, split the comparison at the two possible wrap points. The same bounds hold by the triangle inequality in $L^2$. The last Bernoulli choices and the changes of bits cost $O(\ell)$ pointwise, so the second moment about $tp(1-q)$ remains $O(\ell^2)$. Independence and (i) give the mean.

For the last assertion keep the first split. Inside its unfinished class make $s$ further splits, each into $B$ children, where $B$ is the least power of $b$ at least $L^{1/s}$. On child $j$, $0\le j<B$, first put
\[
      \lfloor(j+1)v/B\rfloor-\lfloor jv/B\rfloor,
                  \qquad v=\lfloor Bu\rfloor.
\]
Replace one zero by $\{Bu\}$ and cyclically permute the children by a fresh uniform offset, so every child has conditional mean $u$. The sum on any consecutive string of children differs from its length times $u$ by at most three, also for the periodic extension. Thus each new increment has bounded interval sums. The final modulus is at least $L$, so correcting the mass costs $O(s)$. The first split proves (ii) as before, since $s/L=O(\ell/L)$. The moduli for different primes remain coprime. Each of the $O(s^2)$ orthogonal terms costs $O(L^{2/s})$ since $B\le bL^{1/s}$. Squaring before summation proves the variance bound.
\end{proof}

\subsection{From a measurable function to a partition}\label{sec:blocks}
Put $E_N=N^{1/3}\log(2N)$. A prefix of length $j$ corresponds to $[-1,-1+j/N]$. For the binary word $x$ write
\[
 P_j(x,h)=\sum_{i=1}^j x_i-N\int_{-1}^{-1+j/N}h(t)\dd t .
\]
Write $d(h)=\max_{0\le y\le2}|C_h(y)-C_h(-y)|$. By \eqref{eq:signed} it is the largest absolute difference of the two end masses at a common length. We control this difference more closely than the error in either mass separately.

\begin{theorem}\label{th:blocks}
If $M=\Om(h)>C_h(0)$, then at every size there is a balanced word $x$ with
\begin{equation}\label{eq:blockpeak}
       \max_k T_k(x)\le NM+O_h(E_N),\qquad
       \max_j |P_j(x,h)|=O_h(E_N).
\end{equation}
The constants are uniform in a sufficiently small $L^1$ neighbourhood of $h$ in $\cH$. At the same time,
\begin{equation}\label{eq:endcontrol}
       \max_{0\le j\le 2N}\left|\sum_{i=1}^j(x_i-x_{2N+1-i})\right|
                       \le Nd(h)+O_h(\log(2N)).
\end{equation}
Uniformly for integers $12\le s\le\log(2N)$ one may replace $\log(2N)$ in \eqref{eq:endcontrol} by $s$ and $E_N$ in \eqref{eq:blockpeak} by $E_N(2N)^{2/s}$. Thus for error $O_{h,\epsilon}(N^{1/3+\epsilon})$ the extra term in \eqref{eq:endcontrol} can be bounded by a constant depending only on $h,\epsilon$.
\end{theorem}

\begin{proof}
Choose $\rho,\alpha>0$ with $C_h(y)\le M-4\rho$ on $|y|\le 2\alpha$. We may use the same $\rho,\alpha$ near $h$ by $\|C_g-C_h\|_\infty\le2\|g-h\|_1$, decreasing $\rho$ first. Let $L$ be the least even integer at least $E_N$, put $m=\lfloor N/L\rfloor$ and $N'=mL$. We first work on $2N'$ positions.

\emph{Choosing the block densities.}
A loss of even one cell in the sampled difference of two end masses would cost $L$ in the word. We prevent this loss by reflecting before sampling. Put $\delta=1/m$, and extend $h$ to a function $H$ on the line by successive even reflections across the ends of $I$. With $K$ as in \cref{lem:kernel}, let $p_i$ be the average of $H*K_\delta$ on cell $i$ of the $2m$ equal cells. These heights lie in $[0,1]$ and sum to $m$, by the reflection symmetry and the integral over a period of length four.

For the odd part $u$ of $h$ put $D(t)=\int_t^1u$. Its odd reflections across the two ends have derivative equal to minus the odd part of $H$ and the extension is continuous since $D(\pm1)=0$. Convolution with $K_\delta$ preserves this relation and the zeros at the ends. Thus twice the primitive of the odd part of the sampled function at each grid boundary is bounded in modulus by $2\|D\|_\infty=d(h)$. Linear interpolation preserves the bound. All prefix integrals of $H*K_\delta$ differ from those of $h$ on $I$ by $O(\delta)$, by the first absolute moment of $K$.

For the peak comparison, set $W=K*\one_{[-1/2,1/2]}$. The $p_i$ are samples of $H*W_\delta$ at the cell centres. Replace $H,1-H$ by the zero extensions of $h,J-h$ in these samples. The combined loss on our grid in cell units is bounded by
$2\sum_{j\ge0}\int_{j+1/2}^{\infty} W(t)\dd t=O(1)$.
The product formula in the proof of \cref{thm:rate} applies to $W$ since its Fourier support and decay have the same bounds. Retaining the nonnegative terms off the grid for this upper estimate gives
\[
              T_a(p)\le m(C_h*W_\delta*W_\delta)(a\delta)+O(1).
\]
Repeat each height on a block of length $L$ to obtain $z$. Then for $k=aL+v$, $0\le v<L$,
\[
 T_k(z)=(L-v)T_a(p)+vT_{a+1}(p)
\]
with zero outside the range. Hence $\max_k T_k(z)\le N'M+O(L)$, and $T_k(z)\le N'(M-3\rho)$ for $|k|\le\alpha N'$ when $N$ is large, since the kernel puts $1-o(1)$ of its mass within $\alpha/2$ of the grid shift. Also $|P_j(z,h)|\ll L$ with $N'$ in place of $N$.

\emph{Rounding the counts.}
Starting at $Lp_i$, take the first two nonintegral entries and move them by opposite amounts up to the nearest integer in either direction, choosing between the two moves to preserve both conditional means. Since the sum is an integer this procedure ends with integer counts after at most $2m$ steps. Each initial sum changes by less than one in total. Until the first step crossing its boundary, the sum is unchanged. At that step only one entry of the prefix remains nonintegral, and it stays between the same adjacent integers until fixed.

Let $z'$ denote the new block densities. A move changes the vector of repeated densities in $\ell^1$ by at most two. The linear term of \eqref{eq:change} at each move is therefore a centred martingale difference bounded by two. The quadratic term costs at most $2/L$ since the change in each position is at most $1/L$. Azuma's inequality and a union bound give one rounding with
\[
       \max_k|T_k(z')-T_k(z)|\ll\sqrt{m\log(2N)}+m/L\ll E_N .
\]
The prefix bound on the counts extends by interpolation to every position. In particular opposite end sums of $z'$ differ by at most $N'd(h)+2$.

\emph{Filling the blocks.}
Group consecutive blocks into intervals of at most $\lfloor\alpha m\rfloor$ blocks each, using $O_\alpha(1)$ groups. Give each group a different prime as in \cref{lem:digits} with $\eta=\rho/4$. Fill the blocks independently by the words of that lemma at their prescribed counts. The prefix error relative to $z'$ is $O_h(\log(2L))$ since only one block is cut. The same estimate at the other end gives \eqref{eq:endcontrol} at size $N'$.

If $0<|k|<\alpha N'$, pairs in different blocks have the desired expectation. Pairs in one block cost at most $2N'\eta$ extra in total. Changing one block affects at most $2L$ terms. Bounded differences gives simultaneous upper deviations $O(L\sqrt{m\log(2N)})=o(N')$ with probability tending to one. The gap absorbs both errors, and $T_0=0$.

For $|k|\ge\alpha N'$ the two positions lie in different groups. Cut the sum at block boundaries in either coordinate. Each block belongs to at most four pieces, two as first block and two as second. Greedy colouring therefore divides the pieces into at most seven families in which no block is repeated. Within each family the counts are independent. By \cref{lem:digits} their variances are $O_h(\log^2(2L))$ and their absolute deviations are $O_h(\log^2(2L))$. Thus Bernstein's inequality and a union bound over the families and shifts give, simultaneously with probability tending to one,
\begin{equation}\label{eq:longblocks}
 |T_k(x)-T_k(z')|\ll_h
       \sqrt{m\log(2N)}\log(2L)+\log(2N)\log^2(2L).
\end{equation}
Indeed the upper tail at $t$ for a sum of independent centred variables bounded by $D$ with total variance $V$ is at most $\exp[-t^2/(2V+2Dt/3)]$, and we may use a multiple of $\sqrt{V\log(2N)}+D\log(2N)$ for both tails. The first term of \eqref{eq:longblocks} balances the sampling error $O(L)$.

Put $N-N'$ new positions at each end with $N-N'$ new ones in all. Match reflected bits except possibly one pair. This changes each count by $O(L)$ and increases the maximum absolute opposite difference by at most one. Indeed, after removing the new bits, equal end lengths still give equal end lengths in the old word. The prefix targets change by $O(L)$ since $0\le h\le1$. This proves \eqref{eq:blockpeak}. Finitely many smaller sizes can be covered by increasing the constants.

For the uniform assertion take $12\le s\le\log(2N)$, with $s$ integral, and use the least even $L\ge E_N(2N)^{2/s}$. Then $L\ll N^{1/2}\log(2N)$ and $s\le4\log(2L)$. Use the last construction of \cref{lem:digits}. The error in \eqref{eq:longblocks} becomes
\[
        O_h\big(L^{2/s}(s\sqrt{m\log(2N)}+s^2\log(2N))\big)=O_h(L)
\]
since $L\le2N$ and $L^{3/2}\ge\sqrt N\log^{3/2}(2N)(2N)^{3/s}$. All estimates for short lags still hold. Each end sum costs $O_h(s)$ inside the one block it cuts. For a given $\epsilon>0$ choose a fixed $s>\max(12,2/\epsilon)$ and increase the constants at finitely many sizes.
\end{proof}

\subsection{The two bounds for partitions}
\phantomsection\label{proof:partition}
\begin{proof}[Proof of \cref{thm:partition}]
A partition gives a source of peak $N^{-1}\max_kT_k(x)$, so $M(N)\ge cN$. Every minimiser $h$ satisfies the hypothesis of \cref{th:blocks} by \cref{thm:zero}. Apply \eqref{eq:blockpeak} to get the first error bound. The prefix estimate gives convergence of integrals on every interval, hence weak-$*$ convergence by density of step functions in $L^1$.

For the explicit bound use \eqref{eq:saved} on $n=2N$ cells with $\delta=1/N$. The restored heights $p_j$ have sum $N$ and for $0<|k|<n$,
\begin{equation}\label{eq:start}
T_k(p)=N\,C_{h'}\bigl(\tfrac kN\bigr)\ \le\ N\,(C_h*K_\delta*K_\delta)\bigl(\tfrac kN\bigr)+0.411432\ \le\ cN+0.411432 .
\end{equation}
At zero the additive term is at most $0.698638$ by \cref{lem:kernel}. The nonzero-lag estimate follows directly from sampling even when $n<600$.

\emph{Independent rounding.} Choose independent random variables $x_j\in\{0,1\}$ with $\mathbb Ex_j=p_j$. For $k\ne0$ we have $\mathbb ET_k(x)=T_k(p)$. By \eqref{eq:change}, changing one $x_j$ changes $T_k(x)$ by at most $1$, as well as $\sum x_j$. By McDiarmid's inequality each of the $4N-2$ events $T_k(x)>T_k(p)+\lambda$ and of the two events $\pm(\sum x_j-N)>\lambda$ has probability at most $e^{-\lambda^2/N}$. For $\lambda=\sqrt{N\log(4N)}$ the sum of the bounds is one. With any slightly larger threshold some word avoids every event. The same holds at $\lambda$ by finiteness of the set of words. Changing at most $\lambda$ of the $x_j$ we obtain $\sum x_j=N$, and every $T_k$ increases by at most $\lambda$. This gives $M(N)\le cN+0.411432+2\sqrt{N\log(4N)}$.

\end{proof}

\subsection{The cost of the lags close to the maximum}\label{sec:priority}
For a source $h$ with $C_h(0)<M=\Om(h)$ put
\[
 B_h(s)=|\{y\in[-2,2]:C_h(y)\ge M-s\}|.
\]
Small $B_h(s)$ lets us spend less of the rounding error at the lags where an increase would matter most. We also control the counts in all initial intervals. These will test evenness in \cref{sec:words}.

\begin{theorem}[Rounding a prescribed source]\label{th:priority}
For every such $h$ there are constants $A,L$ such that for every $N$ there is a balanced word with
\begin{align}
 \max_{0\le j\le 2N}\left||A_w\cap[1,j]|-N\int_{-1}^{-1+j/N} h\right|&\le L,\label{eq:prefix}\\
 \max_k r_{A_w,B_w}(k)&\le NM+L+
 \sup_{s\ge0}\{A\sqrt{N B_h(s)}-Ns/2\}.\label{eq:adapt}
\end{align}
Here $A_w$ and $B_w$ are the positions of the ones and zeros. If $K(h)$ is null, the peak excess is $o(\sqrt N)$ with the bounded prefix errors in \eqref{eq:prefix}. If $B_h(s)=O(s^\beta)$ at one minimiser, $0<\beta\le1$, then
\[
           M(N)=cN+O\!\left(N^{(1-\beta)/(2-\beta)}\right).
\]
In particular a linear bound for $B_h$ gives bounded error.
\end{theorem}

\begin{proof}
We use a version of the partial colouring argument of Spencer \cite{Spe85} with the dyadic rounding of Lovász, Spencer and Vesztergombi \cite{LSV86}. Rows of a real matrix with entries of modulus at most one can be numbered in any order. There is a choice of column signs for which row $i$ has discrepancy at most $C\sqrt i$, with $C$ absolute. On $r$ remaining columns encode the sums of independent uniform signs by rounding row $i$ to multiples of
\[
     L_0\sqrt r\, b(i/r),\qquad
 b(t)=\begin{cases} t & t\le1,\\ \sqrt{1+\log t} & t>1.\end{cases}
\]
For a mesh $u\sqrt r$, the entropy in nats is bounded by a decreasing function $\Phi(u)$ of orders $O(1+|\log u|)$ at zero and $O(\exp(-u^2/16))$ at infinity. Indeed for the rounded integer $Z$, use
$\Pr(|Z|\ge k)\le2\exp(-(k-1/2)^2u^2/2)$ and $H(Z)\le2\log\sum_j\sqrt{\Pr(Z=j)}$. The joint entropy is at most $r\int_0^\infty\Phi(L_0 b(t))\dd t<r/32$ for $L_0$ large, by dominated convergence. Two independent sign vectors agree in code with probability at least $\exp(-r/32)$ by Jensen's inequality. The probability of differing on fewer than $r/4$ places is at most $\exp(-r/8)$. Fix the nonzero entries of half their difference for such a collision differing on at least $r/4$ places, and repeat. For $r\ge i$ the costs are $O(i/\sqrt r)$, and for $r<i$ they are $O(\sqrt{r(1+\log(i/r))})$. Both geometric sums are $O(\sqrt i)$.

For binary rounding from arbitrary means in their given order, first use dyadic means. At denominator $2^l$ pair consecutive odd numerators and round each pair in opposite directions. An unpaired last entry can use a dummy zero column. Use the sign result on the half-differences of the columns. The row costs are at most $2^{1-l}C\sqrt i$ and a prefix cuts at most one pair, costing at most $2^{-l}$. Sum over $l$ and take limits for real means. We have obtained row errors $O(\sqrt i)$ and all prefix errors at most one.

Sample $h$ as in \eqref{eq:start}, with $K$ from \cref{lem:kernel}. Write $W=K*K$. The prefix sums of the restored means differ by $O(1)$ from the integrals in \eqref{eq:prefix}. Indeed each cell contributes to its own side of the prefix boundary except for the tails across it. Their sum, and the sum across the left end, are bounded by a constant times $\sum_{l\ge0}\int_{l+1/2}^\infty K$, using the partition of unity and the decay in \cref{lem:kernel}. Restoration costs at most $\int R K$ of \cref{lem:kernel} more in cell units.

Order the nonzero lags by increasing
\[
  d_k=\int_{\R} W(t)[M-C_h((k-t)/N)]\dd t.
\]
Choose $2\rho>0$ less than the gap, then $\alpha>0$ giving $d_k\ge2\rho$ for $|k|\le\alpha N$ when $N$ is large. Divide the positions into consecutive intervals of length at most $\lfloor\alpha N\rfloor$, using $O(1/\alpha)$ intervals. Split them further by colouring the positions with $q>4/\rho$ colours so that for each nonzero $k$ at most $\rho N$ pairs at distance $|k|$ have the same colour. Such a colouring exists. For independent uniform colours the equality events at a fixed distance are independent because the graph of pairs is a union of paths. A binomial tail bound and a union bound suffice. Use the intersections as classes. By \eqref{eq:change} the total quadratic error within classes is at most $\rho N$ at short lags and vanishes at larger lags.
Round each class as above in the original order of its positions. Thus the total prefix and balancing costs are bounded, and row $i$ costs $O_h(\sqrt i)$. The small lags remain below $NM$ for large $N$.

For $0\le d<M/2$, each row with $d_k\le d$ gives mass at least $1/2$ to $\{C_h\ge M-2d\}$ under the corresponding translated sampling kernel, by Markov's inequality, including the zero-deficit case by support. Since $\sum_{k\in\Z}W(k-t)=1$, the number of such rows is at most $2N B_h(2d)$. Larger deficits absorb the full $O_h(\sqrt N)$ error. Taking $s=2d_k$ proves \eqref{eq:adapt}. For a null contact set, $B_h(s)\to0$ as $s\downarrow0$. For the power bound maximise $A'\sqrt N\,s^{\beta/2}-Ns/2$.
\end{proof}

\subsection{Unequal blocks and functions of finite variation}

For $1\le p<2$, finite $p$-variation means that the supremum of $\sum_i|h(t_i)-h(t_{i-1})|^p$ over increasing lists in $I$ is finite for some representative of $h$. Unequal blocks let us resolve large changes without imposing a fine mesh everywhere.

\begin{theorem}\label{th:varblocks}
Suppose $h\in\cH$ has a representative of finite $p$-variation with $1\le p<2$ and $M=\Om(h)>C_h(0)$. In \eqref{eq:blockpeak} one can replace $E_N$ by
\[
             N^{p/(4+p)}\log^{8/(4+p)}(2N).
\]
In particular, one minimiser of bounded variation suffices for
\[
                    M(N)=cN+O(N^{1/5}\log^{8/5}(2N)).
\]
This includes functions with jumps and contact sets of positive measure.
\end{theorem}
\begin{proof}
Write $\ell=\log(2N)$ and let $m$ tend to infinity as a small power of $N$ up to logarithms. We first construct a step function $z$ with $O_h(m)$ intervals of length at most $2/m$, formed from whole cells of length $1/N$. Cut $I$ at spacing $1/m$ and also where the cumulative $p$-variation sum (the supremum above up to $t$) crosses a multiple of $1/m$. This sum is superadditive on successive intervals. Thus on each open piece the oscillation is at most $m^{-1/p}$. Isolate as single cells the grid cells meeting a cut, and let $z$ be the average of $h$ on each resulting block. We have
\begin{equation}\label{eq:approxvar}
 \|C_z-C_h\|_\infty\ll_h m^{-2/p}+m^{1-1/p}/N,\qquad
 \Var_I(z)\ll_h m^{1-1/p},
\end{equation}
where $\Var_I$ denotes ordinary total variation. Indeed the sum of the oscillations of $h$ on any $O_h(m)$ disjoint intervals is $O_h(m^{1-1/p})$ by H\"older's inequality. This proves the variation assertion by comparing adjacent averages on alternating pairs of blocks. On the isolated cells the $L^1$ error is $O_h(m^{1-1/p}/N)$. Elsewhere $w=h-z$ is bounded by $m^{-1/p}$ and has integral zero on every block. In a linear term pairing $w$ with a translate of $h$ or $J-h$, subtract a constant on each block. The resulting bound is $O_h(m^{-1/p}m^{-1}m^{1-1/p})$, since the zero extensions still have finite $p$-variation. The quadratic term costs at most $\|w\|_2^2$. This proves \eqref{eq:approxvar}. A prefix cuts at most one block, with error $O(1+Nm^{-1-1/p})$ in cell units.

Use $z$ also for the vector of cell values. In each block of $l$ cells and density $u$, round $lu$ independently to an adjacent integer of that mean, then use \cref{lem:digits} at that count. For bounded lengths below its threshold use a uniform subset of the prescribed size. Choose groups of physical diameter less than $\alpha$ as in \cref{th:blocks}, joining consecutive blocks greedily. The number of groups remains bounded. Let $x$ be the resulting word. For short nonzero lags, the expectation is at most $T_k(z)+2N\eta+O_h(m)$ by concavity of $u(1-u)$, counting all pairs in the exceptional small blocks at that lag trivially. The sum of squared block lengths in cells is $O(N^2/m)$. Thus the deviations are $o(N)$ simultaneously by bounded differences, and the gap at zero suffices as before.

For the longer lags put $v=x-z$. The sum of $v$ on each complete block is centred and bounded by one, and the sums on subintervals are $O_h(\ell)$. In the linear term of \eqref{eq:change} take the coefficient at the first cell of each block. The resulting sums and the errors over complete blocks in every prefix are $O_h(\sqrt{m\ell})$ simultaneously with probability tending to one. By summation by parts the omitted term costs $O_h(\ell(1+\Var_I(z)))$.

A long block may meet many short ones. To control $\sum_i v_iv_{i+k}$ expose blocks in decreasing order of length. At each exposure add the products with earlier blocks, which have conditional mean zero by independence and the uniform cyclic shift. In either direction the new block meets at most two earlier blocks, since each is at least as long. Each piece is $O_h(\ell^2)$ by the residue calculation of \cref{lem:digits}. Its conditional second moment is $O_h(\ell^3)$. To see this, fix the earlier word and condition on the count and offset of the new one. Except for $O_h(\ell)$ changed bits the earlier word is a sum of $O_h(\ell)$ residue indicators and a constant on each side of its wrap point. Against this word each new digit increment costs $O_h(\ell)$ by coprimality. The $O_h(\ell)$ increments are orthogonal in the new random choices. Final changes cost $O_h(\ell)$, and replacing a rounded density by its original value costs at most one per factor on a piece. This proves the conditional estimate, also for the bounded lengths.

Consequently the quadratic sums are $O_h(\sqrt m\,\ell^2+\ell^3)$ simultaneously with probability tending to one. Indeed the Bernstein bound used in \eqref{eq:longblocks} holds for martingale differences with deterministic bounds on the sum of conditional variances. For a centred increment $Z$ bounded by $D$ with conditional variance $V_i$, the exponential series bounds its conditional exponential moment by $\exp(t^2V_i/(2-2tD/3))$ for $0<t<3/D$. Iterate and take $t=u/(V+Du/3)$ for threshold $u$ and total bound $V$. Use $V=O_h(m\ell^3)$ and $D=O_h(\ell^2)$ here.

Balance by $O_h(\sqrt{m\ell})$ changes. Both errors in \eqref{eq:blockpeak} are now bounded above by a constant times $Nm^{-2/p}+\sqrt m\,\ell^2+\ell^3$. Taking $m$ of order $(N/\ell^2)^{2p/(4+p)}$ proves the theorem.
\end{proof}

\subsection{How many partitions approach the minimum?}

\begin{corollary}\label[corollary]{cor:blockchoices}
If $C_h(0)<\Om(h)$ and $0<h<1$ on a set of positive measure, then for some $\delta_h>0$ at least
\[
              \exp\big(\delta_h N^{2/3}\log^2(2N)\big)
\]
distinct balanced words satisfy \eqref{eq:blockpeak} with common constants for all large $N$.
\end{corollary}
\begin{proof}
In \cref{th:blocks} fix the corrected block counts. A positive proportion of the blocks have densities in $[\tau,1-\tau]$ for some $\tau>0$. Indeed the sampled step functions converge to $h$ in $L^1$ by the partition of unity, first on continuous functions by approximation to the identity and then by $L^1$ contraction before mass correction. All corrections together change the normalised $L^1$ norm by $o(1)$.

In each of these blocks choose independently $k=\lfloor\log^2 L\rfloor$ ones and $k$ zeros uniformly without replacement and interchange their values. This keeps the block counts, adds at most $2k$ to any prefix error and changes the expected cost per short pair by $O_\tau(k/L)$. The marginals stay constant. For a long comparison the pointwise error remains $O_h(\log^2 L)$. Its variance also remains $O_h(\log^2 L)$. Indeed, conditional on the two original words, the expected new bit at an old bit $X_i$ is
\[
       p+\left(1-\frac{k}{Lp(1-p)}\right)(X_i-p)
\]
in a changed block of density $p$. Use factor one in an unchanged block. Thus the conditional mean error in the count is a bounded linear combination of the old count error and the two interval errors. Its second moment is $O_h(\log^2 L)$ by \cref{lem:digits}. The conditional variance is $O(k)$, since revealing the chosen positions successively gives $O(k)$ martingale differences bounded by two by transposing two possible choices in the remaining sample. The proof of \eqref{eq:longblocks} therefore still applies.

The successful outcomes have probability tending to one. Given the initial words, any particular output in a changed block with $r$ ones has probability at most $\binom rk^{-1}\binom{L-r}k^{-1}\le\exp(-c_\tau\log^3 L)$. Multiply over the blocks and use $m\asymp N^{2/3}/\log(2N)$.
\end{proof}

The number of choices in the rounding argument depends on the values of $h$ between the caps. Write $H(p)=-p\log p-(1-p)\log(1-p)$, with the continuous values at zero and one. For any $w_N\to\infty$ with $w_N=o(\sqrt N)$, let $\mathcal W_N$ consist of the balanced words of peak at most $cN+w_N\sqrt N$. Then
\begin{equation}\label{eq:count}
  \lim_{N\to\infty}\frac{\log|\mathcal W_N|}{N}
              =\max_{\Om(h)=c}\int_I H(h(t))\dd t .
\end{equation}
For a fixed minimiser and any $\epsilon>0$, an allowance $C(h,\epsilon)\sqrt N$ already gives the lower exponential rate $\int_I H(h)-\epsilon$ at that minimiser. This lower bound holds with an allowance $o(\sqrt N)$ if
\[
     \int_{K(h)} |F\cap(F-y)|\dd y=0,\qquad F=\{0<h<1\}\cap I .
\]
This includes every binary minimiser and allows a contact set of positive measure. The estimate concerns the number of choices. For a single approximating sequence \cref{th:blocks} always gives the smaller power $N^{1/3}$ up to a logarithm. Thus all minimisers are binary almost everywhere if and only if the number in \eqref{eq:count} grows subexponentially.

The lower estimate follows by counting the roundings available to each class in the proof of \cref{th:priority} while controlling all prefix sums. For the upper estimate, prescribing the numbers of ones in dyadic intervals gives a product of binomial coefficients. See \paperref{Finite-overlaps}{Finite observations and binary partitions, Lemma 4.2 and Theorem 4.3} for the proof. There we also prove that $M(N)=cN$ for some $N$ if and only if a minimiser is the indicator of a finite union of intervals. In that case $c$ is rational, $M(N)=cN+O(1)$ and every attaining partition has three consecutive maximal lags.

\section{Averages with fixed weights}

A simple way to bound $c$ from below is to choose a probability measure $\nu$ on $[-2,2]$ and to use $\Om(h)\ge\int C_h\dx\nu$ for all $h$. The next statement limits this method.

\begin{proposition}\label[proposition]{prop:average}
For every probability measure $\nu$ on $\R$, $\inf_{h\in\cH}\int C_h\dx\nu\le\frac{2482945793}{7999999200}<0.310369$.
\end{proposition}
\begin{proof}
Let $s^{(1)},\dots,s^{(8)}$ be the functions with values $\pm1$ on the $20$ equal subintervals of $I$ given by the rows of \cref{tab:mix}, let $p_1,\dots,p_8$ be the weights divided by $24$, and let $h_j=\frac12(1+s^{(j)})$, which lies in $\cH$. By \eqref{eq:signed}, $\frac12(C_h(x)+C_h(-x))=\frac14(2-\abs x-A_s(x))$. Evaluating at $x=\frac k{10}$ gives
\[
\sum_jp_j\,\tfrac12\bigl(C_{h_j}(x)+C_{h_j}(-x)\bigr)\ \le\ \tfrac5{16}\qquad(0\le k\le20),
\]
and the left side is affine between these shifts, so the inequality holds for all $x$. Moreover $C_{h}(-x)$ is the overlap function of $h(-t)$. Integrating against $\nu$ shows that at least one of the functions $h_j(\pm t)$ satisfies $\int C\dx\nu\le5/16$.

For the sharper assertion take the $13$ rows of signed heights and weights in \texttt{mixture24.json}. Divide each height by the common denominator and each weight by their sum. The same calculation at $x=k/12$, $0\le k\le24$, gives maximum $2482945793/7999999200$ for the mixture with reflections. Both computations are given in \texttt{verify\_averaging.py}.
\end{proof}

\begin{table}[tbp]
\centering\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}c@{\qquad}l@{\qquad\qquad}c@{\qquad}l@{}}
\toprule
weight & signs of $s^{(j)}$ & weight & signs of $s^{(j)}$\\
\midrule
8&\texttt{-{}-{}-{}-{}-{}-{}-{}-++-{}-++++++++}&2&\texttt{-{}-{}-+-+-{}-{}-{}-++++-+-+++}\\
5&\texttt{-{}-{}-{}-{}-{}-{}-++-+-{}-+++++++}&2&\texttt{-{}-{}-+-{}-+-{}-{}-+++-++-+++}\\
1&\texttt{-{}-{}-{}-{}-{}-+-+-+-+-++++++}&1&\texttt{-{}-{}-{}-+-{}-{}-+-+-+++-++++}\\
4&\texttt{-{}-{}-{}-{}-+-{}-+-+-++-+++++}&1&\texttt{-{}-{}-+-+-{}-{}-+-+++-+-+++}\\
\bottomrule
\end{tabular}
\medskip
\caption{Eight sets of measure $1$ and weights with sum $24$ for \cref{prop:average}.}
\label{tab:mix}
\end{table}

Moser and White use weights depending on the source.
\section{Bounds for the minimum and the location of minimisers}\label{sec:bound}
\subsection{Upper bounds from step functions}\label{sec:upper}

For heights $a_i/d$ on $n$ equal cells, where $a_i$ are integers in $[0,d]$ and $2\sum_i a_i=nd$, define
\[
 P(z)=\sum_{i=0}^{n-1}a_i z^{n-1-i},\qquad Q(z)=\sum_{i=0}^{n-1}(d-a_i)z^i .
\]
The coefficient at $z^{n-1+k}$ in $PQ$, multiplied by $2/(nd^2)$, gives $C_h(2k/n)$. For $n=438\,272$ and $d=2^{50}$ the construction of BalAlperen \cite{Bal26}, based on a construction of Shuang Sun, gives
\[
              \frac{105796858287077907366310316253584777}
                        {277787881931613278126381553613275136}.
\]
We adjust the integer heights at $\hnum$ positions by the signed increments in \texttt{transfer.json}, using indices starting at zero. To find increments we linearised the lag counts near the largest ones and added further violated lags. The peak decreases to
\[
 \frac{105796858287068600425405981980290625}
      {277787881931613278126381553613275136}<0.380854836256370659 .
\]

A second construction gives the fraction in \cref{thm:bound}. We start from Majchrzak's refinement \cite[Proposition~5]{Maj26} on the same grid, reproduced in \texttt{majchrzak.json}. Its largest coefficient is $105796858282034477038829108810401872$ at $k=124\,675$ in our convention. To move mass across saturated intervals, list the indices with $10^{-6}<a_i/d<1-10^{-6}$ in increasing order. We transfer between successive indices on this list, scaling each variable by the inverse square root of the distance between its indices. Projected accelerated gradient steps reduce the sum of squares of the excesses above a target, using Fourier transforms to evaluate the overlaps. We round each transfer to a multiple of $1/d$.

The file \texttt{refinement.json} gives the net increments of the integer numerators in order. They sum to zero and change $251\,611$ heights. The largest coefficient is now
\[
             105796858281869915097769383120698990\qquad (k=-183\,655).
\]
For all four witnesses \texttt{verify\_upper.py} checks the cap and mass, multiplies the polynomials over $\Z$, compares all $876\,543$ coefficients and sums a maximising coefficient directly. Linear interpolation proves the bound for all real shifts.

The $1712$-cell functions in the first two columns of \cref{tab:even} have $d=2^{30}$ and peaks
\[
 \frac{23492605977429825361}{61681300496466313216}<0.3808708
 \quad\text{and}\quad
 \frac{375868075372207618369}{986900807943461011456}<0.380857 .
\]
The first is even and the second is asymmetric. The file \texttt{verify\_step\_functions.py} also checks the example in \cref{fig:extremal}.

How far can one go by varying only the odd part of a good approximation? For the $65\,536$-cell function $g$ in \paperref{Finite-overlaps}{Finite observations and binary partitions, Proposition 3.6}, write $g=e+o$ in even and odd parts. Every measurable odd $w$ with $|w|\le |o|$ satisfies $\Om(e+w)>0.380850889878$. If we multiply $o$ by independent factors in $[-1,1]$ on the twelve reflected pairs of intervals specified there, the peak exceeds $0.3808562597582306444$. Since $\Om$ is $1$-Lipschitz in $L^1$, the upper bound in \cref{thm:bound} separates this entire family from every minimiser by more than $0.00000142352057457$ in $L^1$.

We turn to the unrestricted lower bound and \cref{thm:location}. For $h\in\cH$ write
\[
h(\pm t)=\tfrac12+f(t)\pm u(t)\qquad(0\le t\le1).
\]
Here $f$ belongs to the even part of $h$ and $u$ to the odd part. Then $\int_0^1f=0$. Since $\abs f+\abs u\le\frac12$, we have $f^2+u^2\le\frac14$. Put
\[
p_l=\int_0^1f(t)\cos\frac{\pi lt}2\dx t,\qquad q_l=\int_0^1u(t)\sin\frac{\pi lt}2\dx t,\qquad D(s)=\int_s^1u(t)\dx t .
\]

\subsection{Two opposite shifts}

\begin{lemma}\label[lemma]{lem:spectral}
For $0\le x\le2$,
\begin{equation}\label{eq:spectral}
\max\bigl\{C_h(x),\,C_h(-x)\bigr\}=\frac{2-x}4-2\sum_{l\ge1}\bigl(p_l^2+q_l^2\bigr)\cos\frac{\pi lx}2+\bigl|D(\abs{1-x})\bigr| .
\end{equation}
Moreover
\begin{equation}\label{eq:parseval}
\sum_{l\text{ even}}\bigl(p_l^2+q_l^2\bigr)=\sum_{l\text{ odd}}\bigl(p_l^2+q_l^2\bigr)=\frac12\int_0^1\bigl(f^2+u^2\bigr)\le\frac18 .
\end{equation}
\end{lemma}
\begin{proof}
Extend $f$ to an even function and $u$ to an odd function on $I$, and both by $0$ to $\R$. In \eqref{eq:signed} we have $s=2f+2u$, and $A_{f+u}=A_f+A_u$ because $\int f(t)u(t+x)\dx t=-\int u(t)f(t+x)\dx t$. Hence
\[
C_h(\pm x)=\frac{2-x}4-A_f(x)-A_u(x)\mp D(1-x),
\]
and $D$ is even. The functions $A_f$ and $A_u$ vanish for $\abs x\ge2$. On $[-2,2]$ they are equal to their Fourier series with period $4$, which are $2\sum p_l^2\cos\frac{\pi lx}2$ and $2\sum q_l^2\cos\frac{\pi lx}2$. This proves \eqref{eq:spectral}. The values at $x=0$ and $x=2$ are $A_f(0)+A_u(0)=2\int_0^1(f^2+u^2)$ and $A_f(2)+A_u(2)=0$, which gives \eqref{eq:parseval}.
\end{proof}

The coefficients enter only through their squares. The odd part can lower the overlap through the numbers $q_l^2$, but at the price $\abs D$.

\subsection{Multipliers}
Let $m$ be even and $x_j=\frac{2j}m$ for $0\le j\le m$. Let $\Lambda_j$ be the probability density on $[0,2]$ that is proportional to $\max\{0,1-\frac m2\abs{x-x_j}\}$. Then
\[
\int_0^2\Lambda_j(x)\cos\frac{\pi lx}2\dx x=\sigma_l\cos\frac{\pi lj}m,\qquad\sigma_l=\Bigl(\frac{\sin(\pi l/2m)}{\pi l/2m}\Bigr)^2 .
\]
Put $w_j=\int\frac{2-x}4\Lambda_j(x)\dx x$ and $D_j=\int D(\abs{1-x})\Lambda_j(x)\dx x$.

\begin{proposition}\label[proposition]{prop:cert}
Let $n<m$, and suppose that $a_l\le p_l\le b_l$ for $1\le l\le n$ and $\abs{D_j}\le B_j$ with $B_j>0$ for $0\le j\le m$. Let $\kappa_j\ge0$, $s_l\ge0$, and let $\lambda\ge0$ be a bounded function on $[0,1]$. Put $c_l=\sigma_l\sum_j\kappa_j\cos\frac{\pi lj}m$. Let the numbers $\mu_l\ge0$ depend only on the parity of $l$, with
\begin{equation}\label{eq:tail}
\mu_l\ge2c_l\quad(n<l\le m),\qquad \mu_l\ge2c_l\Bigl(\frac l{2m-l}\Bigr)^2\quad(1\le l\le n).
\end{equation}
Then
\begin{equation}\label{eq:cert}
\Om(h)\sum_{j=0}^m\kappa_j\ \ge\ \sum_{j=0}^m\kappa_jw_j-\frac14\int_0^1\lambda-\frac{\mu_1+\mu_2}8+E(f)+Q(u),
\end{equation}
where
\begin{align*}
E(f)&=\int_0^1\lambda f^2+\sum_{l=1}^n(\mu_l-2c_l)\,p_l^2+\sum_{l=1}^ns_l(p_l-a_l)(p_l-b_l),\\
Q(u)&=\int_0^1\lambda u^2+\sum_{l=1}^n(\mu_l-2c_l)\,q_l^2+\sum_{j=0}^m\frac{\kappa_j}{B_j}D_j^2 .
\end{align*}
\end{proposition}
\begin{proof}
Multiply \eqref{eq:spectral} by $\sum\kappa_j\Lambda_j$ and integrate. Since $\int\abs{D(\abs{1-x})}\Lambda_j\ge\abs{D_j}\ge D_j^2/B_j$,
\[
\Om(h)\sum_j\kappa_j\ \ge\ \sum_j\kappa_jw_j-2\sum_{l\ge1}c_l\bigl(p_l^2+q_l^2\bigr)+\sum_j\frac{\kappa_j}{B_j}D_j^2 .
\]
We claim that $\mu_l\ge2c_l$ for all $l>n$. If $l=2mk\pm l'$ with $k\ge1$ and $1\le l'\le m$, then $c_l=c_{l'}\,(l'/l)^2$ and $l\ge2m-l'$, so the claim follows from \eqref{eq:tail}. If $l$ is a multiple of $2m$, then $c_l=0$. By \eqref{eq:parseval},
\[
-2\sum_{l>n}c_l\bigl(p_l^2+q_l^2\bigr)\ \ge\ -\sum_{l>n}\mu_l\bigl(p_l^2+q_l^2\bigr)\ \ge\ -\frac{\mu_1+\mu_2}8+\sum_{l=1}^n\mu_l\bigl(p_l^2+q_l^2\bigr).
\]
Finally $\int\lambda(f^2+u^2-\frac14)\le0$ and $s_l(p_l-a_l)(p_l-b_l)\le0$.
\end{proof}

\paragraph{Keeping the error in the secant estimate.}
At an intersection of boxes we may have $p_l\in[x_l,y_l]\subset[a_l,b_l]$. The secant errors in the last line of the proof cannot all be chosen independently. For arbitrary $\eta_0,\eta_1\ge0$ put $i(l)=l\bmod 2$ and
\begin{equation}\label{eq:gain}
 G=\sum_{l=1}^n\ \min_{x_l\le t\le y_l}
 \left\{s_l(t-a_l)(b_l-t)+\eta_{i(l)}t^2\right\}
 -\frac{\eta_0+\eta_1}{8}.
\end{equation}
One can add $G$ to the right of \eqref{eq:cert}, even together with
$\frac12(\eta_0+\eta_1)\int_0^1u^2$.
Indeed \eqref{eq:parseval} applied to $f$ alone bounds the contribution of the $p_l^2$ in each parity by $1/8-\frac12\int_0^1u^2$. Evaluate each minimum at $p_l$ and rearrange. Either parity can be omitted by retaining only the original secant estimate there.

When $\eta_{i(l)}\le s_l$ the minimum is at an endpoint. Otherwise the smaller endpoint value of any tangent line gives a lower bound, with equality for a tangent at a minimiser. In particular the numerical selection of the tangent point requires no error estimate. We use the same improvement $G$ to increase $V$ in \cref{lem:improve} below.

\subsection{The two quadratic forms}
Both forms in \eqref{eq:cert} are integrals $\int\lambda\vp^2$ plus finitely many squares of linear functionals.

\begin{lemma}\label[lemma]{lem:inertia}
Let $\lambda$ be bounded with positive infimum on $(0,1)$, let $\vp_1,\dots,\vp_r\in L^2(0,1)$ and $d_i\ne0$, and put
\[
q(\vp)=\int_0^1\lambda\vp^2+\sum_{i=1}^rd_i\Bigl(\int_0^1\vp\vp_i\Bigr)^2,\qquad H=\Bigl(\frac{\delta_{ik}}{d_i}+\int_0^1\frac{\vp_i\vp_k}\lambda\Bigr)_{1\le i,k\le r}.
\]
Suppose that $H$ is invertible. Then $q$ is positive definite on $L^2(0,1)$ if and only if $H$ has as many negative eigenvalues as there are negative numbers among the $d_i$. In this case, for $\psi\in L^2(0,1)$ and $\eta_i=\int\psi\vp_i/\lambda$,
\begin{equation}\label{eq:inverse}
\max_{\vp\ne0}\frac{\bigl(\int\vp\psi\bigr)^2}{q(\vp)}=\int_0^1\frac{\psi^2}\lambda-\eta^{\mathsf T}H^{-1}\eta .
\end{equation}
\end{lemma}
\begin{proof}
For $\vp\in L^2(0,1)$ and $y\in\R^r$,
\[
q(\vp)-\sum_i\frac1{d_i}\Bigl(y_i-d_i\int\vp\vp_i\Bigr)^2=\int_0^1\lambda\Bigl(\vp+\sum_i\frac{y_i\vp_i}\lambda\Bigr)^2-y^{\mathsf T}Hy .
\]
Count the negative squares on both sides. If $q$ has $\nu$ of them, $H$ has $\nu'$ negative eigenvalues and $\nu''$ of the $d_i$ are negative, then $\nu+(r-\nu'')=r-\nu'$. So $\nu=0$ if and only if $\nu'=\nu''$. The kernel of $q$ is trivial because $H$ is invertible. The function $\vp=\psi/\lambda-\sum_iz_i\vp_i/\lambda$ with $z=H^{-1}\eta$ satisfies $\lambda\vp+\sum_id_i\vp_i\int\vp\vp_i=\psi$, and the maximum in \eqref{eq:inverse} is $\int\vp\psi$.
\end{proof}

On the space of functions with integral $0$ the same statement holds if $\int\vp_i\vp_k/\lambda$ is replaced by
\[
\int\frac{\vp_i\vp_k}\lambda-\Bigl(\int\frac1\lambda\Bigr)^{-1}\int\frac{\vp_i}\lambda\int\frac{\vp_k}\lambda .
\]
So the positivity of $Q$ and the minimum of $E$ are questions about matrices with at most $n+\frac m2+1$ rows. If $Q\ge0$ and the right-hand side of \eqref{eq:cert} without $Q(u)$ is greater than $T\sum\kappa_j$ for all $f$ with integral $0$, then no function with these $a_l$, $b_l$, $B_j$ satisfies $\Om(h)\le T$.

If the constant is too small to exclude a set of functions, the multipliers still give information about the odd part.

\begin{lemma}\label[lemma]{lem:improve}
In \cref{prop:cert} suppose that $Q$ is positive definite and $\Om(h)\le T$. Let $V$ be the minimum of the right-hand side of \eqref{eq:cert} without $Q(u)$ over all $f$ with integral $0$. Then
\[
D_i^2\ \le\ \Bigl(T\sum_j\kappa_j-V\Bigr)\max_{v\ne0}\frac{D_i(v)^2}{Q(v)}\qquad(0\le i\le m).
\]
Moreover $D_{m-i}=D_i$, and $\abs{D_i-D_j}\le\frac{\abs{i-j}}m$ for $0\le i,j\le\frac m2$.
\end{lemma}
\begin{proof}
The first claim follows from $Q(u)\le T\sum\kappa_j-V$. The second one follows from $\abs{D(s)-D(s')}\le\frac12\abs{s-s'}$. If $X$ is distributed with density $\frac m2\max\{0,1-\frac m2\abs x\}$, then $D_i$ is the mean of $D(\abs{1-x_i-X})$ for $0<i<m$ and the mean of $D(1-\abs X)$ for $i=0$, and the two arguments for $i$ and $j$ differ by at most $\abs{x_i-x_j}$.
\end{proof}

By \eqref{eq:inverse} the maximum is explicit, and with the smaller numbers $B_j$ the form $Q$ is larger. So the lemma can be iterated.

\subsection{The two finite certificates}\label{sec:tree}

Take $m=240$, $n=80$. Since $\abs f\le1/2$, we have
$\abs{p_l}\le\frac12\int_0^1|\cos(\pi lt/2)|\dx t=1/\pi<0.32$.
Complementation changes the signs of $f,u$ and preserves the peak, so take $p_2\ge0$. The estimate $\abs{D(s)}\le(1-s)/2$ gives
$\abs{D_j}\le(1-\abs{1-x_j})/2$ for $0<j<m$ and
$\abs{D_0},\abs{D_m}\le1/(3m)$.

A node retains a box $a_l\le p_l\le b_l$ and bounds $|D_j|\le B_j$. A split replaces one interval by two closed subintervals with a common endpoint. An improvement applies \cref{lem:improve}, followed by the Lipschitz bounds there. To exclude a leaf we verify positive definiteness of the odd form and a lower bound for the even expression greater than the proposed peak times $\sum_j\kappa_j$. The function $\lambda$ is positive and constant on the $480$ equal subintervals of $[0,1]$. All Gram entries are thus integrals of elementary functions.

\phantomsection\label{proof:location}
\begin{proof}[Proof of \cref{thm:location}]
For $T=0.380857$, the tree in \texttt{location.npz} has $392$ splits and $30$ improvements. The $392$ excluded leaves have lower bounds above $0.3808570079$. Exactly one box remains. Comparing its endpoints to the integers in \cref{thm:location} gives the claimed ranges. For any $s\in[0,1]$ take a nearest $s_j=|1-x_j|$. Then $|s-s_j|\le1/m$. For the tent variable $X$ of \cref{lem:improve}, convexity and symmetry give
\[
 |D(s)-D_j|\le\tfrac12\mathbb E|1/m-X|=13/(24m).
\]
Here one may take $j\le m/2$, using the Lipschitz extension $D(|t|)$ across zero and the folded tent at $j=0$. In the remaining box the sum $B_j+13/(24m)$ is less than $0.0348$ everywhere and less than $0.0204$ for $s_j\ge7/24$. The primitive in \cref{thm:location} equals $2D(s)$. The upper examples in \cref{sec:upper} place every minimiser for $c$ in this range.
\end{proof}

\phantomsection\label{proof:bound}
\begin{proof}[Proof of \cref{thm:bound}]
Assume $\Om(h)\le T=\BOUND$. Intersect the surviving box, retaining the unrounded $B_j$, with the tree in \texttt{general\_bound.npz}. It has $\SPLITS$ splits, $\IMPROVE$ improvement nodes and $\LEAVES$ leaves. Of these, $456$ are disjoint from the retained cosine box. At each intersection take the smaller of the two bounds on each $|D_j|$. At an improvement node use \eqref{eq:gain} with the original secants and the intersected intervals. When the bound on $Q$ is positive, apply the recorded number of iterations plus three, imposing the Lipschitz bounds after each iteration and retaining every previous upper bound.

Of the $11\,708$ intersecting leaves, two split further into nine and five boxes, respectively, in \texttt{section-8897.npz} and \texttt{section-8920.npz}. On the other leaves use the multipliers in \texttt{coupled.npz} at $411$ indices, then those in \texttt{refined.npz} at $42$ further indices and the original multipliers elsewhere. Either the original or the intersected box gives valid secants. Their minima on the whole mean-zero space can differ. If needed add \eqref{eq:gain}, selecting a trial $\eta_i$ in each parity from binary approximations to $2^{-40+k/4}$, $0\le k\le155$, and verifying the gain by the endpoint or tangent estimate. The calculation excludes all $11\,720$ final boxes. Attainment in \cref{prop:exist} gives $c>T$. The witness in \cref{sec:upper} proves the upper bound in \eqref{eq:num}, and \cref{thm:partition} gives \eqref{eq:introinteger}.
\end{proof}

\paragraph{Verification.}
The program \texttt{verify\_joint.py} reads the binary multipliers and checks both trees directly. It verifies coverage, derives the bounds on the odd part and compares lower endpoints with the thresholds before decimal rounding. We give details of the error test since the slack at some leaves is small.

Let $G$ be the Gram matrix in \cref{lem:inertia} after projection off constants when required. For the diagonal coefficient matrix $D$ the check uses the congruent matrix $H_0=\operatorname{sgn}D+|D|^{1/2}G|D|^{1/2}$. Zero coefficients can be dropped. We round effective quadratic coefficients down for the lower estimate. A triangular factorisation proposes $W$ and a diagonal signature matrix $J_0$. Interval products check
\[
 \|WH_0W^{\mathsf T}-J_0\|_\infty\le\epsilon<1/2 .
\]
Symmetry bounds the spectral norm by the row-sum norm. Thus $W$ is invertible and the inertia is that of $J_0$. Moreover
$|z^{\mathsf T}H_0^{-1}z|\le\|Wz\|_2^2/(1-\epsilon)$.
For the odd inverse in \cref{lem:improve}, with a trial solution $y$ and residual $e=x-H_0y$, use
$x^{\mathsf T}H_0^{-1}x=y^{\mathsf T}x+y^{\mathsf T}e+e^{\mathsf T}H_0^{-1}e$.
For the even minimisation let $r$ be the residual linear coefficient after translation by the trial function. Completing the square and applying \eqref{eq:inverse} bounds the loss by
\[
 \tfrac14\left(r^{\mathsf T}Gr+
 \|W|D|^{1/2}Gr\|_2^2/(1-\epsilon)\right).
\]
Trial solutions may therefore be found in ordinary floating point. The check uses $160$-bit ball arithmetic \cite{Joh17} for the even value and residual. Matrix products use midpoint and radius enclosures \cite{Rum99}. For midpoints $A,B$, radii $R,S$ and inner dimension $k$, the radius includes
$|A|S+R(|B|+S)+\gamma_k|A||B|$, with $\gamma_k\ge ku/(1-ku)$ and $u=2^{-53}$. The code inflates the radii for their own rounding and includes an absolute allowance for underflow. The arithmetic assumes IEEE binary64 with conventional dot products.
\subsection{A common approximation space and a bound on the first moment}\label{sec:stability}

We prove the remaining assertions of \cref{thm:location}. In the certificate argument we discarded two nonnegative remainders. The first measures how much of the pointwise bound is unused. The second is a quadratic form in the deviation from a fixed function. Keeping both gives a common approximation space for all the functions in the theorem.

Use multiplier number $0$ in \texttt{location.npz} on the surviving box. Extend its weight $\lambda$ evenly to $I$. Let $V$ be as in \cref{lem:improve} and $g=0.380857\sum\kappa_j-V$. One can use a verified lower bound in place of $V$. The checks in \texttt{verify\_stability.py} give
\[
 g<0.000243842275,\quad \int_0^1\lambda>0.01982415,\qquad
                \min_{7/8\le t\le1}\lambda(t)>0.05695522 .
\]
For the odd form apply \cref{lem:improve} twenty times with this multiplier, then take the Lipschitz bounds. Let $f_*$ minimise $E$ on the mean-zero space and $E_0$ be its quadratic part. It is coercive there by \cref{lem:inertia} and finite rank. Retaining the cap term in \eqref{eq:cert} gives
\begin{equation}\label{eq:budget}
 \int_0^1\lambda(\tfrac14-f^2-u^2)+ E_0(f-f_*)+Q(u)\le g .
\end{equation}
This remains valid with the rounded-down quadratic coefficients of the verifier, using the corresponding $f_*$. The first term equals $\frac12\int_I\lambda h(1-h)$ and dominates $2\int_0^1\lambda|fu|$. In particular
\[
 \frac{\int_I\lambda(2h-1)^2}{\int_I\lambda}>0.95079896,\qquad
 \int_{7/8\le|t|\le1}h(1-h)<0.008562596 .
\]
The comparisons use the unrounded values. In the two end intervals the set where $1/4\le h\le3/4$ thus has length less than $0.045668$, and the integral distance to the nearest binary values is less than $0.017126$.

In $L^2(\lambda\,dt)$ on $(0,1)$ each form has operator equal to the identity plus an operator of finite rank. The table bounds the dimensions of the spectral subspaces below $1-1/d$. For the even form we can count on the full space, since restriction to the mean-zero space cannot increase this number.
\[
\begin{array}{c|rrrrrrrrr}
d&2&4&8&16&32&64&128&512&8192\\ \hline
E_0&10&12&14&15&17&18&19&21&24\\
Q&0&0&0&0&0&0&0&0&1
\end{array}
\]
To check a column, subtract $(1-1/d)\int\lambda v^2$ and multiply by $d$. In the notation of \cref{lem:inertia} the count is the number of negative coefficients minus the negative index of the resulting matrix $H$. The verifier checks its inertia by the same congruence as for the lower bound. Let $V_d$ be spanned by the even extension of $f_*$ and the even and odd extensions of the two spectral subspaces, restricting the even form to mean zero. All elements have integral zero. By \eqref{eq:budget}
\begin{equation}\label{eq:space}
 \int_I\lambda h(1-h)+(1-1/d)\,\dist_{L^2(I,\lambda\,dt)}(h-J/2,V_d)^2\le 2g .
\end{equation}
The spaces in the first eight columns consist entirely of even functions. Complementation negates $h-J/2$, leaving the same spaces. Taking $d=512$ proves the approximation in \cref{thm:location}. Since $V_{512}$ consists of even functions, the same error bound applies to the odd part. In fact the two ends can be approximated by the \emph{same} binary pattern after reflection. Write $R=\{7/8\le |t|\le1\}$ and let $e$ be the indicator of $f\ge0$, extended evenly. Pairing opposite points gives
\[
  \int_R |h-e|\le2\int_R [h(1-h)+u^2]
       \le\frac{4g}{(1-1/512)\min_R\lambda}<0.017159 .
\]
Indeed $1/2-|f|\le2(1/4-f^2)$ on the positive half and \eqref{eq:space} controls the sum.

\paragraph{The signed first moment.}
A separate use of the absolute value in \eqref{eq:spectral} improves the moment estimate. Write $D_i'$ for the common $D_j$ with $|j-m/2|=i$ and combine the corresponding $\kappa_j$ into $k_i$, with the analogous notation $B_i'$. We may decrease $k_i$ in the odd penalty. The tents form a partition of unity after weighting by their integrals before normalisation. Consequently
\[
 \frac12\int_I t h(t)\dd t=\int_0^1D(t)\dd t=\sum_{i=0}^{m/2} t_i D_i',
 \qquad t_0=t_{m/2}=1/m,\quad t_i=2/m\quad (0<i<m/2).
\]
Choose numbers $0\le r_i\le1$. Since $|D_i'|\ge (1-r_i)(D_i')^2/B_i'+r_iD_i'$, we have
\[
       Q_r(u)+\sum_i k_i r_iD_i'\le g ,
\]
where $Q_r$ replaces $k_i$ in the quadratic penalty by $(1-r_i)k_i$. Put $L=0.00281933$. For the positive number $s$ and $r_i$ in \texttt{moment.json}, the same inertia test verifies $sL>g$ and positivity of the form
\[
 Q_r(u)-\frac1{sL-g}
             \left(\sum_i(st_i-k_i r_i/2)D_i'\right)^2 .
\]
Only one row and column are added to the Gram matrix. The new test function is a linear combination of the existing ones. For $u\ne0$, completing the square gives
\[
       s\int_I t h(t)\dd t
       <\sum_i k_i r_iD_i'+Q_r(u)+sL-g\le sL.
\]
Reflection gives the opposite inequality. This argument uses the quadratic penalty to control the part of the first moment that the linear term leaves over.

\section{Odd variations and stationary measures}\label{sec:even}

White expects that there is an even extremal function, which means $c=\ce$. If $h$ is even and $u$ is odd, then the terms with $h$ in \eqref{eq:var} cancel, because $h(t+x)+h(t-x)$ is an even function of $t$. For $0\le x\le2$ this leaves
\begin{equation}\label{eq:odd}
C_{h+u}(\pm x)=C_h(x)\ \mp\int_{1-x}^1u(t)\dx t\ -\ A_u(x).
\end{equation}
The first variation of $C_h$ in odd directions does not depend on $h$, and it vanishes for all contact shifts if $u$ is supported in $\abs t<1-\max K(h)$. We use this in two ways.

\subsection{Finitely many contact shifts}

\begin{proposition}\label[proposition]{prop:odd}
Let $h\in\cHe$, let $F=\{t\in I:0<h(t)<1\}$, and suppose that $C_h$ attains its maximum at finitely many shifts and that $F\cap(F-y)$ has positive measure for all $y\in K(h)$. Then $h$ is not a local minimiser of $\Om$ on $\cH$ in the norm of $L^\infty(I)$. In particular $\Om(h)>c$.
\end{proposition}
\begin{proof}
Let $y_1,\dots,y_l$ be the nonnegative elements of $K(h)$. There is $\delta>0$ such that the symmetric set $E=\{\delta\le h\le1-\delta\}$ satisfies $\abs{E\cap(E-y_i)}>0$ for all $i$. Choose density points $s_i$ of $E\cap(E-y_i)$ and small intervals $J_i\ni s_i$, and let $f_i\ne0$ be a bounded function with integral $0$ that vanishes outside $J_i\cap E\cap(E-y_i)$. Put $g_i(t)=f_i(t)+f_i(t-y_i)$, or $g_i=f_i$ if $y_i=0$, and
\[
u(t)=\sum_{i=1}^l\bigl(g_i(t)-g_i(-t)\bigr).
\]
This function is odd, bounded, and vanishes outside $E$. For almost all choices of $s_1,\dots,s_l$ the points $\pm s_i$, $\pm(s_i+y_i)$ with $y_i>0$ and $\pm s_i$ with $y_i=0$ are different from each other and from the points $\pm(1-y_j)$, and two of them have a distance in $K(h)$ only if they are $s_i$ and $s_i+y_i$, or $-s_i$ and $-s_i-y_i$. Indeed every other coincidence is a nontrivial linear equation for $s_1,\dots,s_l$. If the intervals $J_i$ are short enough, it follows that $A_u(y_i)\ge2\norm{f_i}_2^2>0$ for all $i$, and that $\int_{1-x}^1u=0$ for all $x\ge0$ in a neighbourhood $U$ of $K(h)$, since $u$ has integral $0$ over each of the short intervals on which it is supported. By \eqref{eq:odd}, $C_{h+\eps u}(\pm x)=C_h(x)-\eps^2A_u(x)$ for $0\le x\in U$. Hence $\Om(h+\eps u)<\Om(h)$ for small $\eps>0$.
\end{proof}

The same construction preserves any finite list of linear observations. On each positive-measure intersection choose $f_i$ in the common kernel of its integral and the finitely many linear functionals obtained by translating and reflecting the prescribed tests. The space of bounded functions there is infinite dimensional.
\subsection{The second variation}

For even $v$ the function $L_v$ in \eqref{eq:var} is even. Let $\mathcal V(h)$ be the set of even functions $v\in L^\infty(I)$ with $\int v=0$, $v\ge0$ almost everywhere on $\{h=0\}$ and $v\le0$ almost everywhere on $\{h=1\}$.

\begin{proposition}\label[proposition]{prop:second}
Let $h\in\cHe$ be a local minimiser of $\Om$ on $\cH$ in the norm of $L^\infty(I)$. Let $u\in L^\infty(I)$ be odd and equal to $0$ outside $\{\delta\le h\le1-\delta\}$ for some $\delta>0$, with $\int_{1-x}^1u=0$ for all $x\ge0$ in a neighbourhood of $K(h)$. Then there is a probability measure $\nu$ on $K(h)\cap[0,2]$ with
\begin{equation}\label{eq:second}
\int L_v\dx\nu\ge0\quad\text{for all }v\in\mathcal V(h),\qquad \int A_u\dx\nu\le0 .
\end{equation}
\end{proposition}
\begin{proof}
If $u=0$, separation of the first derivatives from the strictly negative cone gives the assertion for feasible directions. The approximation below extends it to $\mathcal V(h)$, with no truncation needed if $h$ is binary. Otherwise take $u\ne0$. For $\sigma>0$ let $\mathcal V_\sigma$ be the set of all even $v$ with $\abs v\le1$, $\int v=0$, $v\ge0$ on $\{h<\sigma\}$ and $v\le0$ on $\{h>1-\sigma\}$. This set is convex and weak-$*$ compact, and $v\mapsto L_v$ is linear and continuous from $\mathcal V_\sigma$ to $C([0,2])$, because the brackets in \eqref{eq:var} form a compact subset of $L^1(I)$. Let $K=K(h)\cap[0,2]$ and let $\rho>0$. Suppose that $\rho L_v-A_u<0$ on $K$ for some $v\in\mathcal V_\sigma$. For small $\eps>0$ the function $h_\eps=h+\eps u+\eps^2\rho v$ belongs to $\cH$, and by \eqref{eq:var} and \eqref{eq:odd}
\[
C_{h_\eps}(\pm x)=C_h(x)+\eps^2\bigl(\rho L_v(x)-A_u(x)\bigr)+O(\eps^3)
\]
for $x\ge0$ in a neighbourhood of $K$. So $\Om(h_\eps)<\Om(h)$ for small $\eps$, which is a contradiction. Hence $\max_K(\rho L_v-A_u)\ge0$ for all $v\in\mathcal V_\sigma$. By the minimax theorem there is a probability measure $\nu_{\rho,\sigma}$ on $K$ with $\int(\rho L_v-A_u)\dx\nu_{\rho,\sigma}\ge0$ for all $v\in\mathcal V_\sigma$. The choice $v=0$ gives $\int A_u\dx\nu_{\rho,\sigma}\le0$, and for all $v\in\mathcal V_\sigma$ we have $\int L_v\dx\nu_{\rho,\sigma}\ge-\frac1\rho\norm{A_u}_\infty$. Let $\nu$ be a weak-$*$ limit as $\rho\to\infty$ and $\sigma\to0$. Then $\int A_u\dx\nu\le0$, and $\int L_v\dx\nu\ge0$ for all $v\in\bigcup_\sigma\mathcal V_\sigma$. Every $v\in\mathcal V(h)$ with $\abs v\le\frac12$ is a limit in $L^1(I)$ of elements of this union. Replace $v$ by $0$ on $\{0<h<\sigma\}\cup\{1-\sigma<h<1\}$, whose measure tends to $0$, and restore the integral on $\{\delta\le h\le1-\delta\}$.
\end{proof}

When $K(h)$ is null and zero is inactive, the probability in \eqref{eq:second} exists for every odd $u\in L^2(F)$, $F=\{0<h<1\}\cap I$. One can correct the integrals across the cuts while changing the autocorrelation arbitrarily little on $K(h)$. Theorems 6.2 and 6.3 of \paperref{Fractional-sets}{Fractional sets and stationary measures} prove this and give a strict asymmetric descent path for any even source of peak at most $0.380857$ with null contact set and saturated length at most $0.342$.

The first condition in \eqref{eq:second} is the first order condition for minimisers in $\cHe$. If White's expectation is correct, then \cref{prop:second} applies to an even extremal function.

\subsection{Analytic multipliers}\label{sec:multiplier}
Suppose that one measure $\nu$ satisfies \eqref{eq:second} for all $u$. Then $\nu$ is very rigid. For an odd function $u$ with compact support let $v=u$ on $(0,\infty)$ and $v=0$ elsewhere. Then
\begin{equation}\label{eq:hankel}
A_u(x)=2A_v(x)-(v*v)(x)\qquad(x>0).
\end{equation}
The first term contains the differences of two points in the support of $v$, and the second term contains their sums. For sets $G,G'\subset\R$ let $G\pm G'=\{s\pm t:s\in G,\ t\in G'\}$.

\begin{theorem}[Analytic multipliers]\label{thm:analytic}
Let $G\subset(0,\infty)$ be open and bounded, and let $\nu$ be a finite measure on $(0,\infty)$ with $m=\min\supp\nu>0$. Suppose that $\int A_u\dx\nu\le0$ for all bounded odd functions $u$ that vanish outside a compact subset of $G\cup(-G)$.
\begin{enumerate}
\item On the open sets $G+G$ and $(G-G)\cap(0,\infty)$ the measure $\nu$ has a real analytic density.
\item If $J\subset G$ is an interval, then $\nu$ vanishes on $(0,\abs J)$, and the density on $J+J$ is identically $0$ or positive everywhere.
\end{enumerate}
In particular the smallest point $m$ of $\supp\nu$ is not the difference of two points in $G$.
\end{theorem}
\begin{proof}
For bounded functions $v$, $w$ that vanish outside compact subsets of $G$ put $A_{v,w}(x)=\int v(t)w(t+x)\dx t$ and
\[
B(v,w)=\int\bigl(v*w-A_{v,w}-A_{w,v}\bigr)\dx\nu .
\]
By \eqref{eq:hankel} the assumption says that $B(v,v)\ge0$. Hence $B(v,w)^2\le B(v,v)\,B(w,w)$.

\smallskip
\emph{Sums $2s$.} Let $s\in G$, and let $S\ni s$ be an open interval with $\abs S<m$ and $\overline S\subset G$. If $v$ vanishes outside $S$, then $A_v=0$ on $\supp\nu$ and
\[
B(v,v)=\int v*v\dx\nu\ \ge\ 0 .
\]
Let $\rho\ge0$ be a smooth even function with integral $1$ that vanishes outside $(-\eps,\eps)$, and let $n_\eps=\nu*\rho*\rho$. If $v$ is continuous and its support has distance more than $\eps$ from the endpoints of $S$, then
\[
\iint v(s_1)\,v(s_2)\,n_\eps(s_1+s_2)\dx s_1\dx s_2=\int(v*\rho)*(v*\rho)\dx\nu\ \ge\ 0 .
\]
By a theorem of Bernstein and Widder \cite{Wid34} there is a positive measure $\mu_\eps$ with $n_\eps(x)=\int e^{\lambda x}\dx\mu_\eps(\lambda)$ on $S+S$, apart from intervals of length $2\eps$ at both ends. So $n_\eps$ is convex, and it extends to a holomorphic function with $\abs{n_\eps(z)}\le n_\eps(\Re z)$ in the vertical strip over this interval. By convexity, $n_\eps$ is at most $\nu(\R)/(2r)$ at distance $r$ from the ends of the interval. As $\eps\to0$, a subsequence of $n_\eps$ converges locally uniformly in the strip over $S+S$, and the restriction of the limit to $S+S$ is a density $n$ of $\nu$. This proves (i) near $2s$. If $S$ is replaced by a smaller interval, then Cauchy's estimates give constants $C$ and $r>0$ with
\begin{equation}\label{eq:cauchy}
\abs{n^{(k)}}\le C\,k!\,r^{-k}\quad\text{on }S+S\qquad(k\ge0).
\end{equation}
Moreover $n\bigl(\frac{x+y}2\bigr)^2\le n(x)\,n(y)$. If $n$ vanishes at one point of $J+J$, where $J\subset G$ is an interval, then it vanishes near this point, and hence on $J+J$ by analyticity.

\smallskip
\emph{Two different points.} Let $s<t$ be points of $G$. Choose disjoint intervals $S\ni s$ and $S'\ni t$ of length less than $m$ such that \eqref{eq:cauchy} holds on $S+S$ and on $S'+S'$ with the same constants. Let $\vp\in C_c^\infty(S)$, $\psi\in C_c^\infty(S')$ and $j,k\ge0$. Since $\vp^{(j)}*\vp^{(j)}=(\vp*\vp)^{(2j)}$,
\[
B\bigl(\vp^{(j)},\vp^{(j)}\bigr)=\int(\vp*\vp)\,n^{(2j)}\dx x\ \le\ C\,(2j)!\,r^{-2j}\,\norm\vp_1^2 ,
\]
and the same holds for $\psi$. The interval $S$ lies to the left of $S'$, so $A_{\psi^{(k)},\vp^{(j)}}=0$ on $(0,\infty)$ and
\[
B\bigl(\vp^{(j)},\psi^{(k)}\bigr)=\int\Bigl((\vp*\psi)^{(j+k)}-(-1)^j\,(A_{\vp,\psi})^{(j+k)}\Bigr)\dx\nu .
\]
We use this for $(j,k)=(N,N)$ and for $(j,k)=(N+1,N-1)$. The order $2N$ of the derivatives is the same, and the signs $(-1)^j$ are different. By the Cauchy--Schwarz inequality for $B$,
\[
\Bigl|\int(\vp*\psi)^{(2N)}\dx\nu\Bigr|+\Bigl|\int(A_{\vp,\psi})^{(2N)}\dx\nu\Bigr|\ \le\ 4C\,(2N)!\,r^{-2N}\,\norm\vp_1\norm\psi_1\qquad(N\ge1).
\]
Let $\psi$ run through an approximate identity at $t$. Then $\vp*\psi$ tends to $\vp(\cdot-t)$ and $A_{\vp,\psi}$ to $\vp(t-\cdot)$. So the distribution $\nu^{(2N)}$ is a function bounded by $4C(2N)!\,r^{-2N}$ on $S+t$ and on $t-S$. By Taylor's formula $\nu$ has a real analytic density near $s+t$ and near $t-s$. This proves (i).

\smallskip
If $J\subset G$ is an interval, then $(0,\abs J)\subset G-G$. The density of $\nu$ on $(0,\abs J)$ is real analytic and vanishes on $(0,m)$. So it is $0$.
\end{proof}

\begin{corollary}\label[corollary]{cor:force}
Suppose $h$ is an even local minimiser with unrestricted competitors, $0\notin K(h)$ and $p=\min_{y\in K(h)}|1-|y||>0$. Suppose only one probability $\nu$ on the nonnegative contacts satisfies the first inequality of \eqref{eq:second} for all $v$. Let $G$ be the set of $t\in(0,p)$ having a neighbourhood on which $0<h<1$ almost everywhere. Then the conclusions of \cref{thm:analytic} hold for $\nu$ and $G$. In particular $\min\supp\nu\notin G-G$ and $C_h=\Om(h)$ on $J'+J'$ for every interval $J'\subset G$ with $\nu(J'+J')>0$.
\end{corollary}
\begin{proof}
For bounded odd $u$ compactly supported in $G\cup(-G)$ every integration limit $1-x$ near the nonnegative contacts lies outside the support and to one side of it. Thus the primitive vanishes there by oddness. Truncate $u$ symmetrically to $\{\delta\le h\le1-\delta\}$. By uniqueness, \cref{prop:second} gives the same measure for each truncation. Passing to the limit in $L^2$ gives the sign condition of \cref{thm:analytic}. Strict positivity on $J'+J'$ forces the entire interval into the closed contact set.
\end{proof}
This covers every even minimiser for $c$ with $\max K(h)<1$ and a unique multiplier, since zero is inactive by \cref{thm:zero}. Contacts on both sides of $1$ are also allowed if the cut at the origin is avoided.
\paragraph{When the probability depends on the direction.}
Write $S=\{t\in I:h(t)\in\{0,1\}\}$. Two consequences for an even minimiser of the unrestricted problem require neither uniqueness of the probability nor regularity of $h$. If $|S|\le9/10$, the contact set has Hausdorff dimension at least $1/2$ and lower box dimension one. In fact the length of its $\delta$-neighbourhood times $\log(1/\delta)$ tends to infinity. If in addition it is null, a Cantor family of stationary probabilities has nonzero, pairwise mutually singular restrictions to the shifts joining sets of fractional points of positive measure. Those restrictions have Fourier transforms tending to zero at infinity. The proofs in \paperref{Symmetry-and-contacts}{Symmetry breaking and contact intervals} and \paperref{Fractional-sets}{Fractional sets and stationary measures} use one odd perturbation to test many shifts at once. They also yield strict descent for every even source in the neighbourhood specified below.

\subsection{Numerical evidence}\label{sec:numerical}
\Cref{tab:even} compares the best values of $\Om$ that we found with and without symmetry. The first column is the result of a search that uses the following observation. If $h$ is even, then \eqref{eq:spectral} is a formula for $C_h$ in terms of the numbers $p_l^2$. So the overlap function does not depend on the signs of the numbers $p_l$. Suppose that we change the signs of $p_l$ for all $l$ in an interval whose ends are close to sign changes of the sequence $p_1,p_2,\dots$. The new function is often close to a function in $\cHe$, and minimisation from there leads to another local minimum with nearly the same value. In this way we found $24$ even functions with $428$ steps and $\Om(h)<0.3809$ such that any two of them, also after replacing one of them by $1-h$, have distance at least $0.1$ in $L^1(I)$. 

For the second column, an even function with $428$ steps and $\Om(h)\simeq0.3808786$ was perturbed by small random odd functions. Minimisation from there leads to values close to $0.38086$, below all values found with symmetry, and a distance of about $1.4\cdot10^{-5}$ between the first two columns remains when the steps are refined. The functions in the first column are not stable either. After a small odd perturbation of those with $428$ and $856$ steps, one minimisation leads to $0.3808670$ and $0.3808666$. The third column was obtained in the same way from a step function with peak below $0.380855$ in \cite{Qua26}, which is not even.

\begin{table}[tbp]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rlll@{}}
\toprule
steps & even & from an even function, without symmetry & from a public construction\\
\midrule
$428$ & $0.3808715$ & $0.3808604$ & $0.3808589$\\
$856$ & $0.3808711$ & $0.3808573$ & $0.3808557$\\
$1712$ & $0.3808708$ & $0.3808570$ & $0.3808551$\\
\bottomrule
\end{tabular}
\medskip
\caption{Values of $\Om$ for step functions with equal steps, rounded up. The functions with $1712$ steps in the first two columns are in the ancillary files, where the values are verified in integer arithmetic.}
\label{tab:even}
\end{table}

The following floating-point tests concern approximate contacts, with tolerance $10^{-7}$, and approximate first-order inequalities as specified in \texttt{second\_variation.py}. The rigorous argument gives a descending path for all even sources in the closed $L^1$ ball of radius $0.00021680684$ about the even function considered below and its complement. For the even function with $1712$ steps, the largest approximate contact shift is $0.852$ up to rounding, so odd functions supported in $\abs t<0.148$ have no first order effect. We computed the measures $\nu$ that satisfy the first condition in \eqref{eq:second} up to a small tolerance. There is an odd function $u$ with this support for which $\int A_u\dx\nu>0$ for all of them. The function without symmetry in the second column agrees with this. Of the squared norm of its odd part, $92\%$ lies in $\abs t<0.148$ (\cref{fig:breaking}).

\Cref{fig:multiplier} compares the even function with \cref{cor:force}. Its smallest approximate contact shifts lie between $0.0724$ and $0.0794$. All computed measures $\nu$ give them mass at least $0.004$, and they have no mass between $0.0795$ and $0.0980$. Each of these shifts is the difference of two points at which $h$ lies between $0.6$ and $0.9$. For the shift $0.0724$ one can take $t=0.0485$ and $t=0.1209$. This configuration would contradict \cref{cor:force} at an even minimiser with a unique stationary probability and $\max K<1$.

\begin{figure}[tbp]
\centering
\includegraphics{multiplier.pdf}
\caption{The left panel shows the even function with $1712$ steps near the centre. At the two marked points $0<h<1$. The right panel shows a numerical approximation to a stationary measure $\nu$ for this function. Its smallest shifts (orange) are isolated from the others, and the first one is the distance of the two marked points. By \cref{thm:analytic} this is impossible if $\int A_u\dx\nu\le0$ for all odd $u$.}
\label{fig:multiplier}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics{figures/breaking.pdf}
\caption{The left panel shows the function with $1712$ steps in the second column of \cref{tab:even}, compared with its reflection. The dashed line is at $1-\max K$ for the even function in the first column. The right panel shows the values in the first two columns.}
\label{fig:breaking}
\end{figure}
\section{White's question in terms of integers}\label{sec:words}

Write $M_{\rm pal}(N)$ for the minimum over balanced palindromes of length $2N$. Each symbol in a palindrome occurs an even number of times, so here $N$ is even. One may also test symmetry on any word, using just the differences
\[
                 d_k=r_{A,B}(k)-r_{A,B}(-k),\quad 1\le k<2N.
\]
For example, $d_k$ is the excess of the number of ones in the last $k$ positions over the number in the first $k$. This follows by cancelling the pairs with two ones. A palindrome makes every difference vanish.

\begin{theorem}[Finite tests for evenness]\label{th:finitewhite}
For every positive even $N$,
\[
 \ce N\le M_{\rm pal}(N)
     \le\ce N+0.411432+2\sqrt{2N\log(2N+1)}.
\]
For every balanced word, with $m=\max_k r_{A,B}(k)/N$ and $d_0=d_{2N}=0$,
\begin{equation}\label{eq:costsym}
 \boxed{\quad\frac{1}{N^3}\left[\sum_{k=1}^{2N-1}d_k^2-\frac16\sum_{k=0}^{2N-1}(d_{k+1}-d_k)^2\right]
       \ \ge\ \frac{16(\ce-m)_+^3}{27(0.100002)^2} .\quad}
\end{equation}
Consequently the following assertions are equivalent.
\begin{enumerate}
\item Some even function attains $c$.
\item $M_{\rm pal}(N)-M(N)=o(N)$ through the even integers.
\item Along some sequence $N\to\infty$ there are balanced words of peak $cN+o(N)$ with $\sum_k d_k^2=o(N^3)$, summed over positive lags.
\end{enumerate}
If $\ce>c$, a positive proportion of the positive lags of every sufficiently good word have $|d_k|$ of order $N$.
\end{theorem}

\begin{proof}
Sample an even minimiser by the construction of \cref{thm:rate}. Round the $N$ reflected pairs independently, using one Bernoulli variable of the prescribed mean per pair. At a nonzero lag the two indices in a summand either use independent variables or form a reflected pair. In the latter case the summand vanishes, so the expectation never exceeds $T_k(p)$. Each variable has influence at most two on a lag count or the total mass. There are $2N-1$ positive lags and two tails for the mass. The bounded differences inequality gives simultaneous upper errors at most $\sqrt{2N\log(2N+1)}$, using the same limiting argument as in \cref{sec:round}. Restore the mass by flipping pairs. The number of bits changed equals the mass error, proving the first assertion.

For the converse estimate we smooth before removing the odd part. Write $h=J/2+f+u$ with $f$ even and $u$ odd. The primitive $D(t)=\int_t^\infty u$ is even, vanishes off $I$, and satisfies $2D(1-x)=C_h(-x)-C_h(x)$ on $[0,2]$. We shall prove
\begin{equation}\label{eq:converse}
 X:=\|D\|_2^2=\tfrac14\int_0^2 |C_h(x)-C_h(-x)|^2\dd x
          \ge \frac{4(\ce-\Om(h))_+^3}{27\kappa^2},\qquad \kappa=0.100002 .
\end{equation}

\paragraph{Averaging the shifts.}
For $0<a\le10^{-3}$ write $B_a=\one_{[-a,a]}/(2a)$ and $\phi_a=B_a*B_a$. We use a bound $M$ on averages of the overlap. It suffices that
\begin{equation}\label{eq:testprob}
 \int C_h\dd\nu\le M\quad\text{whenever}\quad
 \xi_j^2\int\cos(\xi_j y)\dd\nu(y)\le a^{-2}\quad(j\ge1),\qquad
 \xi_j=\pi j/2,
\end{equation}
where $\nu$ ranges over probabilities on $[-2,2]$. In particular $M=\Om(h)$ works. We will show
\begin{equation}\label{eq:trimmed}
 c\le M+\frac{1-c^3}{3}a,\qquad
 \ce\le M+\kappa a+\|u*B_a\|_2^2 .
\end{equation}
Only $M<\ce<0.3808708$ needs consideration. Put
\[
 T(x)=(2-|x|)_+/4,\quad H=T-A_f-A_u,\qquad
 F(x)=H(x)+|D(1-|x|)| .
\]
Thus $F$ is the larger opposite overlap. For $s\ge a$, $F*\phi_s\le M$. Indeed any translate of $\phi_s$ has cosine moments bounded above by $1/(s\xi_j)^2$ by the sinc formula. Fold the real line onto the circle of length four and choose the better sign of each shift. This preserves the cosines and periodisation only adds nonnegative terms.

\paragraph{The corner at zero.}
We claim the stronger estimate
\begin{equation}\label{eq:cusp}
 F*\phi_a(x)+(2-x)/4-T*\phi_a(x)\le M\qquad(x\ge0).
\end{equation}
For $x\ge2a$ convexity of the truncated affine function on the positive axis suffices. Near zero we use the deficit at smaller scales.

For $a\le s\le2a$ put $g_s(t)=1/2+((f+u)*B_s)((1+s)t)$ on $I$. This is admissible. The mean profile at $x/(1+s)$, multiplied by $1+s$, is $(2+2s-x)/4-(A_f+A_u)*\phi_s(x)$ for $0\le x\le2+2s$. The additional signed term in the maximum is
\[
 |(D*B_s)(1+s-x)|\le (|D(1-\,\cdot\,)|*\phi_s)(x)+s/2 .
\]
Couple the arguments $1+s-x+Y$ and $1-x+Y+Z$ with $Y,Z$ independent uniform points of $[-s,s]$. Their mean distance is $s$, and $D$ is $1/2$-Lipschitz. Since $(2-x)/4-T*\phi_s(x)\le s/6$ by the first absolute moment of $\phi_s$, we obtain $(1+s)\Om(g_s)\le M+7s/6$.

Given $0<r\le a$, choose $s=r\lceil a/r\rceil$. The density $B_s$ is an average of translates of $B_r$. Thus $\|(f+u)*B_r\|_2\ge\|(f+u)*B_s\|_2$. Using $|D(1-|y|)|\le |y|/2$ and \cref{thm:zero}, we get
\begin{align*}
 F*\phi_r(0)&\le (1+s)C_{g_s}(0)-s/2+r/6\\
 &\le \tfrac72 M-\tfrac{23}{24}+\tfrac{21}{8}s+r/6
 < M-r/4 .
\end{align*}
The last comparison uses $s\le0.002$ and $r\le0.001$.

For $0\le x<2a$ put $r=a-x/2$ and $q=2r^2/(3a^2)$. The density
\[
                 \frac{\phi_a(x-y)-q\phi_r(y)}{1-q}
\]
is nonnegative since $\phi_a(x-y)\ge(r/a)^2\phi_r(y)$. It also satisfies the cosine bounds in \eqref{eq:testprob} after folding. Indeed, writing $A=a\xi_j$ and $B=r\xi_j$, we have
\[
 1-\sin^2 A\cos(2A-2B)
  =\cos^2 A+2\sin^2 A\sin^2(A-B)\ge\tfrac23\cos^2 B.
\]
The inequality follows by expanding $\cos B$ and applying Cauchy--Schwarz. Subtracting the second kernel therefore leaves the required margin $q$ in the Fourier bound. Choosing signs as before gives
\[
 M-F*\phi_a(x)\ge q(M-F*\phi_r(0))>\frac{r^3}{6a^2}
                  =(2-x)/4-T*\phi_a(x).
\]
The last equality integrates the affine part on the opposite side of zero. This proves \eqref{eq:cusp}.

\paragraph{Trimming and restoring the mass.}
Let $0\le\theta\le1$, $L=1+\theta a$. Keep $1/2+w$ on $[-L,L]$, where $w=(f+u)*B_a$ in the unrestricted problem and $w=f*B_a$ in the even problem. Write $T_-,T_+$ for the signed integrals of $w$ beyond the left and right ends. Each tail has absolute integral at most $E/2$ where
\[
                      E=(1-\theta)^2a/4 ,
\]
by integrating the linear decay of $(J*B_a)/2$. Trimming costs at most $E/2$ in the autocorrelation. At a nonnegative shift a discarded pair has its first point in the left tail or its second point in the right tail, and the other factor is bounded by $1/2$.

The mass differs from $L$ by $m=|T_-+T_+|$. If $P$ is the peak before restoring the mass and $c_*$ is the minimum in the chosen class, mix with the zero or unit function in proportion $m/(L+m)$ and rescale. The mixed product involving the constant is at most $L+m$. Hence
\[
 c_*L\le\frac{L^2P}{(L+m)^2}+\frac{Lm}{L+m},
 \qquad c_*L\le P+(1-2c_*)m+(1-c_*)m^2/L .
\]

In the even case \eqref{eq:cusp} gives $P\le M+\theta a/2+\|u*B_a\|_2^2+E/2$. Use $m\le E$ and take $\theta=0.677$. The coefficient of $a$ in the bound on $\ce-M-\|u*B_a\|_2^2$ is at most
\[
 (1/2-\ce)\theta+(3/2-2\ce)\frac{(1-\theta)^2}4
       +(1-\ce)\frac{(1-\theta)^4a}{16}<\kappa
\]
by \eqref{eq:num}.

In the unrestricted case the signed term is bounded by $|(D*B_a)(L-x)|+|T_+-T_-|/2$. The last summand and the two mass corrections together cost at most $E/2$, since $|T_+-T_-|+m\le E$ and $1-2c+(1-c)m/L<1/2$. To compare the primitive with its triangular average, couple the two kernels by their quantiles. On the upper half, after division by $a$, these are $\theta+z$ and $2-2\sqrt{1-z}$ for $0\le z\le1$, with the centred terms negated on the lower half. The mean distance divided by $a$ is
\[
 \int_0^1\max\{\theta,(1-\sqrt{1-z})^2\}\dd z
       =1/6+4\theta^{3/2}/3-\theta^2/2 .
\]
Apply the Lipschitz bound of $D$ and \eqref{eq:cusp}. Including the trimming and mass errors gives
\[
 c-M\le (1/2-c)\theta a+E+
  \tfrac a2(1/6+4\theta^{3/2}/3-\theta^2/2)
       =a(1/3-c\theta+2\theta^{3/2}/3).
\]
Take $\theta=c^2$ to finish \eqref{eq:trimmed}.

\paragraph{The count differences.}
With $M=\Om(h)$, \eqref{eq:trimmed} gives
\begin{equation}\label{eq:allscales}
 a^2[\ce-M-\kappa a]\le a^2\|u*B_a\|_2^2
   =\tfrac14\|D(\,\cdot-a)-D(\,\cdot+a)\|_2^2\le X .
\end{equation}
In fact the last upper bound can be replaced by
$X\cos^2\!\big(\pi/(2\lceil1/a\rceil+2)\big)$. Split $I$ into chains of spacing $2a$ and integrate over the first point. Almost every chain has length $l\le\lceil1/a\rceil$, and the sum of squared consecutive differences with zero boundary values has largest eigenvalue $2+2\cos(\pi/(l+1))$ by the sine basis. For $M<\ce$ take $a=2(\ce-M)/(3\kappa)<0.000871$ by \eqref{eq:num}. This proves \eqref{eq:converse}, strictly when $M<\ce$.

For a word the signed difference is linear between grid lags. With $d_0=d_{2N}=0$, integration gives
\[
 4N^3 X=\sum_{k=1}^{2N-1}d_k^2-\frac16\sum_{k=0}^{2N-1}(d_{k+1}-d_k)^2 .
\]
This proves \eqref{eq:costsym}. The equivalences follow by attainment and the palindromic bound. For the last assertion take $m\le(c+\ce)/2$ and use $|d_k|\le N$ in \eqref{eq:costsym}.
\end{proof}

\subsection{A bound at every lag}

For $0\le a\le1$ let
\[
 d(h)=\max_{0\le y\le2}|C_h(y)-C_h(-y)|,\qquad
 c(a)=\min\{\Om(h):h\in\cH,\ d(h)\le a\}.
\]
Write $M_b(N)$ for the minimum peak among balanced words with $|d_k|\le b$ at every lag, so $M_0(N)=M_{\rm pal}(N)$ when $N$ is even. The signed difference in \eqref{eq:signed} is a primitive. Hence $d$ is continuous for bounded weak-$*$ convergence by equicontinuity. The minimum exists, $c(0)=\ce$ and $c(1)=c$.

\begin{theorem}[Restrictions on opposite counts]\label{th:trade}
Write $E_N=N^{1/3}\log(2N)$. For each fixed $0<a\le1$,
\[
           0\le M_{\lfloor aN\rfloor}(N)-Nc(a)\ll_a E_N
           \qquad(N\to\infty).
\]
There is an absolute $C$ such that $M_{\lceil C\log(2N)\rceil}(N)=\ce N+O(E_N)$. For each $\epsilon>0$ there is an integer $b_\epsilon$ such that
\[
       \ce N-O_b(N^{1/3})\le M_b(N)\le\ce N+O_\epsilon(N^{1/3+\epsilon})
                     \qquad(b\ge b_\epsilon).
\]
In fact for some absolute $A$ and every $1\le b\le N$,
\begin{equation}\label{eq:allb}
 -A N^{1/3} b^{2/3}\le M_b(N)-\ce N
       \le A\min\{\sqrt{N\log(2N)}, E_N(2N)^{A/b}\}.
\end{equation}
In particular, for \emph{every} integer sequence $b_N\to\infty$ with $b_N=N^{o(1)}$,
\begin{equation}\label{eq:whitediff}
       M_{b_N}(N)-M(N)=(\ce-c)N+O(N^{1/3+o(1)}).
\end{equation}
Thus White's equality is equivalent to each of the following assertions.
\begin{enumerate}
\item For a constant $C$ one can impose $|d_k|\le C\log(2N)$ for every $k$ at cost $O(E_N)$ above $M(N)$ for every $N$.
\item For each $\epsilon>0$ one can impose a fixed bound on all $|d_k|$, depending only on $\epsilon$, at cost $O_\epsilon(N^{1/3+\epsilon})$ for every $N$.
\end{enumerate}
Moreover, with $a_*=\min_{\Om(h)=c}d(h)$,
\[
 \begin{gathered}
  c(a)=c\ \Longleftrightarrow\ a\ge a_*,\qquad a_*<0.0696,\\
 0\le\ce-c(a)\le
       \left(\frac{27(0.100002)^2}{8}\right)^{1/3} a^{2/3}.
 \end{gathered}
\]
\end{theorem}
\begin{proof}
Interpolation gives $M_b(N)\ge Nc(b/N)$ for $0\le b\le N$. The left side of \eqref{eq:converse} is at most $d(h)^2/2$, giving the stated bound on $\ce-c(a)$. In particular $M_b(N)\ge\ce N-O(N^{1/3}b^{2/3})$ with an absolute constant. Compactness gives the assertion about $a_*$, and \cref{thm:location} bounds it.

Every minimiser under the constraint has $M\le\ce$, hence $M-C_h(0)\ge23/24-5M/2>0.006$ by \cref{thm:zero}. For a fixed minimiser for $\ce$, \eqref{eq:endcontrol} gives the logarithmic tolerance. In its uniform variant write $Cs$ for the error, with $C\ge1$. For $b\ge12C$ and large $N$, take $s=\lfloor\min(b/C,\log(2N))\rfloor$. This gives the power in \eqref{eq:allb} for $A\ge4C$, with a constant factor when $s=\lfloor\log(2N)\rfloor$. The square-root bound follows from \cref{th:finitewhite}, using the same pair rounding at odd $N$ with one final bit change as in \cref{th:uniform} below. This also handles $b<12C$ by increasing $A$. Taking $b$ sufficiently large in terms of $\epsilon$ gives the fixed tolerance. The bounds in \eqref{eq:allb} and \cref{thm:partition} imply \eqref{eq:whitediff}. The equivalences follow from the upper bounds in the forward direction and division by $N$ in the converse direction.

For fixed $a>0$ choose $h$ attaining $c(a)$ and let $P\log(2N)$ bound the extra term in \eqref{eq:endcontrol} throughout a neighbourhood of $h$. Set
\[
 h_N=(1-\theta)h+\theta(h+h(-\,\cdot))/2,\qquad
 \theta=(P\log(2N)+1)/(Na).
\]
For all large $N$, $h_N$ belongs to the neighbourhood, $d(h_N)\le a-(P\log(2N)+1)/N$ and $\Om(h_N)\le c(a)+O_a(\log(2N)/N)$. After rounding each $|d_k|$ is at most $Nd(h_N)+P\log(2N)$, as required.
\end{proof}

For every fixed $b\ge1$ the leading coefficient is $\ce$. The counting result in \paperref{Finite-overlaps}{Finite observations and binary partitions, Theorem 4.6} distinguishes these restrictions even though the coefficients agree. With $b=0$ the two halves determine one another. If the even problem has a nonbinary minimiser, the rate increases strictly at each step. Its leading deficit as $b$ grows determines the least overlap at zero among even minimisers of largest entropy.

\subsection{All tolerances at once}

The implicit constant in \cref{th:trade} for a positive fraction of $N$ can depend on that fraction. We now let the fraction vary arbitrarily with the length. For odd $N$ we require $b\ge1$.

\begin{theorem}\label{th:uniform}
For $0\le s<a\le1$ we have
\begin{equation}\label{eq:modulus}
  0\le c(s)-c(a)\le 2(3/2)^{1/3}(a-s)a^{-1/3}.
\end{equation}
In particular $x\mapsto c(x^{3/2})$ is Lipschitz on $[0,1]$. Uniformly in the integer $0\le b\le N$ for which balanced words exist,
\[
      0\le M_b(N)-Nc(b/N)\le C\sqrt{N\log(2N)}
\]
with an absolute constant $C$.
\end{theorem}
\begin{proof}
We smooth only the fraction of the source needed to reduce the discrepancy. Let $h$ attain $c(a)$ and write $h=e+u$ in even and odd parts. Write $C_{g,k}(y)=\int g(t)(J-k)(t+y)\dd t$, and $C_h^\vee(y)=C_h(-y)$. Then
\[
 C_e=\tfrac12(C_h+C_h^\vee)+A_u,\qquad
 \tfrac12(C_{h,e}+C_{e,h})=\tfrac14(3C_h+C_h^\vee)+A_u .
\]
Let $\rho$ be the uniform density on $[-t,t]$ and $\phi=\rho*\rho$. Convolve both $e$ and $J-e$ with $\phi$. To obtain a complementary pair $k,J-k$ on $I$, discard the tails and fill the vacancies in proportion to the lost masses. The two $L^1$ changes sum to at most $2\int|x|\phi(x)\dd x=4t/3$, since the combined mass lost is the mass of $J*\phi$ outside $I$. The restored source is even.

Before restoration the mixed profile is the second expression convolved with $\phi$ and the new self-profile is the first convolved with $\phi*\phi$. The added autocorrelations are bounded by $\|u*\rho\|_2^2\le a^2/(2t^2)$ as in \eqref{eq:converse}. Restoration costs at most $2t/3$ for the mixed average and $4t/3$ for the self-profile. With $\theta=(a-s)/a$, the source $(1-\theta)h+\theta k$ has discrepancy at most $s$ by linearity of the signed difference. Its peak is bounded by
\[
 c(a)+2\theta(1-\theta)\frac{2t}3+\theta^2\frac{4t}3
          +(2\theta-\theta^2)\frac{a^2}{2t^2}
      \le c(a)+\theta(4t/3+a^2/t^2).
\]
Take $t=(3a^2/2)^{1/3}$ to get \eqref{eq:modulus}. The Lipschitz assertion follows from $x^{3/2}-y^{3/2}\le(3/2)\sqrt x(x-y)$ for $0\le y<x$.

\paragraph{Rounding in consecutive blocks.}
Set $\ell=\log(2N)$, $r=\lceil\sqrt{N\ell}\rceil$ and $R=\sqrt{r\ell}$. We claim that every source can be rounded to a balanced word with peak at most $N\Om(h)+O(r)$ and all prefix errors in \eqref{eq:prefix} at most $O(R)$. The constants are independent of the source.

Take the probabilities in \eqref{eq:start} and split them into consecutive blocks of size at most $r$, all but the last of size $r$. Within each block choose two fractional entries uniformly without replacement. Change them by opposite amounts until one reaches a cap, randomising between the two extremes so that the conditional mean change is zero. Repeat until at most one fractional entry remains, then round that entry with its own mean. The mass of each completed block differs by at most one from the prescribed mass.

For a fixed nonzero lag $k$, the linear term in \eqref{eq:change} has conditional mean zero. The quadratic term can increase the count by at most one and only when the two chosen entries are at distance $|k|$. Among $m$ fractional entries there are at most $m-1$ such unordered pairs, so the conditional drift is at most $2/m$ before choosing the pair. As $m$ decreases strictly, this costs $O(\log(2r))$ per block and $O(r)$ in all. Changing the two bits affects at most four products, so the centred increments are bounded by an absolute constant and there are at most $2N$ steps. Azuma's inequality and a union bound give error $O(r)$ simultaneously at all lags. Prefixes within any one block have zero drift over at most $r$ steps, so all those errors are $O(R)$. The completed block mass errors are bounded martingale differences, whose partial sums are $O(\sqrt{(1+N/r)\ell})=O(R)$. Each of the three failure probabilities can be made less than $1/4$. Balance by changing $O(R)$ bits and recall the uniform sampling error for prefixes. This proves the claim.

Choose an integer $m=\lceil C_0 R\rceil$ large enough to cover the resulting error in $d_k$. If $b\ge m$ round a minimiser for $c((b-m)/N)$. By \eqref{eq:modulus} the extra cost is $O(N^{1/3}m^{2/3})=O(r)$. If $b<m$, use the palindromic bound in \cref{th:finitewhite} for even $N$. For odd $N$ round the symmetric probabilities at length $2N$ as in that proof, restore the mass to $N-1$ by pair flips and change one zero to a one. This gives $|d_k|\le1$ and the same order of error. The finitely many small sizes are harmless. Apply \eqref{eq:modulus} at $s=0$ and $a=b/N$ when $b>0$. Interpolation gives the lower bound.
\end{proof}

\subsection{Discarding the largest counts}\label{sec:discard}

Let $M_b^{(j)}(N)$ be the minimum of the $(j+1)$st largest count subject to $|d_k|\le b$ at every lag. Thus the $j$ shifts to be discarded may be chosen after seeing the partition. We count the $4N-2$ nonzero shifts of magnitude less than $2N$, including ties separately. Write $M^{(j)}=M_N^{(j)}$.

\begin{theorem}\label{th:discard}
For every $h\in\cH$ and $t\ge0$ we have
\begin{equation}\label{eq:excess}
       \int_{\R}(C_h(y)-t)_+\dd y
                   \ \ge\ \frac98\big(c(d(h))-t\big)_+^2 .
\end{equation}
For every feasible $0\le b\le N$ and $0\le j<4N-2$,
\[
 Nc(b/N)-\frac{2\sqrt2}{3}\sqrt{jN}
        \le M_b^{(j)}(N)\le M_b(N).
\]
In particular
\[
          cN-\frac{2\sqrt2}{3}\sqrt{jN}
             \le M^{(j)}(N)\le cN+O(N^{1/3}\log(2N)).
\]
More precisely, if a word has peak $Nc(b/N)+D$ and satisfies the restriction, then its $(j+1)$st largest count $R$ satisfies
\[
 Nc(b/N)-R\le\frac{4j}9+\sqrt{\frac{16j^2}{81}+\frac89jD}.
\]
For $j=o(N)$ we have $M_b^{(j)}(N)/N=c(b/N)+o(1)$ uniformly in $b$, even if we also allow $o(N)$ exceptions to the bound on opposite differences. In particular if $b=o(N)$ the limiting coefficient is $\ce$. White's equality is equivalent to $M_b^{(j)}(N)-M^{(j)}(N)=o(N)$ for any one such pair of sequences.
\end{theorem}
\begin{proof}
The point of reflecting the tails of a smoothing kernel is that it preserves mass and contracts the primitive measuring the discrepancy. For $0<l\le2$ let $K_l(x)=(1-|x|/l)_+/l$. Smooth $h$ and $J-h$ on the line by $K_l$, obtaining $p,q$. On $I$ put
\[
       g(x)=p(x)+p(2-x)+p(-2-x)
\]
and do the same for $q$. The two functions sum to one, since the three copies of the interval cover $[-3,3]$ with disjoint interiors after reflection. The copies also preserve the separate masses. For $u$ the odd part of $h$, let $D(x)=\int_x^1 u$ on $I$. Extend $D$ by odd reflection across each end to $[-3,3]$. Its negative derivative extends $u$ by even reflection across the ends, with no boundary terms since $D(\pm1)=0$. Thus the primitive of the odd part of $g$ on $I$ is the convolution of the extended $D$ with $K_l$, which still vanishes at both ends. Hence $d(g)\le d(h)$.

The combined mass added on $I$ equals the integral of $J*K_l$ outside $I$, namely $\int |x|K_l(x)\dd x=l/3$. At each shift the increase in the product integral costs at most this mass since both factors are bounded by one. Before reflection the full correlation is $C_h*K_l*K_l$. Writing $Y=\int(C_h-t)_+$, we get
\[
 c(d(h))\le\Om(g)\le t+Y\|K_l\|_2^2+l/3
                   =t+2Y/(3l)+l/3 .
\]
Take $l=\sqrt{2Y}$, using $Y\le\int C_h=1$ and a limit if $Y=0$. This proves \eqref{eq:excess}.

For a word let $R$ be its $(j+1)$st largest count and take $t=R/N$. By linear interpolation and convexity of the positive part,
\[
     Y\le N^{-2}\sum_k(r_{A,B}(k)-R)_+
                  \le j\big(\max_k r_{A,B}(k)-R\big)/N^2\le j/N .
\]
Now $d(h)\le b/N$, so \eqref{eq:excess} gives the lower bound. Retaining the middle expression gives $9s^2/8\le j(D+s)$ for $s=Nc(b/N)-R\ge0$. Solving gives the rank estimate. The upper bounds follow by keeping all shifts. If $q$ positive lags violate the difference bound, then $\max|d_k|\le b+\lfloor(q+1)/2\rfloor$, since $d_0=d_{2N}=0$ and adjacent differences change by at most one. Apply \cref{th:uniform} and uniform continuity of $c(a)$ to conclude.
\end{proof}

For any real $p>1$, \eqref{eq:excess} also gives the moment bounds
\[
 \int C_h^p\ge \frac{9\,c(d(h))^{p+1}}{4(p+1)},\qquad
 \sum_k r_{A,B}(k)^p\ge\frac{9\,(Nc(b/N))^{p+1}}{4(p+1)}
                       \quad(\max|d_k|\le b).
\]
Indeed integrate against $p(p-1)t^{p-2}\dd t$ and use convexity between grid points.

\subsection{Prescribing the differences at selected shifts}\label{sec:pinned}

One can also test White's question by requiring equality at specified shifts. It is enough to prescribe a vanishing fraction of them. The word may depend on the choice of shifts.

\begin{theorem}\label{th:pinned}
Let $0=k_0<k_1<\dots<k_m\le N$. Put $\ell_i=k_i-k_{i-1}$ and $r=N-k_m$. Write $P_N(S)$ for the minimum peak when $d_k=0$ on $S=\{k_1,\ldots,k_m\}$. Exclude $N$ from $S$ when $N$ is odd. Uniformly in $S$, with $\kappa=0.100002$,
\begin{align}
 P_N(S)&\ge \ce N-
       \left[\frac{9\kappa^2}{32}\Big(\sum_{i=1}^m\ell_i^3+4r^3\Big)\right]^{1/3},
                                                 \label{eq:pinlower}\\
 P_N(S)&\le \ce N+O\big(E_N+\sqrt m\,\log^{3/2}(2N)\big),       \label{eq:pinupper}\\
 P_N(S)&\le \ce N+O_\epsilon(N^{1/3+\epsilon}+m)
                                     \qquad(\epsilon>0).\label{eq:pinupper2}
\end{align}
Both upper bounds hold for arbitrary feasible integer values $d_{k_i}=z_i$, on adding $O(\sum_i|z_i-z_{i-1}|)$ to the error, with $z_0=0$. In \eqref{eq:pinupper} we can require $\max_k|d_k|\le\max_i|z_i|+O(\log(2N))$ simultaneously. In \eqref{eq:pinupper2} the extra term in the difference bound is $O_\epsilon(1)$.

In particular, the following are equivalent.
\begin{enumerate}
\item An even function attains $c$.
\item For every $N$ and any set of at most $\lfloor N^{2/3}/\log(2N)\rfloor$ shifts in $[1,N-1]$ one can impose $r_{A,B}(k)=r_{A,B}(-k)$ there with peak at most $cN+O(E_N)$, uniformly in the set.
\item The same holds for \emph{every feasible prescription} at those shifts with $\sum_i |z_i-z_{i-1}|\le E_N$.
\end{enumerate}
If $\ce>c$, then some fixed number of equally spaced tests forces a positive linear cost for all sufficiently large $N$.
\end{theorem}

\begin{proof}
Interpolate the $d_k$ linearly on $[0,2N]$. The result is $1$-Lipschitz and symmetric about $N$. Its squared integral is the expression in square brackets on the left of \eqref{eq:costsym}. Between successive prescribed zeros the absolute value lies below a tent of height $\ell_i/2$, and on the last interval of length $r$ before $N$ it lies below the distance to $k_m$. Thus the squared integral is at most $(\sum_i\ell_i^3+4r^3)/6$. This proves \eqref{eq:pinlower}.

\emph{Cutting at the prescribed shifts.}
Write $\ell=\log(2N)$. We prove the upper bound
\[
                  P_N(S)\le\ce N+O(E_N+\sqrt m\,\ell^{3/2}) .
\]
For $m\ge N/\ell^2$ use the palindromic upper bound of \cref{th:finitewhite}. At odd $N$ round a palindrome with $N-1$ ones as in \cref{th:uniform}, if necessary exchanging the two central ones with a reflected pair of zeros. Change one central bit to one. This affects the opposite difference only at $N$. We may therefore assume $m<N/\ell^2$.

Take an even minimiser for $\ce$. Use the sampled block densities of \cref{th:blocks} before rounding, choosing $L\ge E_N$ least of the same parity as $N$ and $N'=nL\le N$ largest of that parity. Then $N-N'<2L$. We shall add identical strips of length $N-N'$ to the two ends, with half their bits one, in reflected order. Each prescribed end length greater than $N-N'$ thus requires equality of the internal end sums at the length reduced by $N-N'$.

Cut the original blocks at these lengths, measured from both ends. For odd $N$ reserve the central two sites for a single one and a single zero. They lie beyond the required end lengths, all strictly less than $N'$ in this case. The other blocks come in $R$ reflected pairs with
\[
              n-1\le R\le n+m+1 .
\]
For each pair of length $l$ and common density $p$ round $lp$ to an adjacent integer of that mean, independently across pairs. Give both blocks this count. Fill them independently conditional on the count by \cref{lem:digits}, retaining the prime assigned to the original block. For bounded lengths below the threshold use a uniform subset. All prescribed equalities hold.

The total mass differs from $N'$ by $O(\sqrt{R\ell})$ with probability tending to one, since each pair contributes a centred error bounded by two and the central adjustment costs at most one. The error is even. We can correct it in units of two by adding or removing one bit in each block of a pair with available capacity. This preserves the equalities and costs $O(\sqrt{R\ell})$ per shift. Use the first available bits from the outer ends of the two blocks. All opposite differences then remain $O(\ell)$, since only one block pair is cut and this choice contracts partial differences as shown below. It remains to bound the peak before correction.

For short shifts use the gap in \cref{th:blocks}. The two bits in distinct reflected blocks of a pair have nonnegative covariance since their conditional means agree. Within a single block use (ii) of \cref{lem:digits} and concavity of $p(1-p)$. The bounded short blocks cost $O(R)=o(N)$ in all. The sum of squared influences is $O(NL)$, so bounded differences gives deviations $o(N)$ at all short shifts simultaneously with probability tending to one.

\emph{The variance at a long shift.}
Fix $|k|\ge\alpha N'$ as in \cref{th:blocks}. Write $x=z+v$ for the word and the original unrounded vector of repeated densities. Ignore the $O(1)$ terms meeting the two reserved sites. The linear term of \eqref{eq:change} has fluctuations $O(\sqrt R\,\ell^{3/2})$ simultaneously in $k$. Indeed on each refined block the coefficient is constant on at most a bounded number of pieces, since the original blocks all have length $L$. The interval sums of $v$ are centred and $O(\ell)$, and the reflected pairs are independent.

For the quadratic term expose reflected pairs in decreasing order of their lengths. Add at each step the products of new entries of $v$ with previously exposed entries. The sum $X_i$ added has conditional mean zero. Each of the two new blocks meets at most two earlier blocks in either direction, since those are at least as long. Products internal to a pair are omitted. At most one reflected pair contributes such products at this lag, since $|k|/2$ is the average of the two distances to the centre and must lie in the convex hull of the positions in the positive block, measured from the centre. This omitted sum costs $O(\ell^2)$ by coprimality.

For each comparison of independent blocks the residue proof of \cref{lem:digits} gives absolute bound $O(\ell^2)$ and second moment $O(\ell^2)$ for the sum of the products of the two centred words. The proof uses at most $O(\ell)$ levels in either block, allowing different lengths. Replacing a rounded density by $p$ costs at most one per factor on an intersection, since that intersection is no longer than either block. Hence
\[
 |X_i|\ll\ell^2,\qquad \mathbb E X_i^2\ll\ell^2.
\]
To retain this second moment after conditioning, put $Q=\sum_i\mathbb E(X_i^2\mid\mathcal F_{i-1})$, with $\mathcal F_i$ the first $i$ exposed pairs. We have $\mathbb E Q\ll R\ell^2$. If pair $j$ occurs in $a_j$ later sums, resampling it changes $Q$ by $O(a_j\ell^4)$. Each sum uses at most eight earlier pairs and each site enters at most two products. Thus $\sum a_j\le8R$ and $\max a_j\le4L$. Bounded differences gives
\[
  \Pr(Q>C R\ell^2)\le \exp\big(-c_0 R/(L\ell^4)\big)
\]
for suitable $C,c_0>0$. Since $R\gg N/L$, this is smaller than any fixed inverse power of $N$ for large $N$.

Stop before the first step whose conditional variance would take the sum above $CR\ell^2$. The martingale estimate in the proof of \cref{th:varblocks} gives a simultaneous bound $O(\sqrt R\,\ell^{3/2}+\ell^3)$ for the stopped sums by a union bound over shifts. With probability tending to one no shift stops. Adding the mass correction and the end strips proves \eqref{eq:pinupper}, since $\sqrt n\,\ell^{3/2}=O(E_N)$.

\emph{Changing the prescribed values.}
For a balanced word set
\[
       V=\sum_{i=1}^m\big|(d_{k_i}-d_{k_{i-1}})-(z_i-z_{i-1})\big| .
\]
We can realise the prescription by changing at most $2V+2$ bits. Indeed, for each $i$ take the two reflected strips of indices $k_{i-1}+1,\ldots,k_i$ counted from either end. Their right count minus their left count must equal $a_i=z_i-z_{i-1}$. Since $|a_i|\le\ell_i$, one can achieve the difference by flipping one bit per unit of error. This costs $V$ changes and leaves a mass error of at most $V$.

Holding the difference fixed, the possible totals in the two strips are
$|a_i|,|a_i|+2,\ldots,2\ell_i-|a_i|$. Each step costs two flips, one on each side. The central $2r$ positions are free. To restore the total, move the strip totals and the central total towards the required mass. Feasibility guarantees enough capacity. If an odd correction remains when the centre has reached its limit, move the centre back by one and take another step of two in the strips. This costs at most two extra flips. With an empty centre feasibility already gives the required parity. Each flip changes any count by at most two.

The repairs can keep the differences small at all the other shifts. Suppose initially $\max|d_k|\le b$. In each strip pair the changes in the first stage have one sign in the difference, so every partial change lies between zero and the full change. The original partial differences have modulus at most $2b$. Thus the new partial differences lie between $\min(0,a_i)-4b$ and $\max(0,a_i)+4b$. For the subsequent changes of two bits take the first available bit from the outside on each side. Deleting $q$ ones on each side replaces each prefix count $u$ by $(u-q)_+$, and adding $q$ ones replaces it by $\min(u+q,l)$ for prefix length $l$. Both operations bring each partial difference towards zero. In the free centre split any necessary changes as evenly as possible between its halves, again taking the first available bits. The two numbers of changes differ by at most $2b+1$, since the initial capacities differ by at most $2b$. Hence after repair
\[
                    \max_k|d_k|\le\max_{0\le i\le m}|z_i|+4b+1 .
\]
Starting with the imposed zeros proves the extension of \eqref{eq:pinupper}. Starting instead with the bounded differences from \cref{th:blocks} at an even minimiser for $\ce$ proves \eqref{eq:pinupper2}, since $V\le 2m\max|d_k|+\sum_i|a_i|$. For the range of $m$ in (ii) the added term $\sqrt m\,\ell^{3/2}$ is at most $E_N$. Thus (i) implies (iii), which implies (ii). For the converse take $k_i=\lfloor iN/(m+1)\rfloor$ with $m=\lfloor N^{2/3}/\log(2N)\rfloor$. The error in \eqref{eq:pinlower} is $O(N/(m+1)^{2/3})$, so (ii) implies $\ce=c$. If $\ce>c$ take $m$ fixed and large enough that the same error is less than $(\ce-c)N/2$ for all large $N$. Use \cref{thm:partition} to compare with the unrestricted minimum.
\end{proof}

For $m$ equally spaced tests rounded down to the nearest integer, balance $N/(m+1)^{2/3}$ against $\sqrt m\,\log^{3/2}(2N)$ by taking $m\asymp N^{6/7}\log^{-9/7}(2N)$. Then
\[
             P_N(S)=\ce N+O(N^{3/7}\log^{6/7}(2N)).
\]
If we also require $|d_k|\le C\log(2N)$ at all shifts for a sufficiently large absolute $C$, the minimum with the prescribed zeros is
\[
             \ce N+O(E_N+\sqrt m\,\log^{3/2}(2N))
\]
by the simultaneous assertion and \eqref{eq:allb}. With only the prescribed zeros we have $P_N(S)/N\to\ce$ whenever $m=o(N)$ and the largest spacing, including the final gap, is $o(N)$. For fixed relative positions one can identify the coefficient without a mesh condition. Take $T=\{t_1,\ldots,t_m\}$ with $0<t_1<\cdots<t_m<1$, and let $c_T$ be the minimum peak subject to equal masses on the two end intervals of length $t_i$ for each $i$. Then
\[
          P_N(\{\lfloor Nt_i\rfloor:1\le i\le m\})=Nc_T+O_T(E_N).
\]
Indeed a minimiser exists by weak compactness and has peak at most $\ce$, hence the gap at zero. Its rounding by \cref{th:blocks} has $V=O_T(E_N)$ by the prefix bound. Conversely the indicator of a word satisfying the grid conditions has end mass differences at most $1/N$ at the specified lengths. On each pair of strips the two masses therefore differ by at most $2/N$. Move half their difference from the fuller side to the other, preserving the cap and total. The resulting change has $L^1$ norm at most $2m/N$, giving the lower bound.

\paragraph{Variation and prescribed equalities.}
The variance estimate also improves the logarithm in \cref{th:varblocks} for $4/3<p<2$. In fact let $\lambda_p=2$ for $1\le p\le4/3$ and $\lambda_p=3/2$ for $4/3<p<2$. For every source in that theorem the peak and prefix errors can be taken of order
\[
                    N^{p/(4+p)}\ell^{4\lambda_p/(4+p)} .
\]
If the source is even, we can further impose $m$ prescribed equalities as above by adding $O_h(\sqrt m\,\ell^{\lambda_p})$ to both errors. In particular a bounded variation minimiser in the even class gives peak at most $\ce N+O_h(N^{1/5}\ell^{8/5}+\sqrt m\,\ell^2)$.

To see this, take $n\asymp(N/\ell^{\lambda_p})^{2p/(4+p)}$ in place of the number parameter in \cref{th:varblocks}. In the even case use both the cuts there and their reflections before averaging, subdivide at the requested lengths and reserve the central pair at odd $N$. For $m<N/\ell^2$ we have $R\asymp_h n+m$ blocks up to a factor of two, of lengths at most $2N/n$. Pairing the random choices of counts on reflected blocks at most doubles the influences for the mass, prefixes and linear terms. The variation estimate for the coefficients in summation by parts is unchanged by the additional subdivisions. Short shifts still have total squared influence $O(N^2/n)$ and the bounded short blocks cost $O_h(R)$. For $\lambda_p=2$ use the conditional second moment of \cref{th:varblocks} on each of the at most eight comparisons, omitting the single internal comparison as above. For $\lambda_p=3/2$ use the estimate for $Q$, since $R/(2N/n)\gg n^2/N$ grows as a positive power up to logarithms when $p>4/3$. The same argument without pairing handles an arbitrary source with $m=0$. Thus the combined error is $O_h(Nn^{-2/p}+\sqrt R\,\ell^{\lambda_p})$. For $m\ge N/\ell^2$ round the reflected pairs of the sampled even source directly as in \cref{th:finitewhite}, including the prefixes in the union bound and using the central correction at odd $N$. Both errors are then $O_h(\sqrt{N\ell})$.

\section{Global tests for the two minima}\label{sec:global}

\subsection{A probability for a family of variations}
For $\X=\cH$ or $\cHe$ write $c_\X=\min_\X\Om$. Fix $h\in\X$ and put $M=\Om(h)$, $D=M-C_h$. Recall that
\[
 C_{h+v}=C_h+L_v-A_v .
\]
On $I_y=I\cap(I-y)$ put $S_y v(t)=v(t)+v(t+y)$ and $R_y v(t)=v(t)-v(t+y)$, extending each by zero. A field $s$ will mean a continuous function from $[-2,2]$ into real $L^2(I)$ with $s_y$ supported on $I_y$. In particular $Sv$ is a field. Write $\nu$ for a probability on $[-2,2]$ and put
\[
 H_s(g,y)=C_g(y)+\tfrac14\|S_y g-s_y\|_2^2,\qquad
 V_\X(s)=\max_\nu\min_{g\in\X}\int H_s(g,y)\dd\nu(y).
\]
The coefficient $1/4$ makes the sum of the two values of $g$ disappear from the quadratic term. This allows the probability to be chosen before the competitor.

\begin{theorem}\label{th:field}
We have $V_\X(s)=\min_{g\in\X}\max_y H_s(g,y)$ and
\[
                 c_\X=\inf_z V_\X(Sz)
\]
where $z$ ranges over rational step functions on equal cells. The equality $M=c_\X$ holds if and only if for every field $b$ there is one $\nu$ such that, simultaneously for all $h+v\in\X$,
\begin{equation}\label{eq:field}
 \int\big(D(y)+\tfrac12\langle S_yv,b_y\rangle-L_v(y)\big)\dd\nu(y)
 \ \le\ \tfrac14\int\big(\|b_y\|_2^2+\|R_yv\|_2^2\big)\dd\nu(y).
\end{equation}
It suffices to test $b=S(z-h)$ with the same rational $z$. For an even minimiser in $\cHe$, use $\X=\cH$ in \eqref{eq:field}. The supremum over $b$ of the least possible maximal violation, minimising over $\nu$ and maximising over $v$, equals $\ce-c$.
\end{theorem}
\begin{proof}
Pointwise on $I_y$,
\[
 p(1-q)+(p+q-s)^2/4=(p-q)^2/4+p-s(p+q)/2+s^2/4.
\]
Hence $H_s$ is convex and weakly lower semicontinuous in $g$, and continuous in $y$ for fixed $g$. The set $\X$ is weakly compact in $L^2$. At any level strictly below the minimum of the maximum, finitely many shifts suffice to exceed the level at every $g$. The vectors of values at these shifts, enlarged by the positive orthant, form a closed convex set by compactness and convexity. Separating the constant vector at the proposed level gives nonnegative weights, which we normalise to have sum one. Pass to a weak limit of these probabilities as the levels increase, testing each fixed $g$. This proves the minimax identity. It also proves the same identity for continuous affine averages over a compact convex set of probabilities, by using finitely many averages in place of shifts.

The penalty for $s=Sz$ is at most $\|g-z\|_2^2$. Approximate a minimiser to obtain the infimum. The integrand on the right of \eqref{eq:field} minus that on the left equals $H_{Sh+b}(h+v,y)-M$. The minimax identity gives the equivalence and the formula for the gap.
\end{proof}

\begin{corollary}\label[corollary]{cor:field}
Suppose an even $h$ attains $c$. Let $U$ be the $L^2$ closure of the odd directions in \cref{prop:second}. For each field $b$ a single stationary probability on $K(h)$ satisfies, for every $w\in U$,
\[
 \left|\int\langle S_yw,b_y\rangle\dd\nu\right|^2
       \le \int\|R_yw\|_2^2\dd\nu\int\|b_y\|_2^2\dd\nu .
\]
In particular, given $u\in U$ one symmetric stationary probability satisfies
\[
 \int\left(A_u(y)+2\int u(t)w(t+y)\dd t\right)\dd\nu(y)
           \le \tfrac14\int\|R_yw\|_2^2\dd\nu(y)\qquad(w\in U).
\]
\end{corollary}
\begin{proof}
Use $\epsilon b$ and take a weak limit of the probabilities as $\epsilon\downarrow0$. At $v=0$ the average deficit is $O(\epsilon^2)$, so the limit is supported on $K(h)$. Testing a fixed feasible displacement multiplied by $t\downarrow0$ after passage to the limit gives stationarity. For a direction $w$ before closure, $L_w$ vanishes near $K(h)$, so its integral against the approximating probabilities is $O_w(\epsilon^2)$. Put $v=\epsilon t w$ for arbitrary fixed real $t$, discard the nonnegative deficit and divide by $\epsilon^2$. The limiting quadratic in $t$ has nonpositive discriminant. For the second assertion use $b=Su$ and take $t w=u+w$ in the limiting inequality. Reflection preserves the resulting integrals since both functions are odd. Continuity gives both assertions on the closure, approximating $u$ by directions and taking a weak limit if necessary.
\end{proof}

\subsection{Finite tests and the error in the sharp value}
\begin{theorem}\label{th:linear}
For positive integers $n,l$, take for $z$ all functions on $n$ equal cells with heights in $\{0,1/l,\ldots,1\}$, restricting to even ones in the even problem. In the minimisation of $\max_y H_{Sz}(g,y)$ use cell heights for $g$ and grid shifts. Replace each $(p-q)^2/4$ in the preceding proof by
\[
             \max_{|d|\le1,\ ld\in\Z}\{d(p-q)/2-d^2/4\}.
\]
Let $P_\X(n,l)$ be the least of the resulting rational linear programme values over $z$. Then
\[
 P_\X(n,l)-\frac{0.822862761658}{n}-\frac1{2l^2}
          < c_\X \le P_\X(n,l)+\frac1{8l^2}.
\]
In particular $\ce>c$ if and only if for some $n,l$ the difference $P_{\cHe}-P_{\cH}$ exceeds $0.822862761658/n+5/(8l^2)$.
\end{theorem}
\begin{proof}
At grid shifts cell averaging decreases $H_{Sz}$ by Jensen's inequality. For cell functions the lengths of each of the overlaps of two cells are affine between successive shifts of the grid. Thus the cell calculation before the tangent approximation gives $V_\X(Sz)$. The tangent loss is at most $1/(16l^2)$ pointwise, hence at most $1/(8l^2)$ after integration. Each maximum of affine functions is imposed by linear inequalities on an auxiliary variable. Rounding the cell optimum of the original problem to the nearest permitted centre costs at most $1/(2l^2)$ in squared norm. Apply \cref{thm:rate} and let $n,l$ increase for the converse.
\end{proof}

The next approximation uses weak neighbourhoods. Put $D_v(t)=\int_{-\infty}^t v$ for $v$ of integral zero supported in $I$, and $\rho(g,z)=\|D_{g-z}\|_2$. On $\X$ this metric induces the weak topology by equicontinuity of the primitives and compactness. On the circle of length four write $\xi_j=\pi j/2$ and $\widehat v_j=\int v(t)e^{-i\xi_j t}\dd t$. For $R\ge1$ take the compact convex set $\mathcal P_R$ of probabilities with
\[
                 \xi_j^2\int\cos(\xi_j y)\dd\nu(y)\le R\qquad(j\ge1).
\]
Define
\[
 W_R(z)=\max_{\nu\in\mathcal P_R}\min_{g\in\X}
               \left(\int C_g\dd\nu+R\rho(g,z)^2\right).
\]

\begin{theorem}\label{th:primitive}
For $z,g\in\X$ one has $\Om(g)\ge W_R(z)-R\rho(g,z)^2$. Let $B_\X(R,N)$ be the least $W_R(z)$ over balanced binary $z\in\X$ on $2N$ equal cells, with $N$ even. Then
\[
              B_\X(R,N)-\frac{R}{2N^2}\le c_\X
                    \le B_\X(R,N)+\frac1{2\sqrt R}.
\]
For $R\ge10^6$ the upper error improves to $(1-c^3)/(3\sqrt R)<0.314936/\sqrt R$ in the unrestricted case and $0.100002/\sqrt R$ in the even case.
Consequently $b<c_\X$ if and only if finitely many balls $R\rho(g,z)^2<W_R(z)-b$ of this kind cover $\X$. Also $\ce>c$ if and only if $B_{\cHe}-B_{\cH}>R/(2N^2)+1/(2\sqrt R)$ for some $R,N$.
\end{theorem}
\begin{proof}
Parseval gives
\[
 \int A_v\dd\nu=\tfrac12\sum_{j\ge1}|\widehat v_j|^2
                       \int\cos(\xi_jy)\dd\nu(y)\le R\|D_v\|_2^2,
\]
since $\widehat v_j=i\xi_j\widehat{D_v}_j$. On $[-2,2]$ the circular correlation agrees with the linear one. The quadratic part of the penalised average is therefore nonnegative on differences. The expression is continuous in the norm topology and convex, so the minimax argument of \cref{th:field} applies. The pointwise lower bound follows by evaluation at $g$.

Round the cumulative masses in units of $1/N$ at each grid point to the nearest integer, using a consistent convention at ties. Consecutive differences are binary. In the even case start at zero, round outwards and reflect. The last count on each half is $N/2$. The error in the primitive is monotone within each cell and never exceeds $1/(2N)$ in modulus. This proves the lower estimate.

Choose an optimal centre and a minimising $g$ after interchanging the extrema. Let $U_a$ be uniform on $[-a,a]$, $a=1/\sqrt R$. Every circular translate of $U_a*U_a$ lies in $\mathcal P_R$ by the sinc formula. On the line the cross-correlation of $p=g*U_a$ and $q=(J-g)*U_a$ is bounded by $B_\X$ since its periodisation is and it is nonnegative. On $I$ the vacancy $r=1-p-q$ has integral $a/2$ by direct integration. Discard the tails and add $\theta r$ to $p$ and $(1-\theta)r$ to $q$, choosing $\theta$ to restore mass one to each. The two additions cost at most their combined mass in the correlation since all functions stay between zero and one. Symmetry is preserved when required. This proves the first upper estimate.

For the smaller errors, the same minimising $g$ satisfies \eqref{eq:testprob} with $M=B_\X(R,N)$ since we can discard the nonnegative penalty. Apply \eqref{eq:trimmed} with $a=1/\sqrt R$, using $u=0$ in the even case. In particular the test for $\ce>c$ can use the smaller unrestricted upper error at these $R$. Let $R\to\infty$ with $N\ge R$ and use the same rounding on every $g$ for the covering assertion. A finite strict cover excludes a minimiser at level $b$ or below.
\end{proof}

\begin{theorem}\label{th:balls}
Let $z$ be the even $1712$-cell source in \cref{tab:even}, or its complement. For every $g\in\cH$ each row gives
\[
           \Om(g)>\alpha-\min\{R\rho(g,z)^2,\ \beta\|g-z\|_1^2\}.
\]
The last two columns are lower bounds, respectively, for $\rho(g,z)$ and $\|g-z\|_1$ at any minimiser for $c$.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$\alpha$&$R$&$\beta$&$\rho$&$L^1$\\\midrule
$0.380863696745$&213&$0.577250001$&$0.00020395$&$0.00391780$\\
$0.380868614499$&1001&$0.629200001$&$0.00011731$&$0.00467950$\\
$0.380868170687$&1001&$0.575000001$&$0.00011541$&$0.00481560$\\
$0.380861639490$&181&$0.568828945$&$0.00019380$&$0.00345830$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
Put $m=856$ and $n=2m$. Give the two shifts $\pm k/m$ equal shares of weight $w_k$ and spread each atom by the triangular probability density $m(1-m|t|)_+$. For this symmetric probability $\nu$ put $G=-2(z-J/2)*\nu$. Writing $v=g-z$, for any real $r$ we have
\[
 \Om(g)+\int A_v\dd\nu\ \ge\
 \int C_z\dd\nu-\int_I\max\{z(G-r),(z-1)(G-r)\}.
\]
Indeed $\int v=0$ and $-z\le v\le1-z$. The density is at most $m\max w_k/2$. The two parts of $v$ each have mass $\|v\|_1/2$, so keeping products of equal signs gives $\int A_v\dd\nu\le m\max w_k\,\|v\|_1^2/4$. For the other bound use \cref{th:primitive}, since
\[
 \xi_j^2\int\cos(\xi_j y)\dd\nu(y)=
     2m^2(1-\cos(\pi j/n))\sum_k w_k\cos(\pi jk/n).
\]
By symmetry and periodicity $0\le j\le n$ suffices.

The first two entries of each row of \texttt{neighbourhoods.json} are $10^{13}r$ and the integer weights before normalisation. Linear interpolation gives the average of $C_z$ at each knot and its neighbours with weights $(1,4,1)/6$. If the unspread potential has cell values $G_i$, integrating the tent gives the quadratic Bernstein coefficients $(G_{i-1}+G_i)/2,G_i,(G_i+G_{i+1})/2$ on cell $i$. Convexity bounds the cell mean of the maximum by its average at these three coefficients. The program \texttt{check\_neighbourhoods.py} uses rational arithmetic with cosine errors below $10^{-14}$ from real balls. It checks both costs and compares the bounds with \eqref{eq:num}. Complementation preserves both distances when applied to both functions.
\end{proof}

\subsection{Where the two signs attain the maximum}
For an open interval $B$ put $d_B(h)=\Om(h)-\sup_{y\in B} C_h(y)$. Here a stationary probability is supported on $K(h)$ and integrates $L_{k-h}$ to a nonnegative number for every admissible $k$ in the class being tested. Such probabilities exist at a minimum by separation, or by the proof of \cref{cor:field} with $b=0$.

\begin{theorem}\label{th:bands}
Every stationary probability at a minimiser for $c$ satisfies $\nu(B)>\delta/\beta$ in each of the first four rows below. A sign denotes two separate assertions. The last row holds at any even source of peak at most $0.380857$ with a probability stationary for even variations.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
$B$&$q$&$\delta$&$\beta$\\\midrule
$\pm(0,1.08)$&$0.43$&$0.00939$&$0.122464$\\
$\pm(0.10,1.065)$&$0.38$&$0.00265$&$0.108224$\\
$\pm(0.12,1.08)$&$0.40$&$0.00165$&$0.113920$\\
$(-0.45,0.45)$&0&$0.00330$&$0.2165$\\
$(-0.42,0.42)$&0&$0.00142$&$0.1401$\\
\bottomrule
\end{tabular}
\end{center}
For the first four rows, as $e=\Om(h)-c\downarrow0$ through positive values,
\[
                 \limsup\frac{d_B(h)}e\le\frac{\beta}{\delta}.
\]
In a balanced word of peak $cN+D$, each such interval contains a normalised shift with count at least $cN-O(D+1)$ for all large $N$.
\end{theorem}
\begin{proof}
Orient $h=J/2+f+u$ as in \cref{thm:location}, with $f$ even and $u$ odd. Complementation reverses the shifts. For $M\le0.380857$ and $|y|\ge1.22$, the central mass calculation of \paperref{Fractional-sets}{Fractional sets and stationary measures, Lemma 2.7} bounds $C_h(y)$ by $0.5-0.15582+0.0348=0.37898$. It uses only the cosine intervals and the odd primitive estimate. This leaves a uniform gap.

Take $k=J/2+g+w$ with $w(t)=qt/2$ on $I$, where $g$ is even, of mass zero and $|g(t)|\le(1-q|t|)/2$. Put $v=k-h$, $P(s)=\int_s^1u$ and
\[
             T_g(x)=\int f(t)g(t+x)\dd t+M-(2-x)/4.
\]
For $0\le x\le1.24$ and $\sigma=\pm1$, expansion and integration by parts give
\begin{equation}\label{eq:twosigns}
 D(\sigma x)-\tfrac12L_v(\sigma x)
 =T_g(x)+\frac{\sigma q x(2-x)}8+
    \frac{\sigma-q}{2}P(1-x)+\frac q2\int_{-1}^{1-x}P(t)\dd t.
\end{equation}
Indeed the mixed odd product is $\frac q2\int_{-1}^{1-x}u(t)(t+x)\dd t$. Its boundary term is $-qP(1-x)/2$. The primitive $P$ is even and $|\int_I P|=|\int_I th(t)\dd t|<0.00282$. Put $d(x)=0.0204$ for $x\le0.7$ and $0.0348$ otherwise. Then $|P(1-x)|\le d(x)$, and the absolute value of the last integral is bounded by
\[
 E(x)=\begin{cases}
 0.00282+0.0204x+0.0144(x-0.7)_+,&x\le0.96,\\
 0.0204(2-x)+0.0144(1.3-x),&x>0.96 .
 \end{cases}
\]
The first estimate subtracts the omitted interval from the full integral, and the second integrates over the retained interval.

For each of the first three rows write $(l,r)$ for the positive interval. We use the lower bound
\[
 T_g(x)+j q x(2-x)/8-(1-jq)d(x)/2-q E(x)/2 .
\]
It exceeds $\delta$ for $j=1$ on $[l,r]$ and for $j=-1$ on $[r,1.24]$ and on $[0,l]$ when $l>0$. The positive sign always gives the larger lower bound. On $[l,r]$ the difference is at most $q(1/4+0.0348)=\beta$. At zero the two shifts coincide. Thus for $B=(-r,-l)$,
\begin{equation}\label{eq:bandmargin}
             D(y)-L_v(y)/2>\delta-\beta\one_B(y)\qquad (|y|\le1.24).
\end{equation}
Reflection proves the other sign. For row four the bounds for $T_g$ on $[0.45,0.69]$, $[0.69,1.24]$ and $[0,1.24]$ are respectively $0.01353$, $0.02626$ and $-0.20295$. Subtract $d(x)/2$, using the global bound only below $0.45$. For row five $P=0$ and the bounds are $0.00142$ on $[0.42,1.24]$ and $-0.13855$ on the whole interval.

Here are details of the strict comparisons. The file \texttt{contact\_weights.json} gives the values of $g$ on the $1/40$ mesh of $[0,1]$ in millionths, with linear interpolation, and a constant and ten cosine coefficients at each shift node. As in \paperref{Symmetry-and-contacts}{Symmetry breaking and contact intervals, Theorem 3.11}, approximate $g(t+x)+g(t-x)$ by that cosine polynomial on $[0,1]$. Bound its integral against $f$ from below by \cref{thm:location}, subtracting half the $L^1$ residual. The rational calculation in \texttt{check\_contacts.py} uses \texttt{check\_saturation.py} for this step. Between shift nodes a distance $\Delta$ apart subtract $\Var(g')\Delta^2/16$ for the cross integral and, when $j=-1$, $q\Delta^2/32$ for the quadratic. The other terms are affine on each piece. Both bounds are tested at common endpoints. Integrating \eqref{eq:bandmargin} now proves the mass assertions.

For the near-minimum result take $t=(1+\eta)e/(2\delta)$, $\eta>0$ fixed. A maximising shift $y$ of $h+tv$ has $|y|<1.22$ for small $e$ by the uniform gap. Since $|A_v|\le2$,
\[
 c\le M-(1-2t)D(y)-2t\delta+2t\beta\one_B(y)+2t^2 .
\]
This forces $y\in B$. Divide the resulting bound for $D(y)$ by $e$ and let $\eta\downarrow0$. The assertion for words is the first rank of \cref{cor:many}, whose proof uses only \eqref{eq:bandmargin} from this theorem.
\end{proof}

\begin{corollary}\label[corollary]{cor:central}
Suppose an even minimiser for $c$ is fractional almost everywhere for $|t|<0.277$. Its first and last positive contacts $m,b$ satisfy
\[
                     b>0.72332+0.15876m .
\]
\end{corollary}
\begin{proof}
For $b\ge1$ this follows from $m<0.42$. Otherwise put $p=\min(0.277,1-b)$. By \paperref{Symmetry-and-contacts}{Symmetry breaking and contact intervals, Theorem 3.6}, a symmetric stationary probability has first positive support point at least $1.518p+0.241m$. By the last row of \cref{th:bands} that point is below $0.42$. This forces $p=1-b$ and gives the result.
\end{proof}

\begin{corollary}\label[corollary]{cor:tails}
For every minimiser for $c$ some $0\le t<0.88$ satisfies
\[
                    \int_t^1 h(s)\dd s=\int_{-1}^{-t}h(s)\dd s .
\]
If $h(s)-h(-s)$ has one sign on $(0,1)$, the two tails agree under reflection almost everywhere. For $e=\Om(h)-c\downarrow0$ the infimum of the absolute difference over such $t$ is at most $(0.113920/0.00165+o(1))e$. For every $1\le j=o(N)$ one can impose $d_k=0$ on a run of $j$ consecutive shifts in $(0.12N,N)$ with peak $cN+O(N^{1/3}\log(2N)+j)$. In particular the run can have length $\lceil E_N\rceil$ at the error in \cref{thm:partition}.
\end{corollary}
\begin{proof}
The third row of \cref{th:bands} gives opposite contacts of possibly unequal magnitudes. By \eqref{eq:signed} the tail differences at $t=|1-|y||$ have opposite weak signs. The intermediate value theorem gives the equality. For near minima one has the same one-sided bounds up to the two deficits, by taking shifts approaching the suprema.

For a minimiser choose $k$ within one of $N(1-t)$, moving it down if necessary so that $k+j-1<N$. Then $k>0.12N$ for large $N$ if $1\le j=o(N)$, and $|k-N(1-t)|\le j+1$. Round by \cref{th:blocks}. The end counts at $k$ differ by $O(E_N+j)$ by the prefix estimate. At each further step their difference changes by at most one. Thus $V=O(E_N+j)$ for the zero prescription on $k,\ldots,k+j-1$, and the repair in \cref{th:pinned} proves the claim.
\end{proof}

\subsection{Lower bounds from finitely many projections}
Define $B(g,k)=(C_{g,k}+C_{k,g})/2$ with the mixed profiles of \cref{th:uniform}. For a trigonometric polynomial probability density $W$ on the circle of length four put
\[
 \begin{split}
 Q_W(v)&=\int A_v(y)W(y)\dd y
   =\tfrac12\sum_{j\ge1}|\widehat v_j|^2\int W(y)\cos(\xi_j y)\dd y,\\
 L_W(z)&=\min_{k\in\X}\int (2B(z,k)-C_z)W .
 \end{split}
\]
Here $v$ has integral zero, and $Q_W^+$ denotes the positive spectral part of the finite rank form on the real space of such functions in $L^2(I)$, restricted to even functions when $\X=\cHe$. The spectral part is taken after restriction to $I$.

\begin{theorem}\label{th:poly}
The strict bound $b<c_\X$ holds if and only if $\X$ has a finite cover by sets of the following two kinds, with $z,k\in\X$ and $W$ as above.
\begin{equation}\label{eq:cover}
 Q_W^+(g-z)<L_W(z)-b,\qquad
             \max_y B(g,k)(y)<\int C_g W .
\end{equation}
Rational step functions and rational coefficients of $W$ suffice.
\end{theorem}
\begin{proof}
Expansion gives $\Om(g)\ge L_W(z)-Q_W(g-z)$. The second test gives strict descent towards $k$ since
\[
 C_{(1-t)g+tk}=(1-t)^2C_g+2t(1-t)B(g,k)+t^2 C_k .
\]
Thus a minimiser belongs only to a set of the first kind, which proves sufficiency.

Suppose $b<c_\X$. If some $k$ has $\max B(g,k)<\Om(g)$, take a translated Fej\'er kernel concentrating at a maximum of $C_g$. Otherwise the minimax argument of \cref{th:field} gives a probability $\nu$ with $\int B(g,k)\dd\nu\ge\Om(g)$ for all $k$. Equality holds for $k=g$, so $\int C_g\dd\nu=\Om(g)$. Convolving $\nu$ with Fej\'er kernels gives $W$ with $L_W(g)\to\Om(g)$, since the profiles $B(g,k)$ are equicontinuous in the shift by translation continuity of $g,J-g$ in $L^1$. This gives a set of the first kind centred at $g$.

All strict inequalities persist on approximating the fixed sources in $L^2$ by balanced rational step functions. For the first inequality use $Q_W^+(v)\le\|Q_W\|\|v\|_2^2$ for the change of centre near $g$. Mixing $W$ with a little uniform density permits rational approximation preserving positivity and integral. Both sets are weakly open. For the second, $\int C_g W$ depends on finitely many moments and the translates in the mixed test form a compact family in $L^2$ for fixed $k$. Weak compactness gives a finite subcover. For step $k$ the translation bound is linear in the displacement, with a constant from the variation of $k$ and $J-k$, so strict tests of the second kind can also use a sufficiently fine finite mesh.
\end{proof}

\begin{theorem}\label{th:projection}
Let $z$ be as in \cref{th:balls}. There are orthogonal projections $P_{\rm e},P_{\rm o}$ of rank $27$ each, on the even mean-zero and odd subspaces respectively, such that for every $g\in\cH$ with odd part $u$,
\begin{align}
 \Om(g)>{}&0.38085613139-2\cdot10^{-10}-0.06546\|P_{\rm e}(g-z)\|_2^2 \notag\\
 &\hspace{12mm}-\min\{0.39117\|P_{\rm o}g\|_2^2,\ 460\|D_u\|_2^2\}.\label{eq:projection}
\end{align}
Extend the projections by zero on the orthogonal complements. Every even $g$ with $\|P_{\rm e}(g-z)\|_2\le0.0044476$ has larger peak than the asymmetric source in \cref{thm:bound}, regardless of its remaining coordinates. For each choice of $z$, every minimiser for $c$ satisfies $|\widehat g_j-\widehat z_j|>0.001275$ for some $1\le j\le108$ in a fixed set of $54$ indices.

For balanced words with peak $cN+o(N)$ whose indicator sources satisfy $\|P_{\rm e}(g-z)\|_2\le0.004$, one has
\[
                 \liminf_{N\to\infty} N^{-3}\sum_{k=1}^{2N-1}d_k^2
                         >2.15\cdot10^{-9}.
\]
\end{theorem}
\begin{proof}
Use the source before complementation. The file \texttt{lagpolynomial.json} gives $r,a_1,\ldots,a_{154}$ in units of $10^{-13}$. Put
\[
 W(y)=\tfrac14+\tfrac12\sum_j a_j\cos(\xi_j y),\quad
 Z_j=\widehat z_j,\qquad
 G(t)=-\sum_j a_j(Z_j-\sin(\xi_j)/\xi_j)\cos(\xi_j t).
\]
We verify $W>0$. The term linear in $g$ in the tangent expression for $L_W(z)$ is $\int_I g G$. Subtracting $r$ from $G$ and using the cap gives
\begin{equation}\label{eq:polyval}
 \Om(g)+Q_W(g-z)\ \ge\
 \tfrac14+\tfrac12\sum_j a_j Z_j^2+r+2\int_0^1\min(G-r,0)
 >0.38085613139 .
\end{equation}
There are $54$ positive $a_j$, all at indices at most $108$, with sum below $1.59273$. Thus if the stated Fourier differences were all at most $0.001275$, then $Q_W(g-z)\le 1.59273(0.001275)^2/2$. This contradicts \eqref{eq:num} at a minimum.

Take the spectral projections of $Q_W$ for eigenvalues above $10^{-10}$ on the two subspaces. Their ranks are both $27$ and the upper bounds on the eigenvalues are $0.06546$ and $0.39117$. Since $\|g-z\|_2^2\le2$ and $\max_j\xi_j^2 a_j<460$, Parseval gives \eqref{eq:projection}. The same proof applies by complementation. For the count estimate use $\|D_u\|_2^2=\frac14\int_0^2|C_g(x)-C_g(-x)|^2\dd x$ from \cref{th:finitewhite}. Trapezoids bound this from above by $\sum d_k^2/(4N^3)$. Use the primitive term in \eqref{eq:projection}, retaining the error $2\cdot10^{-10}$, and substitute \eqref{eq:num}.

\paragraph{Verification of the polynomial and the ranks.}
The program \texttt{check\_projection.py} uses $160$-bit real balls and integer arithmetic. Sample $2W$ at spacing $2/N_0$, $N_0=65536$, rounding the cosines with error below $10^{-15}$. On each middle interval of four consecutive nodes use the cubic interpolant. In unit coordinates $0\le x\le1$ it equals the chord minus $x(1-x)/2$ times a convex combination of the two adjacent second differences, with weights $(2-x)/3,(1+x)/3$. Using the larger difference gives a quadratic lower bound whose minimum exceeds $10^{-9}$. This absorbs the sample errors and the interpolation remainder bounded by $4(154\pi/N_0)^4\,9/(16\cdot24)$ since $\sum|a_j|<4$. For the integral in \eqref{eq:polyval} we have $\|G''\|_\infty<320$. Taking the minimum with zero preserves the lower chord estimate with the same quadratic error. The loss in twice the trapezoidal integral is at most $320/N_0^2$ in addition to rounding.

For nonzero $a_j$ take the Gram matrix $H$ on $I$ of the sines in the odd case and the cosines with their means removed in the even case. The number of eigenvalues above $s>0$ is the negative index of
\[
                      \operatorname{diag}(2s/a_j)-H
\]
minus the number of negative $a_j$. This follows by taking the two Schur complements of the block matrix with diagonal blocks $s\,\mathrm{Id}$ and $\operatorname{diag}(2/a_j)$ and off-diagonal block the synthesis map for the listed functions. One may restrict to their span. For each of the four thresholds a numerical change of basis gives a congruence whose distance from a diagonal sign matrix in maximum absolute row sum is verified below $1/2$. This proves invertibility of the change of basis and fixes the index.
\end{proof}

\begin{theorem}\label{th:larger}
For each row below there are orthogonal projections of ranks $r_{\rm e}$ and $r_{\rm o}$ such that, with the notation of \cref{th:projection},
\[
 \Om(g)>\alpha-2\cdot10^{-10}
   -a\|P_{\rm e}(g-z)\|_2^2
   -\min\{b\|P_{\rm o}g\|_2^2,R\|D_u\|_2^2\}.
\]
In particular every even function attaining $c$ satisfies $\|P_{\rm e}(g-z)\|_2>d$ for both choices of $z$ in each row.
\begin{center}\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
Degree&$r_{\rm e}$&$r_{\rm o}$&$\alpha$&$a$&$b$&$R$&$d$\\\midrule
254&35&35&0.380860345&0.07021&0.39104&619&0.00885\\
328&54&54&0.380864398&0.04384&0.39060&1040&0.01476\\
376&64&65&0.380865875&0.04397&0.39036&1040&0.01584\\
\bottomrule
\end{tabular}
\end{center}
For every minimiser for $c$ at least one Fourier difference $|\widehat g_j-\widehat z_j|$ in each of the three sets of positive coefficients exceeds $0.00253$, $0.00327$, $0.00340$, respectively. For words as in \cref{th:projection} with the corresponding even projection bounded by $0.004$ in norm, the lower bounds on $\liminf N^{-3}\sum_k d_k^2$ are $2.83\cdot10^{-8}$, $3.40\cdot10^{-8}$ and $3.97\cdot10^{-8}$.
\end{theorem}
\begin{proof}
Apply \eqref{eq:polyval} with the three rows of \texttt{projections.json}. The right side exceeds the corresponding $\alpha$. The positive coefficients number $69,103,123$ and sum to less than $1.708,1.787,1.908$, respectively. The program \texttt{check\_projections.py} uses the preceding proof with $N_0=131072$, $\sum|a_j|<5$ and $\|G''\|_\infty<550$. It checks the four indices in each row at $10^{-10}$ and the stated upper thresholds. The count estimate follows by subtracting $2\cdot10^{-10}+a(0.004)^2+\UPPER$ from $\alpha$ and multiplying by $4/R$.
\end{proof}

\subsection{Three linear measurements of the even part}
There is a different way to use a polynomial weight. Instead of centring a small ball at one source, we keep just enough linear functionals to bound the positive part of the quadratic form. The resulting inequality holds on the whole space. We can arrange equality at a prescribed function before rounding the coefficients.

Let $T$ be a self-adjoint operator of finite rank on a real Hilbert space, $\epsilon\ge0$ and $A=T-\epsilon\,\mathrm{Id}$. If $r$ eigenvalues of $T$ exceed $\epsilon$, then $r$ is the least number of linear functionals whose squared sum majorises $\langle Af,f\rangle$. The positive spectral part suffices and fewer functionals have a common zero on the positive subspace. To obtain equality at $w$ with $q=\langle Aw,w\rangle>0$, take the first functional to be $\langle Aw,f\rangle/\sqrt q$. Subtracting its square leaves a form which vanishes against $w$ and agrees with $A$ on $(Aw)^\perp$. Its positive index is $r-1$ by the direct sum with $\mathbb R w$. Use its positive spectral part for the other $r-1$ functionals.

For $g=J/2+f+u$, with $f$ even and $u$ odd, put
\[
 \beta_j=\frac{\sin\xi_j}{\xi_j},\qquad
 x_j(g)=\int_I f(t)\cos(\xi_j t)\dd t=\Re\widehat g_j-\beta_j
       \quad(1\le j\le40).
\]
Write $\beta_0=1$. In \texttt{three.json} the first array is an integer vector $v=(v_0,\ldots,v_{40})$ and the second is $10^{13}C$ for a rational $3$ by $40$ matrix $C$. Define $m(g)=Cx(g)$. These are linear measurements of $g$ with test functions given by the corresponding combinations of $\cos(\xi_j t)-\beta_j$.

\begin{theorem}\label{th:three}
Every $g\in\cH$ satisfies
\begin{equation}\label{eq:three}
 \Om(g)>0.3832326747-\|m(g)\|^2-49.291\|D_u\|_2^2 .
\end{equation}
Every even function attaining $c$ must have $\|m(g)\|>0.04876308$. The two even sources on $1712$ and $3424$ cells, their complements and their convex hull have $\|m(g)\|<0.048692624$. Every even function in this smaller range has peak above $0.380861703$, with no condition on its other coordinates.

If balanced words have peak $cN+o(N)$ and their indicator sources $g_N$ satisfy $\limsup\|m(g_N)\|\le0.048692624$, then
\[
           \liminf_{N\to\infty} N^{-3}\sum_{k=1}^{2N-1}d_k^2
                       >5.57\cdot10^{-7}.
\]
\end{theorem}
\begin{proof}
Take the probability density
\[
 W(y)=\frac{|\sum_{i=0}^{40}v_i e^{i\xi_i y}|^2}{4\sum_i v_i^2},
 \qquad a_j=\frac{\sum_{i=0}^{40-j}v_i v_{i+j}}{\sum_i v_i^2},
 \qquad B=\frac14+\frac12\sum_{j=1}^{40}a_j\beta_j^2 .
\]
The odd term in the signed profile integrates to zero against $W$. By the Fourier expansion in \cref{lem:spectral}, with $H=\operatorname{diag}(a_j/2)$,
\[
 \Om(g)\ge\int C_g W=B-x(g)^{\mathsf T}H x(g)-Q_W(u).
\]
The Gram matrix of the centred cosines is
$G_{ij}=\beta_{i-j}+\beta_{i+j}-2\beta_i\beta_j$. Put $\epsilon=9.69\cdot10^{-7}$. The matrix comparisons are
\[
 G C^{\mathsf T}C G-(G H G-\epsilon G)>0,\qquad
 n_+(G H G-\epsilon G)\ge3 ,
\]
where $n_+$ counts positive eigenvalues. Indeed \texttt{check\_three.py} uses real balls at $1536$ bits to check positive elimination pivots in the first comparison. For the second it compresses to three integer columns obtained by rounding approximate eigenvectors multiplied by $10^9$, then checks all three pivots. Thus three measurements are necessary for this weight at this error on the even mean-zero space.

For $f$ in the span with coefficient vector $z$, $x(g)=Gz$ and $\|f\|_2^2=z^{\mathsf T}Gz$. The orthogonal complement contributes only to the norm. Thus $x^{\mathsf T}H x\le\|m(g)\|^2+\epsilon\|f\|_2^2$. Since $\|f\|_2^2\le1/2$, $B-\epsilon/2>0.3832326747$ and $\max_j a_j\xi_j^2<49.291$, the primitive estimate in \cref{th:primitive} proves \eqref{eq:three}.

Integrating the cosines over the cells gives norms below $0.048692624$ and $0.048667262$, respectively. Complementation negates the measurements and convexity gives the same larger bound on the hull. Comparison with \eqref{eq:num} proves the even exclusions. For words apply the trapezoid bound of \cref{th:projection} to \eqref{eq:three}.
\end{proof}

\begin{theorem}\label{th:five}
There are two orthonormal functions $\psi_1,\psi_2$ in $L^2(0,1)$ such that, writing $p=\sqrt2\,D_u|_{(0,1)}$, every $g\in\cH$ satisfies
\begin{equation}\label{eq:five}
 \Om(g)>0.3832326747-\|m(g)\|^2
   -b_1|\langle p,\psi_1\rangle|^2-b_2|\langle p,\psi_2\rangle|^2
\end{equation}
with $b_1=40.285$ and $b_2=14.290$. When $\Om(g)\le0.380857$ we can use a second orthonormal pair and take $b_1=29.056$ and $b_2=5.466$. Thus a source cannot attain $c$ if it agrees in these five measurements with a member of the convex hull in \cref{th:three}. In the count estimate of that theorem the lower bound improves to $9.45\cdot10^{-7}$.
\end{theorem}
\begin{proof}
At each pair of shifts use the larger overlap. This adds a term linear in $|p|$ to the preceding weighted average. With $L(t)=W(1-t)+W(1+t)$ and $d_j=a_j\xi_j^2$, the cost of the odd part is therefore at most
\[
 Q_W(u)-\sqrt2\int_0^1 L|p|
 =\sum_{j=1}^{40} d_j\left(\int_0^1 p(t)\cos(\xi_jt)\dd t\right)^2
                 -\sqrt2\int_0^1L|p| .
\]
Here we used integration by parts and evenness of the primitive. On a cell $[i/N_0,(i+1)/N_0]$, $N_0=1024$, bound $|p|$ by $\sqrt2 V_i$ where $V_i=(1-i/N_0)/2$. In the second case take the minimum with $0.0348$ for $i/N_0<0.3$ and $0.0204$ otherwise, by \cref{thm:location}.

Let $b$ be constant on each cell, with value the positive part of
\[
 \frac{1}{V_i}\left[\min\{L(i/N_0),L((i+1)/N_0)\}
 -\frac{\sum_j |d_j\cos\xi_j|}{8N_0^2}\right]
\]
rounded down to a multiple of $10^{-6}$. The chord estimate gives $b V_i\le L$. Thus the last term in the cost can be replaced by $-\int_0^1 b p^2$ for an upper bound. Denote the operator of this form, including the sum of squares, by $T$.

For $s>0$ the number of eigenvalues of $T$ above $s$ equals the negative index of
\[
 \left(\frac{\delta_{ij}}{d_j}-
   \int_0^1\frac{\cos(\xi_i t)\cos(\xi_j t)}{s+b(t)}\dd t\right)_{i,j=1}^{40}
\]
minus the number of negative $d_j$. Conjugate the form by multiplication by $(s+b)^{-1/2}$ and use the two Schur complements as in \cref{th:projection}. For $s=2\cdot10^{-6}, b_2,b_1$ the counts are respectively $2,1,0$ in each case. The program \texttt{check\_five.py} integrates the cosine products on each cell and verifies the signs of all pivots by symmetric elimination at $256$ bits. Take the two unit eigenfunctions in decreasing order of eigenvalue.

Finally $p(1)=0$, so the one-sided Wirtinger inequality gives $\|p\|_2^2\le4\|u\|_2^2/\pi^2$. The cost on the orthogonal complement is at most $2\cdot10^{-6}\|p\|_2^2\le\epsilon\|u\|_2^2$, which fits in the preceding estimate since $\|f\|_2^2+\|u\|_2^2\le1/2$. For the count bound use $29.056\|p\|_2^2$ and $\|p\|_2=\|D_u\|_2$.
\end{proof}

\begin{theorem}\label{th:moments}
Let $Z$ be the convex hull in \cref{th:three}. For $g\in\cH$ put
\[
 t=\min_{z\in Z}\max_{1\le j\le240}|\Re\widehat g_j-\widehat z_j|.
\]
Then
\[
 \Om(g)>0.380866894-0.40668t-1.5t^2-3.644412\|D_u\|_2^2 .
\]
In particular any even minimiser for $c$ has $t>0.00002964$. Every minimiser for $c$ with $t=0$ has $d(g)>0.002572$. For balanced words of peak $cN+o(N)$ with $t\to0$,
\[
 \liminf N^{-3}\sum_{k=1}^{2N-1}d_k^2>0.00001323,\qquad
 \liminf N^{-1}\max_k |d_k|>0.002572 .
\]
\end{theorem}
\begin{proof}
Use the $240$ coefficients of \texttt{moments.json} in units of $10^{-13}$ for the density $W$ of \cref{th:projection}. Extend $x$ of \cref{th:three} to these indices and put $Q(x)=\tfrac12\sum a_j x_j^2$. The two vectors for the uncomplemented examples span a plane on which $Q$ is positive definite, by the determinant test. Thus its maximum over the hull of these vectors and their negatives occurs at a vertex. At both examples
\[
 \tfrac14+\tfrac12\sum a_j\beta_j^2-Q(x)>0.380866894,\qquad
                         \sum|a_jx_j|<0.40668 .
\]
Both comparisons extend to $Z$. Expanding at the nearest moment vector proves the claim since $\sum|a_j|<3$ and $\max a_j\xi_j^2<3.644412$. The program \texttt{check\_moments.py} verifies positivity by cubic interpolation with $N_0=131072$ and checks these inequalities with cell integrals. Use $\|D_u\|_2^2\le d(g)^2/2$ and the identity for $4N^3 X$ in \cref{th:finitewhite} for the last assertions.
\end{proof}

\subsection{How much of the profile lies near the maximum?}
For $\X=\cH,\cHe$, respectively, put
\[
 \gamma_\X=0.314936,\ 0.100002,\qquad
 H_\X=8/\pi,\ 4/\pi .
\]
Write $\mathcal P_R$ as in \cref{th:primitive}. For $h\in\X$ and $0<a\le10^{-3}$ let
\[
 U_a(h)=\max_{\nu\in\mathcal P_{a^{-2}}}\int C_h\dd\nu,\qquad
 c_{\X,a}=\min_{h\in\X} U_a(h).
\]

\begin{theorem}\label{th:width}
The regularised minima increase to the sharp minima as $a\downarrow0$, with
\[
               c_{\X,a}\le c_\X\le c_{\X,a}+\gamma_\X a .
\]
In particular $\ce>c$ if and only if $c_{\cHe,a}-c_{\cH,a}>0.314936a$ for some $a$.
Put $m_{\cH}=1$ and $m_{\cHe}=2$. At every minimiser in the indicated class, the length $B_h(s)$ of \cref{th:priority} satisfies
\begin{equation}\label{eq:width}
 \liminf_{s\downarrow0}\frac{B_h(s)}s\ge\frac{16m_\X}{27\gamma_\X},
 \qquad
 \limsup_{s\downarrow0}\frac{B_h(s)}s\ge\frac{4m_\X}{3\gamma_\X}.
\end{equation}
The two lower bounds exceed $1.8816$ and $4.2336$ in the unrestricted problem, and $11.8516$ and $26.6661$ in the even problem. At every minimiser for $c$, in each signed interval $B$ in the first four rows of \cref{th:bands}, the corresponding bounds for $|\{y\in B:C_h(y)\ge c-s\}|$ are $(\delta/\beta)^2/(2\gamma_{\cH})$ and $(\delta/\beta)^2/\gamma_{\cH}$.
\end{theorem}
\begin{proof}
Every probability in $\mathcal P_{a^{-2}}$ has a bounded density. Indeed its symmetrisation has cosine coefficients $b_j=\int\cos(\xi_j y)\dd\nu$ with
\[
 \sum_{j\ge1}(b_j)_+\le\sum_{j\ge1}\min(1,4/(\pi aj)^2)\le4/(\pi a)
\]
by integral comparison. Positivity of the Fej\'er means at zero then gives $\sum_j(b_j)_-\le1/2+\sum_j(b_j)_+$. The symmetrisation has a continuous density bounded by $1/2+4/(\pi a)$ by absolute convergence. The original measure is at most twice its symmetrisation. We can always symmetrise for the even problem. Hence the density bound $1+H_\X/a$ suffices in either case. Integration of $C_h$ against each such density is weakly continuous on $\X$ by compactness of the integral operator with square-integrable kernel. This gives attainment of the minimum. Monotonicity follows by inclusion, and \eqref{eq:trimmed} with $M=U_a(h)$ proves the error bounds and the gap test.

\emph{Averages near a fixed minimiser.}
For the length estimates we can use a smaller family of probabilities. Centre the triangular density $\phi_a$ of \cref{th:finitewhite} at any $x\in[2a,2-2a]$. In the unrestricted problem we may choose either sign separately at each magnitude, and in the even problem we split the mass equally between signs. Let $\mathcal Q_a$ be the closed convex hull of the resulting probabilities for weak convergence. For every set of length $b$ each member gives it mass at most
\begin{equation}\label{eq:tri}
               1-\left(1-\frac{b}{4m_\X a}\right)_+^2 .
\end{equation}
Indeed a centred interval captures the most mass of a triangle at fixed length. Choosing signs can use at most $b$ distinct magnitudes. For equal splitting apply concavity of the bound to the two lengths. The inequality passes to the closure first on open sets and then by outer regularity.

Fix a minimiser $h$ in $\X$. We claim that for all $g$ in a fixed closed $L^1$ ball about $h$ in $\X$ and all sufficiently small $a$,
\[
      \max_{\nu\in\mathcal Q_a}\int C_g\dd\nu\ \ge\ c_\X-\gamma_\X a.
\]
In the proof of \eqref{eq:trimmed} let $F(x)=\max(C_g(x),C_g(-x))$ and $M$ be the left side here. Then $F*\phi_a(x)\le M$ on $[2a,2-2a]$. For $0\le x<2a$ the gap at zero for $h$ and $\|C_g-C_h\|_\infty\le2\|g-h\|_1$ give a uniform gap below $M$ for small enough radius and $a$, since a fixed maximising magnitude for $h$ is available. This absorbs the correction at most $a/6$ in \eqref{eq:cusp}. For $x>2-2a$ the convolution is $O(a)$ by the cap and the correction is nonpositive. Thus \eqref{eq:cusp} holds throughout. The trimming and mass correction now give the claim, using the full estimate for $\cH$ and the even estimate with zero odd part for $\cHe$.

The ball is convex and weakly compact in $L^2$. The minimax argument of \cref{th:field}, with this ball and $\mathcal Q_a$, gives one $\nu_a$ such that
\[
 \int \big(C_h+L_v+\tfrac14\|R_yv\|_2^2\big)\dd\nu_a(y)
         \ge c_\X-\gamma_\X a
\]
whenever $h+v$ is in the ball. Indeed the integrand is $H_{Sh}(h+v,y)\ge C_{h+v}(y)$. Taking $v=0$ gives $\int(c_\X-C_h)\dd\nu_a\le\gamma_\X a$. Every weak limit is supported on the contacts and is stationary, since for any admissible $h+v$ we may test $tv$ for all small $t>0$ and let $t\downarrow0$ after taking the weak limit.

Take $B=[-2,2]$ and $\lambda=1$, or one of the indicated intervals and $\lambda=\delta/\beta$. In the latter case $\liminf\nu_a(B)\ge\lambda$ by \cref{th:bands} and openness. With $b(s)=|B\cap\{C_h\ge c_\X-s\}|$, \eqref{eq:tri} implies
\[
       1-\left(1-\frac{b(s)}{4m_\X a}\right)_+^2
                            \ge\nu_a(B)-\gamma_\X a/s .
\]
For the full interval take $a=4s/(9\gamma_\X)$ to obtain the lower limit in \eqref{eq:width}. If $b(s)\le Ls$ for all small $s$, integrate the lower bound $(1-Ls/(4m_\X a))_+^2$ for the mass at deficit greater than $s$. This gives $\gamma_\X a\ge4m_\X a/(3L)$, proving the upper limit assertion. For a signed interval the left side of the display is at most $b(s)/(2a)$. Taking $a=\lambda s/(2\gamma_\X)$ gives the first signed bound. Under $b(s)\le Ls$ integrate $(\nu_a(B)-Ls/(2a))_+$ to get $\gamma_\X a\ge a\nu_a(B)^2/L$, giving the second.

\end{proof}

\begin{corollary}[Counts in decreasing order]\label[corollary]{cor:many}
In any balanced partition put $D=\max_k r_{A,B}(k)-cN$. For each interval $B$ in the first four rows of \cref{th:bands}, taking the two signs separately, list the counts with $k/N\in B$ in decreasing order $r_{B,1}\ge r_{B,2}\ge\cdots$. There is an absolute constant $C$ such that for every available rank
\begin{equation}\label{eq:ranks}
                    r_{B,j}\ge cN-C(D+j).
\end{equation}
In particular every optimal partition has at least $\lceil N^{1/3}\log(2N)\rceil$ counts within $O(N^{1/3}\log(2N))$ of its peak in each interval for all sufficiently large $N$.
\end{corollary}
\begin{proof}
It suffices to consider $(D+j)/N\to0$, since otherwise the bound follows from nonnegativity with a sufficiently large constant. For the indicator source $h_N$ put $M=\Om(h_N)$ and $e=M-c=D/N$. Apply \cref{th:field} at $h_N$ to all competitors in $\cH$ and the full class $\mathcal P_{a^{-2}}$ of averages. As in \cref{th:width}, the minimum is at least $c-\gamma_{\cH}a$, since $H_{Sh_N}(g,y)\ge C_g(y)$. Denote the resulting probability by $\nu_a$. It gives $\int (M-C_{h_N})\dd\nu_a\le e+\gamma_{\cH}a$. Testing $tv$ for $v=k-h_N$, $k\in\cH$, gives $\int L_v\dd\nu_a\ge-(e+\gamma_{\cH}a)/t-2t$. Thus this integral is at least $-o(1)$ uniformly as $a,e\to0$. Outside $[-1.24,1.24]$ the mass tends to zero by the uniform deficit in \cref{th:bands}. Integrating \eqref{eq:bandmargin} gives $\nu_a(-B)\ge\lambda-o(1)$ for $\lambda=\delta/\beta$. The sign change accounts for the convention in $r_{A,B}$.

Take $s=A(D+j)/N$ and $a=\lambda s/(4\gamma_{\cH})$, with $A$ fixed and large enough that $e\le\lambda s/4$. The length in $-B$ within $s$ of $M$ is at least $(\lambda/2-o(1))/(1+H_{\cH}/a)$. Increasing $A$ makes this greater than $8j/N$ for all sufficiently small $(D+j)/N$. Discard the grid intervals meeting the two boundary points. Each remaining interval that meets this set has an endpoint with value at least $M-s$ by linear interpolation. Each endpoint accounts for at most two intervals. This gives at least $j$ distinct counts of size at least $NM-Ns$. The final assertion follows from \cref{thm:partition}.
\end{proof}

\begin{question}[White \cite{Whi23}]
Does $c=\ce$?
\end{question}
The location of the tested shifts matters. A run of $\lceil N^{1/3}\log(2N)\rceil$ consecutive equalities somewhere in $(0.12N,N)$ costs $O(N^{1/3}\log(2N))$ unconditionally (\cref{cor:tails}). A uniform bound of this order for arbitrary prescribed shifts in the range of \cref{th:pinned} would prove equality. One can also bound every opposite difference by $\lceil\log\log(3N)\rceil$ and test whether the cost is $O(N^{1/3+o(1)})$ by \eqref{eq:whitediff}. Strict inequality is equivalent by \cref{th:poly} to a finite cover of the even class at the peak of some asymmetric competitor. The exclusions in \cref{th:three,th:five,th:moments} apply even when the contact set has positive measure and place no bound on the saturated length.

\end{document}